\documentclass[reqno,11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=154mm,textheight=236mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
	pdfauthor={Junyuan Huang},
	pdftitle={Strongly positive bases for mutation-acyclic quantum cluster algebras: A combinatorial approach}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathbf e}
\newcommand{\bt}{\widetilde B}
\newcommand{\A}{\mathcal A}
\def\B{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\U}{\mathcal U}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\cut}{\mathrel{\hookrightarrow}}

\newcommand{\Gauss}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\marked}{\mathcal F}
\newcommand{\coeff}{\mathbb Z[v^{\pm1}]}
\newcommand{\ann}{\operatorname{Ann}}
\title[Strongly positive bases for quantum cluster algebras]{%
	Strongly positive bases for\\
	mutation-acyclic quantum cluster algebras:\\
	A combinatorial approach}
\author{Junyuan Huang}

\address{School of Mathematics and Information Science,
	Guangzhou University, Guangzhou 510006, P.~R.~China}

\email{jy4545@e.gzhu.edu.cn}
\date{}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\begin{document}
\begin{abstract}	
	We give a purely algebraic and combinatorial construction of strongly positive bases for mutation-acyclic skew-symmetrizable quantum cluster algebras with invertible frozen variables. As an application, we obtain an independent proof of the quantum Laurent positivity conjecture for these algebras.
\end{abstract}
\maketitle

\section{Introduction}

Berenstein and Zelevinsky \cite[Definition~4.12]{BZ} introduced quantum cluster algebras as deformations of the cluster algebras of Fomin and Zelevinsky \cite{FZ}.
We write $v=q^{1/2}$ and $\N=\{0,1,\ldots\}$.

In their 2012 preprint, Kimura and Qin \cite[Definition~3.3.8]{KQ} called a cluster algebra \emph{strongly positive} if it admits a basis containing all cluster monomials and having nonnegative structure constants.
For acyclic quivers with the level-one $z$-pattern, they used graded quiver varieties to construct such a basis of the quantum cluster algebra from classes of simple modules \cite[Theorem~3.3.7 and Corollary~3.3.9]{KQ}.
Qin \cite[Theorems~8.3.2 and~9.1.2]{QinA} used a correction technique to treat changes of coefficients and quantization for acyclic quivers.

In 2014, Lee, Li, Rupel and Zelevinsky \cite[Section~5]{LLRZ} formulated four conditions on a basis of a coefficient-free quantum cluster algebra of rank two.
We use these conditions in arbitrary finite rank.
A $\coeff$-basis $\B$ of a quantum cluster algebra $\A_q$ is called \emph{strongly positive} if it satisfies the following conditions.
\begin{enumerate}
\item Each element of $\B$ is fixed by the bar involution.
\item The basis $\B$ is independent of the choice of the initial seed.
\item The basis $\B$ contains all normalized cluster monomials.
\item For any $X,Y\in\B$, the expansion
\[
       XY=\sum_{Z\in\B} c_{X,Y}^{Z}(v) Z
\]
is finite and $c_{X,Y}^{Z}(v)\in\N[v^{\pm1}]$ for every $Z\in\B$.
\end{enumerate}
In (2) we use the convention of Tang \cite[Definition~2.1]{TA}.
Changing the initial seed means changing the root of the same labelled cluster pattern, with all auxiliary choices fixed.

Conditions (3) and (4) imply \emph{universal Laurent positivity} of every basis element.
Lee, Li, Rupel and Zelevinsky \cite[Section~5]{LLRZ} gave the argument in rank two.
For arbitrary rank with invertible frozen variables, see Tang \cite[Lemma~2.2]{TA}.

Indeed, let $M_T$ and $\Lambda_T$ be the toric frame and compatible form of a seed $T$. Write $X\in\B$ as a finite Laurent sum $\sum_x a_x(v)M_T(x)$.
Choose $w$ with nonnegative entries large enough that $x+w$ is nonnegative at every mutable index for each $x$ in the support.
By the multiplication rule of Berenstein and Zelevinsky \cite[(4.14)]{BZ},
\[
      X M_T(w)=\sum_x v^{\Lambda_T(x,w)}a_x(v) M_T(x+w).
\]
By (3), $M_T(w)$ and the distinct monomials $M_T(x+w)$ belong to $\B$.
Thus the displayed sum is the basis expansion of the product.
By (4), $v^{\Lambda_T(x,w)}a_x(v)\in\N[v^{\pm1}]$, so $a_x(v)\in\N[v^{\pm1}]$.
This holds in every seed $T$.

For the quantum cluster algebra of the Kronecker quiver, Ding and Xu \cite[Definition~3.4 and Corollary~3.16]{DX} constructed three bar-invariant bases $\mathcal B'$, $\mathcal S'$ and $\mathcal D'$.
They adjoined to the normalized cluster monomials the Chebyshev polynomials of the first kind in $X_\delta$, those of the second kind in $X_\delta$, and the powers of $X_\delta$, respectively.

In rank two, Lee, Li, Rupel and Zelevinsky constructed the quantum analogue of the greedy basis of Lee, Li and Zelevinsky \cite[Theorem~1.7]{LLZ}.
They stated the quantum basis theorem in \cite[Theorem~9]{LLRZ} and gave the full proof in \cite[Theorem~1.9 and Section~5]{LLRZproof}.
They also showed in \cite[Section~3]{LLRZ} that for $(b,c)=(2,3)$ the quantum greedy element $X[3,4]$ has a Laurent coefficient $v^2-1+v^{-2}$.
In the coefficient-free rank-two case, Tang \cite[Theorem~4.1]{TR} proved that a strongly positive basis has a unique element pointed at each integer pair, as conjectured in \cite[Conjecture~12]{LLRZ}.
He also proved that each such element has a nonnegative expansion in the quantum greedy basis \cite[Theorem~1.2]{TG}, settling the assertion about strongly positive bases in \cite[Conjecture~16]{LLRZ}.

For acyclic quantum seeds, Berenstein and Zelevinsky \cite[Theorems~1.4 and~1.6]{BZT} constructed the canonical triangular basis by correcting ordered standard monomials.
For the Kronecker quiver this basis agrees with $\mathcal S'$ by \cite[Proposition~6.1]{BZT}.
For $(b,c)=(2,3)$, Tang \cite[Theorem~1.3]{TG} exhibited a negative coefficient in a structure constant of the triangular basis, disproving \cite[Conjecture~13(b)]{LLRZ}.

Qin \cite[Definitions~6.1.1 and~6.1.3, Theorem~1.2.1]{QinC} defined the common triangular basis by requiring compatible triangular bases at all seeds and proved its existence for several classes of quantum cluster algebras.
For an acyclic skew-symmetric seed he identified his triangular basis at that seed with the basis of Berenstein and Zelevinsky \cite[Theorem~1.4.1]{Qin}.
For a skew-symmetrizable seed admitting a reddening sequence, Fei and Liu \cite[Theorems~1.1 and~2.8]{FL} constructed a common crystal lattice and showed that the integral bar-invariant lifts of its distinguished residues form the common triangular basis of the upper quantum cluster algebra with frozen variables inverted.
Fei \cite[Theorem~D]{Fei} proved positivity of its structure constants in the skew-symmetric case.

Mandel \cite[Sections~2.2 and~4.2.2]{Man} constructed quantum theta functions using broken lines in scattering diagrams.
For skew-symmetric data, Davison and Mandel \cite[Theorems~1.1 and~1.2]{DM} proved positivity of their Laurent coefficients and structure constants and showed that the finite quantum theta functions form a basis of the middle algebra.
This algebra lies between the quantum cluster algebra and its upper algebra.
For skew-symmetrizable seeds, Tang \cite[Theorems~1.1 and~1.4(1)]{TT} proved that the finite quantum theta functions form a basis of the upper algebra in the presence of a reddening sequence, and of the cluster algebra in the mutation-acyclic case.

By the quantum Laurent phenomenon of Berenstein and Zelevinsky \cite[Corollary~5.2]{BZ}, each cluster variable has a finite Laurent expansion over $\coeff$ in every seed.
In the skew-symmetric case, the positivity conjecture is stated for cluster variables in \cite[Section~1.1]{D} and for cluster monomials in \cite[Conjecture~2.4]{Efi}.

\begin{conjecture}[Quantum Laurent positivity]
Let $\A_q$ be a skew-symmetrizable quantum cluster algebra with $n$ mutable and $m-n$ invertible frozen variables.
For any two reachable seeds $R,T$ and any $1\le i\le n$, the cluster variable $X_{i;T}$ has the expansion
\[
 X_{i;T}=\sum_{x\in\Z^m} c_x(v) M_R(x),
 \qquad c_x(v)\in\N[v^{\pm1}],
\]
where $M_R$ is the toric frame of $R$ and only finitely many $c_x(v)$ are nonzero.
\end{conjecture}

For an acyclic quiver with $\bt^t\Lambda=(I_n\mid 0)$, Qin \cite[Theorems~3.2.5 and~3.2.6]{QinS} expressed the Laurent coefficients of quantum cluster monomials in terms of Serre polynomials of quiver Grassmannians and deduced positivity in the acyclic seed.
Efimov \cite[Theorem~1.4]{Efi} proved positivity when either the seed of the monomial or the seed of expansion is acyclic.
For acyclic quivers with the level-one $z$-pattern, Kimura and Qin \cite[Corollary~3.3.10]{KQ} obtained positivity in every seed. See also \cite[Corollary~8.3.3]{QinA} for the change of coefficients and quantization.

Davison \cite[(4) and Theorem~2.4]{D} proved Laurent positivity for cluster monomials in arbitrary skew-symmetric mutation classes under the compatibility condition $\bt^t\Lambda=(I_n\mid 0)$.
Tang \cite[Theorem~1.1]{TS} gave a proof allowing an arbitrary positive diagonal compatibility matrix.

For mutation-acyclic skew-symmetrizable quantum cluster algebras, Tang \cite[Theorem~1.1]{TL} proved Laurent positivity for cluster variables.
Using Qin's monoidal categorification theorem for quantum unipotent subgroups \cite[Theorem~6.1]{QinM}, Tang \cite[Theorem~3.1]{TA} constructed a strongly positive basis for every finite-rank pattern containing an acyclic seed, with integral compatible form and invertible frozen variables.
We ask how to construct such bases by purely algebraic and combinatorial methods, how to compute the coefficients of individual basis elements, and how the resulting basis depends on the choices in the construction.

In this paper we fix one acyclic seed and choose one weighted homogeneous polynomial for each edge of its mutable graph.
The polynomial coefficients enter the construction through ranks of finite matrices.
This gives a family of strongly positive bases (Corollary~\ref{stronglypositive}).
We compute the Laurent coefficients in every seed by a finite determinant test and prove positivity of the structure constants by a separate argument with two marked positions.
Neither argument assumes a positivity theorem.

We thus obtain an independent algebraic and combinatorial proof of the quantum Laurent positivity conjecture in the mutation-acyclic skew-symmetrizable case.
The proof applies to all normalized cluster monomials in every seed (Corollary~\ref{laurentpositive}).

For the Kronecker quiver, we classify the resulting bases and show that varying the polynomial over $\mathbb C$ gives infinitely many distinct strongly positive bases of the same algebra (Corollary~\ref{krfamilies}).
One of these bases is $\mathcal S'$ of Ding and Xu (Theorem~\ref{dingxu}).
For $(b,c)=(2,3)$ we give an explicit comparison with the canonical triangular basis in Theorem~\ref{bzcomparison}.

Let $S$ be a seed with $n$ mutable and $m-n$ invertible frozen variables.
Write $\bt$ for its extended exchange matrix, $B=(b_{ij})_{1\le i,j\le n}$ for its principal part and $\Lambda$ for its integral compatible form.
Thus $\bt^t\Lambda=(D\mid 0)$, where $D=\operatorname{diag}(d_1,\ldots,d_n)$ with $d_i>0$.
We draw an arrow $i\to j$ when $b_{ij}>0$. The seed is \emph{acyclic} if this graph has no oriented cycles.
A pattern is \emph{mutation-acyclic} if it contains an acyclic seed.
Fix such a seed $S$. Successively removing a source gives a numbering with $b_{ij}\ge0$ whenever $i<j$.
Indeed, a nonempty finite acyclic graph has a source, since otherwise following incoming arrows backwards would eventually repeat a vertex.

For any seed $T$, let $X_{1;T},\ldots,X_{m;T}$ be its variables, with the mutable ones listed first. Write $\Lambda_T=(\lambda_{ij}^T)$ for its compatible skew-symmetric matrix. Thus
\[
 X_{i;T}X_{j;T}=v^{2\lambda_{ij}^T}X_{j;T}X_{i;T}.
\]
Throughout this paper we write all exponent vectors and summation indices in the lattices $\Z^m$ and $\Z^n$ as row vectors. A superscript $t$ denotes transposition. For $w=(w_1,\ldots,w_m)\in\Z^m$, the normalization in \cite[Lemma~4.4, (4.19)]{BZ} gives
\[
 M_T(w)=v^{-\sum_{1\le i<j\le m}w_iw_j\lambda_{ij}^T}
         X_{1;T}^{w_1}\cdots X_{m;T}^{w_m}.
\]
The sign in the exponent comes from $\lambda_{ji}^T=-\lambda_{ij}^T$. The map $w\mapsto M_T(w)$ is the toric frame of $T$. In particular, $M_T(\e_i)=X_{i;T}$, where $\e_i$ is the $i$th standard basis vector. If $w_i\ge0$ for $1\le i\le n$, we call $M_T(w)$ a normalized cluster monomial. The last $m-n$ entries of $w$ may be negative since the frozen variables are invertible.

The quantum cluster algebra $\A_q$ is generated over $\coeff$ by all cluster variables and the frozen variables and their inverses. The Laurent torus of $T$ consists of the finite $\coeff$-linear combinations of $M_T(w)$ for $w\in\Z^m$. The intersection of these tori over all reachable seeds $T$ is the upper quantum cluster algebra $\U_q$. In Theorem~\ref{main} we fix $S$ and vary the seed of expansion.

For each arrow $i\to j$ in $S$, choose a polynomial $K_{ij}(\alpha,\beta)$ over a field $\Bbbk$ of characteristic zero.
Give $\alpha,\beta$ degrees $d_i,d_j$, respectively. We require $K_{ij}$ to be homogeneous of degree $d_i b_{ij}=-d_j b_{ji}$ and to have nonzero coefficients at both $\alpha^{b_{ij}}$ and $\beta^{-b_{ji}}$.
We normalize the first coefficient to $1$ as in \eqref{kernel-new}. The choices on different edges are independent.
The coefficient ring of $\A_q$ remains $\coeff$.

For a seed $R$, let $G$ be the matrix transporting exponent rows from $R$ to $S$ by \eqref{travel}, so that $x$ is sent to $xG^t$.
The rule uses a path and a positive generic weight at $R$, that is, an additive real function on $\Z^n$ positive on the standard basis and nonzero on every nonzero integral vector.
We will see that the resulting matrix depends only on the two labelled seeds.

\begin{theorem}\label{main}
Let $\A_q$ be a mutation-acyclic skew-symmetrizable quantum cluster algebra with integral compatible form and invertible frozen variables.
Fix $S$ and the polynomials $K_{ij}$ as above. The marked elements $F_S(u)$ of Definition~\ref{finite} have the following properties.
\begin{enumerate}
\item We have
\[
           \A_q=\U_q=\bigoplus_{u\in\Z^m}\coeff F_S(u).
\]
In the seed $S$, the expansion of $F_S(u)$ has the form
\[
 F_S(u)=\sum_{0\le a\le f(u)}c^S_{u,a}(v)M_S(u-a\bt^t),
 \qquad c^S_{u,0}(v)=c^S_{u,f(u)}(v)=1.
\]
Here $f(u)$ is computed by \eqref{boxrec}, and the coefficients are given by the graded ranks in \eqref{mainformula}.
\item Each $F_S(u)$ is bar invariant. In any seed $R$ its expansion is
\[
 F_S(u)=\sum_{a\in\N^n}c^R_{u,a}(v)
 M_R\bigl((u-a\bt^t)(G^t)^{-1}\bigr),
 \qquad c^R_{u,a}(v)\in\N[v^{\pm1}].
\]
The matrix $G$ is integral with integral inverse, and $c^R_{u,0}(v)=1$.
For fixed $u$ only finitely many coefficients are nonzero.
The coefficient of each power of $v$ counts the labels of the rows retained by the determinant test in Section~\ref{sec:example}.
\item For every normalized cluster monomial $M_T(w)$ there is a unique $u$ such that $M_T(w)=F_S(u)$.
\end{enumerate}
\end{theorem}

We call $\marked_S=\{F_S(u):u\in\Z^m\}$ the \emph{marked basis}.
We suppress the polynomials $K_{ij}$ in the notation. The seed of expansion may have oriented cycles.
The acyclic seed $S$ is an auxiliary choice. We do not claim that replacing it by another acyclic seed gives the same basis.

\begin{theorem}\label{positiveproduct}
For the marked basis of Theorem~\ref{main} and all $u,w\in\Z^m$ we have
\begin{equation}\label{posprod}
 F_S(u)F_S(w)=
 \sum_{b\in\N^n,\ h\in\Z} n_{b,h}\,v^h F_S(u+w-b\bt^t),
 \qquad n_{b,h}\in\N .
\end{equation}
The sum is finite. The coefficient of $F_S(u+w)$ is $v^{\Lambda(u,w)}$.
If $n_{b,h}\ne0$, then
\[
 b+f(u+w-b\bt^t)\le f(u)+f(w).
\]
\end{theorem}

\begin{corollary}\label{stronglypositive}
For every family of polynomials satisfying \eqref{kernel-new}, the marked basis $\marked_S$ is a strongly positive basis of $\A_q$.
\end{corollary}
\begin{proof}
By Theorem~\ref{main}, $\marked_S$ is a $\coeff$-basis fixed elementwise by bar and containing all normalized cluster monomials.
When we change the root of the labelled pattern, we keep $S$, its ordering and the polynomials $K_{ij}$ fixed.
Thus $\bt$ is unchanged and $M_S$ takes the same values in the common skew field.
Hence \eqref{boxrec} gives the same $f(u)$, and each graded space $L_{a,f(u)-a}$ in \eqref{mainformula} is unchanged.
Thus every summand defining $F_S(u)$ is independent of the root.
Theorem~\ref{positiveproduct} gives the required nonnegative structure constants.
\end{proof}

We explain the role of the marks in the proofs.
In the acyclic seed, the two terms of each exchange relation give two complementary lists for each color.
For a prescribed Laurent monomial, we form the product of the edge polynomials on pairs of entries from these lists.
The graded ranks of multiplication by this product give its coefficient, and a perfect pairing gives bar invariance.
To compute the same element in an arbitrary seed, we insert one mark into a word of colored letters.
The mark records the exponent $u$ and determines the powers of the variables on either side.
An ordered decomposition of the shuffle products gives a quotient whose graded dimensions are the Laurent coefficients in that seed.

Franzen and Reineke \cite[Theorem~6.1]{FR} proved an ordered decomposition by slope in the Chow--Hall algebra. For a related quotient for framed quivers, see Franzen \cite[Corollary~4.1]{Fr}.
In the skew-symmetric quantum setting, Tang \cite[Lemma~3.4]{TS} used an ordered decomposition of polynomial shuffle products to prove Laurent positivity.
Our kernels may involve variables of unequal degrees. For instance, in degrees $2,3$ every admissible kernel of degree $6$ has the form $\alpha^3+\kappa\beta^2$ after normalization, with $\kappa\in\Bbbk^\times$. None of these polynomials is invariant under simultaneous translation.
In the proof of Theorem~\ref{decomp} we use the highest degree in one row and the two pure powers of each edge polynomial.

For multiplication we keep two marks in their prescribed order. A pair of words records a term of the product, including the power of $v$ contributed by the compatible form.
We use successive deletions of letters to isolate a graded quotient with character $v^hF_S(u+w-b\bt^t)$.
The multiplicity $n_{b,h}$ counts how often this quotient occurs in a finite elimination.
For the Kronecker quiver the dependence on the polynomial is already visible in $Z^2$, where $Z=F_S(1,-1)$.
We show in \eqref{kr-square} that the coefficient of $F_S(0,0)$ in this product is determined by the rank of multiplication by the mixed term of the quadratic.

The paper is organized as follows.
In Section~\ref{sec:seed}, we define the marked elements and give the line formula for quantum mutation.
In Section~\ref{sec:transport}, we prove the transformation law for a formal product on the exponent lattice.
In Section~\ref{sec:ends}, we determine the two endpoints of a cluster monomial.
In Section~\ref{sec:poly}, we prove the ordered decomposition for alternating polynomials.
In Section~\ref{sec:mark}, we introduce one mark and obtain the coefficient formula.
In Section~\ref{sec:cut}, we identify the marked quotient with the finite construction by monic division and a perfect pairing.
In Section~\ref{sec:main}, we prove Theorem~\ref{main} and give a basis for each finite box of exponents.
In Section~\ref{sec:example}, we give the determinant test and show how a single edge can distinguish two bases.
In Section~\ref{sec:kron}, we determine the marked elements for all admissible quadratic polynomials on the Kronecker quiver.
In Section~\ref{sec:product}, we prove Theorem~\ref{positiveproduct} using words with two marks.
In Section~\ref{sec:compare}, we specialize the edge polynomials to compare the resulting bases with other bases in rank two.

\section{The finite construction in an acyclic seed}\label{sec:seed}

Fix an acyclic seed $S$. For each $u\in\Z^m$ we wish to construct a Laurent polynomial $F_S(u)$ whose minimum exponent in $S$ is $u$ and in which $M_S(u)$ has coefficient $1$. The vector $u$ ranges over the entire exponent lattice, including the exponents of the frozen variables. If there are no frozen variables, then $m=n$ and $u$ ranges over $\Z^n$.

We want the family to contain every normalized cluster monomial. We first index the standard monomials of Berenstein and Zelevinsky by their minimum exponents. For each $u$ we keep the range of summation of the corresponding standard monomial and give a new formula for the coefficients. Some of these coefficients can vanish.

\subsection{Notation}

We use the conventions of Berenstein and Zelevinsky
\cite[Definitions 3.1, 4.3, 4.5 and 4.8]{BZ}, with $v=q^{1/2}$.
Let $m\ge n$, let $\bt$ be an integral $m\times n$ matrix with principal
part $B$, and let $\Lambda$ be an integral skew-symmetric form on $\Z^m$.
The first $n$ indices are mutable. We assume that
\begin{equation}\label{compat}
 \bt^t\Lambda=(D\mid 0),\qquad D=\operatorname{diag}(d_1,\ldots,d_n),
 \qquad d_i\in\Z_{>0}.
\end{equation}
For $1\le j\le n$, write $\mathbf{b}_j$ for column $j$ of $B$ and $\widetilde{\mathbf{b}}_j$ for column $j$ of $\bt$. Thus
\[
 \mathbf{b}_j=(b_{1j},\ldots,b_{nj})^t,\qquad
 \widetilde{\mathbf{b}}_j=(b_{1j},\ldots,b_{mj})^t.
\]
When $m=n$ these columns coincide. Write $\e_i$ for the $i$th standard row vector in the lattice under consideration. For $a=(a_1,\ldots,a_n)\in\Z^n$ we have
\[
 a\bt^t=\sum_{j=1}^n a_j\widetilde{\mathbf{b}}_j^t,\qquad
 (a\bt^t)_i=\sum_{j=1}^n a_j b_{ij}\quad(1\le i\le m).
\]
For a vector $x\in\Z^m$ write $x_{\rm mut}=(x_1,\ldots,x_n)$. We write $\Lambda(x,y)=x\Lambda y^t$. By \cite[Proposition~3.3]{BZ}, $DB$ is skew-symmetric and the columns of $\bt$ are linearly independent. For any toric frame $M$ we use the normalization in the introduction. By \cite[(4.14)--(4.19)]{BZ}, the following identities hold in the common skew field.
\[
 M(x)M(y)=v^{\Lambda(x,y)}M(x+y),\qquad
 M(0)=1,\qquad M(x)^r=M(rx)\quad(r\in\Z).
\]

We write $[a]_+=\max(a,0)$, also componentwise. Write $S_k=\mu_k(S)$ for mutation in direction $k$ and read successive subscripts from left to right. A prime denotes the data after one mutation. By \cite[Proposition~4.9, (4.23)]{BZ}, the new frame satisfies

\[
 M'(\e_k)=M(-\e_k+[\widetilde{\mathbf{b}}_k^t]_+)+M(-\e_k+[-\widetilde{\mathbf{b}}_k^t]_+),\qquad
 M'(\e_j)=M(\e_j)\quad(j\ne k).
\]
Under matrix mutation \cite[(2.1)]{BZ}, the entries in row or column $k$ change sign. All other entries become
$b'_{ij}=b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+$.
In each torus we use coefficients in $\Z[v^{\pm1}]$ unless otherwise stated.
An empty sum is zero and an empty product is one. Inequalities between vectors are componentwise unless an order is specified.

For a Laurent polynomial $Y$ in $S$, collect terms with the same exponent and write
\[
 Y=\sum_{x\in\Z^m} c_x M_S(x),\qquad
 c_x=[M_S(x)]Y\in\coeff,\qquad
 \supp_S(Y)=\{x\in\Z^m:c_x\ne0\}.
\]
The finite set $\supp_S(Y)$ is the \emph{support} of $Y$ in $S$.
We first explain the order we use on this set.
In the exchange relation for $M'(\e_k)$ the difference between the second exponent and the first is
\[
 \big(-\e_k+[-\widetilde{\mathbf{b}}_k^t]_+\big)
 -\big(-\e_k+[\widetilde{\mathbf{b}}_k^t]_+\big)
 =-\widetilde{\mathbf{b}}_k^t.
\]
Since the exponents in a product of normalized monomials add, choosing the second summand in $a_j$ factors of direction $j$ subtracts $\sum_j a_j\widetilde{\mathbf{b}}_j^t$ from the exponent obtained by taking the first summand throughout.
This gives the dominance order of Qin \cite[Definition~3.1.1]{QinC}, written here for exponent rows in $S$.
\[
 x\preceq y
 \quad\Longleftrightarrow\quad
 y=x-a\bt^t\quad\text{for some }a\in\N^n .
\]
The vector $a$ is unique by column independence of $\bt$.
Taking $a=0$ gives reflexivity, and adding the two displacement vectors gives transitivity.
If also $x=y-b\bt^t$ for $b\in\N^n$, then $(a+b)\bt^t=0$.
Hence $a+b=0$, so $a=b=0$ and $x=y$. This proves antisymmetry.
We write $x\prec y$ if $x\preceq y$ and $x\ne y$. At another seed we use its own extended exchange matrix.

A vector $u\in\supp_S(Y)$ is the \emph{minimum exponent} of $Y$ if $u\preceq x$ for all $x\in\supp_S(Y)$.
It is the \emph{maximum exponent} if $x\preceq u$ for all such $x$.
For example, both terms in the exchange relation have coefficient $1$, and $\widetilde{\mathbf{b}}_k\ne0$ gives
\[
 -\e_k+[\widetilde{\mathbf{b}}_k^t]_+
 \prec -\e_k+[-\widetilde{\mathbf{b}}_k^t]_+ .
\]
Thus the first exponent is the minimum and the second is the maximum.

\subsection{Standard monomials and the range of summation}
Write $M=M_S$ and number the mutable indices so that $b_{ij}\ge0$ for $i<j$. We seek a finite expansion
\[
 F_S(u)=M_S(u)+\sum_{a\in\N^n\setminus\{0\}}c^S_{u,a}(v)M_S(u-a\bt^t),
 \qquad c^S_{u,a}(v)\in\N[v^{\pm1}].
\]
By the definition of the order and column independence of $\bt$, $u\prec u-a\bt^t$ for each nonzero $a\in\N^n$. To determine which $a$ to consider for a given $u$, we use the standard monomial basis of the acyclic quantum cluster algebra \cite[Theorems~7.3 and~7.5]{BZ}.

For $1\le i\le n$, let $X'_i=M_{\mu_i(S)}(\e_i)$. Each mutation here starts from $S$. Fix $p\in\Z^m$. For each mutable index $i$, if $p_i\ge0$, the standard monomial contains $p_i$ copies of $X_{i;S}$. If $p_i<0$, it contains $-p_i$ copies of $X'_i$ instead. Thus $X'_i$ occurs $f_i=[-p_i]_+$ times. We use the order $n,\ldots,1$ for these factors. By \cite[(1.17), (1.22)--(1.24)]{BZT}, the normalized standard monomial is
\[
 E_p=v^{\nu(p)}
 M_S\left(\sum_{i=1}^n[p_i]_+\e_i+\sum_{i=n+1}^m p_i\e_i\right)
 (X'_n)^{f_n}\cdots(X'_1)^{f_1}.
\]
The frozen exponents $p_{n+1},\ldots,p_m$ may be negative. The integer $\nu(p)$ is chosen so that taking the first summand $M_S(-\e_i+[\widetilde{\mathbf{b}}_i^t]_+)$ in every copy of $X'_i$ gives a normalized monomial with coefficient $1$. By the multiplication rule for $M_S$, the exponents add and each multiplication contributes a power of $v$. Since $[p_i]_+-f_i=p_i$, the exponent of this term is
\begin{eqnarray*}
 u&=&\sum_{i=1}^n[p_i]_+\e_i+\sum_{i=n+1}^m p_i\e_i
       +\sum_{j=1}^n f_j(-\e_j+[\widetilde{\mathbf{b}}_j^t]_+)\\
  &=&p+\sum_{j=1}^n f_j[\widetilde{\mathbf{b}}_j^t]_+.
\end{eqnarray*}
Choosing the second summand in one copy of $X'_i$ changes the exponent by $-\widetilde{\mathbf{b}}_i^t$. If we make this choice in exactly $a_i$ of the $f_i$ copies for each $i$, the exponent becomes
\[
 u-\sum_{i=1}^n a_i \widetilde{\mathbf{b}}_i^t=u-a\bt^t,\qquad
 a=(a_1,\ldots,a_n),\qquad 0\le a_i\le f_i.
\]
Every such choice contributes a power of $v$, so contributions to the same exponent cannot cancel. Different vectors $a$ give different exponents since the columns of $\bt$ are linearly independent. Put $f=(f_1,\ldots,f_n)$. The minimum exponent is $u$ and the maximum is $u-f\bt^t$, since $a$ and $f-a$ are nonnegative. Each endpoint comes from a single choice. By \cite[Remark~1.3]{BZT}, taking the second summand in every factor gives the same normalization. Thus
\[
 E_p=\sum_{0\le a\le f} e_a(v)M_S(u-a\bt^t),
 \qquad e_a(v)\in\N[v^{\pm1}],\qquad e_0(v)=e_f(v)=1.
\]
If $f=0$, the two endpoints coincide and the sum has just one term. For $l\in\N$ and $j\in\Z$ we use $\binom lj=l!/(j!(l-j)!)$ if $0\le j\le l$ and zero otherwise, with $0!=1$.
At $v=1$ each choice contributes $1$. For each $i$ we choose $a_i$ of the $f_i$ factors independently of the other indices, so $e_a(1)=\prod_{i=1}^n\binom{f_i}{a_i}$.

We now recover $p$ from a prescribed $u\in\Z^m$. For $1\le i\le n$, we have $b_{ij}\le0$ for $j\le i$ by skew-symmetrizability and the chosen numbering. The $i$th coordinate of the formula for $u$ is therefore
\[
 u_i=p_i+\sum_{j=i+1}^n b_{ij}f_j.
\]
Solving for $p_i$ and using $f_i=[-p_i]_+$ gives
\begin{equation}\label{boxrec}
 f_i=\left[-u_i+\sum_{j=i+1}^n b_{ij}f_j\right]_+,
 \qquad i=n,n-1,\ldots,1.
\end{equation}
First $f_n=[-u_n]_+$. If $n\ge2$, then $f_{n-1}=[-u_{n-1}+b_{n-1,n}f_n]_+$. Continuing in this order determines $f=f(u)$ uniquely. We call $f$ the width of the expansion. To recover all the entries of $p$, including the frozen ones, put
\[
 p_i=u_i-\sum_{j=1}^n[b_{ij}]_+f_j,\qquad 1\le i\le m.
\]
For $i\le n$, \eqref{boxrec} gives $[-p_i]_+=f_i$. Substitution now gives $p+\sum_{j=1}^n f_j[\widetilde{\mathbf{b}}_j^t]_+=u$. Thus there is exactly one standard monomial in the chosen order with minimum exponent $u$.

For $F_S(u)$ we retain the monomials $M_S(u-a\bt^t)$ with $0\le a\le f(u)$ as candidates. At each position $a$ we replace $e_a(v)$ by a coefficient computed from the ranks of a multiplication map. We will see that the two endpoint coefficients remain $1$. For a normalized cluster monomial $Y$ with minimum exponent $u$, Proposition~\ref{width} gives the same width $f(u)$, and Proposition~\ref{identify} proves that $F_S(u)=Y$.

\smallskip
\noindent\textbf{The ring for one coefficient.}
Fix $0\le a\le f$ and put $c=f-a$. Of the $f_i$ copies of $X'_i$, exactly $a_i$ contribute the second summand and $c_i$ contribute the first. We use these two counts as the lengths of two lists of commuting variables. For each $i$ take
\[
 \boldsymbol{\alpha}_i=(\alpha_{i1},\ldots,\alpha_{ia_i}),\qquad
 \boldsymbol{\beta}_i=(\beta_{i1},\ldots,\beta_{ic_i}).
\]
The list $\boldsymbol{\alpha}_i$ is empty when $a_i=0$, and $\boldsymbol{\beta}_i$ is empty when $c_i=0$. Each entry of either list has degree $d_i$. We call $i$ the color of these entries. Symmetry in these lists means invariance under permutations within each list separately.

Let $t$ be an indeterminate commuting with all the variables in these lists. For a list $W=(w_1,\ldots,w_l)$, put
\[
 D_W(t)=\prod_{k=1}^l(t-w_k)
 =\sum_{j=0}^{l}(-1)^j t^{l-j}
       \sum_{1\le k_1<\cdots<k_j\le l}w_{k_1}\cdots w_{k_j}.
\]
Indeed, to obtain $t^{l-j}$ we choose $-w_k$ from $j$ factors and $t$ from the others. The inner sum is the $j$th elementary symmetric polynomial. For $j=0$ it is $1$ and $D_\varnothing(t)=1$. We impose the polynomial identities
\[
 D_{\boldsymbol{\alpha}_i}(t)D_{\boldsymbol{\beta}_i}(t)=t^{f_i}\qquad(1\le i\le n).
\]
Both sides are monic of degree $a_i+c_i=f_i$ in $t$. Their leading terms cancel on subtraction. For $0\le h<f_i$, write $[t^h]P(t)$ for the coefficient of $t^h$ in a polynomial $P(t)$. The identity holds exactly when every coefficient of the difference vanishes. We therefore take the quotient by the ideal generated by these coefficients and obtain
\begin{equation}\label{finite-ring}
 A_{a,c}=
 \frac{\Bbbk[\text{elementary symmetric functions in each }\boldsymbol{\alpha}_i,\boldsymbol{\beta}_i]}
 {\big([t^h](D_{\boldsymbol{\alpha}_i}(t)D_{\boldsymbol{\beta}_i}(t)-t^{f_i}):1\le i\le n,\ 0\le h<f_i\big)} .
\end{equation}
For example, if $a_i=c_i=1$, write $\boldsymbol{\alpha}_i=(\alpha)$ and $\boldsymbol{\beta}_i=(\beta)$. The relation becomes
\[
 (t-\alpha)(t-\beta)=t^2-(\alpha+\beta)t+\alpha\beta=t^2.
\]
After subtracting $t^2$, the coefficients of $t$ and $1$ are
\[
 [t^1]\big((t-\alpha)(t-\beta)-t^2\big)=-(\alpha+\beta),\qquad
 [t^0]\big((t-\alpha)(t-\beta)-t^2\big)=\alpha\beta.
\]
Thus the relations are $\alpha+\beta=0$ and $\alpha\beta=0$. Substituting $\beta=-\alpha$ into $\alpha\beta=0$ gives $\alpha^2=0$. The ring for this color is $\Bbbk[\alpha]/(\alpha^2)$, with basis $1,\alpha$ in degrees $0,d_i$.

If $a_i=1,c_i=2$, write $\boldsymbol{\alpha}_i=(\alpha)$ and $\boldsymbol{\beta}_i=(\beta_1,\beta_2)$. The relation becomes
\begin{eqnarray*}
 t^3&=&(t-\alpha)(t-\beta_1)(t-\beta_2)\\
    &=&t^3-(\alpha+\beta_1+\beta_2)t^2+
        \big(\alpha(\beta_1+\beta_2)+\beta_1\beta_2\big)t-\alpha\beta_1\beta_2 .
\end{eqnarray*}
Comparing the coefficients in decreasing order gives
\[
 \beta_1+\beta_2=-\alpha,\qquad \beta_1\beta_2=\alpha^2,\qquad \alpha^3=0.
\]
Conversely these three relations imply the polynomial identity. Eliminating the two elementary symmetric functions of $\boldsymbol{\beta}_i$ gives $\Bbbk[\alpha]/(\alpha^3)$ with basis $1,\alpha,\alpha^2$. The same argument with the lists interchanged applies to $a_i=2,c_i=1$. Relations of different colors involve disjoint variables, so the rings for the individual colors are tensored over $\Bbbk$.

\smallskip
\noindent\textbf{Multiplication by the edge polynomials.}
For $i\ne j$ put $e_{ij}=\operatorname{lcm}(d_i,d_j)$ and $m_{ij}=[d_i b_{ij}]_+$. Set $m_{ii}=0$. If $b_{ij}\le0$ put $K_{ij}=1$, including $K_{ii}=1$. For $b_{ij}>0$ take
\begin{equation}\label{kernel-new}
 K_{ij}(\alpha,\beta)=
 \sum_{s=0}^{m_{ij}/e_{ij}} K_{ij;s}\,
 \alpha^{b_{ij}-s e_{ij}/d_i}\beta^{s e_{ij}/d_j},
 \qquad K_{ij;0}=1,\quad K_{ij;m_{ij}/e_{ij}}\ne0 .
\end{equation}
Here $K_{ij;s}\in\Bbbk$. The integer $m_{ij}=d_i b_{ij}=-d_j b_{ji}$ is divisible by both $d_i$ and $d_j$, hence by $e_{ij}$. If $\alpha^p\beta^q$ has degree $m_{ij}$, then $d_jq=m_{ij}-d_ip$ is divisible by $d_i$ and by $d_j$. Thus $d_jq=s e_{ij}$ for a unique $0\le s\le m_{ij}/e_{ij}$. Conversely, each displayed monomial has degree $m_{ij}$. This proves that \eqref{kernel-new} allows every weighted homogeneous polynomial with the two prescribed nonzero end coefficients, up to multiplication by a nonzero scalar.

Indeed, rescaling $K_{ij}$ by a nonzero scalar multiplies $K$ below by that scalar to the power $a_i c_j$. This leaves its annihilator and each graded rank unchanged. In a shuffle of two fixed sizes the same argument multiplies every summand by the same nonzero scalar. We can therefore divide each polynomial by its first end coefficient. After normalization,
\[
 K_{ij}(\alpha,0)=\alpha^{b_{ij}},\qquad
 K_{ij}(0,\beta)=K_{ij}(0,1)\beta^{-b_{ji}},
 \qquad K_{ij}(0,1)\ne0\quad (b_{ij}>0).
\]
Only the coefficient of $\alpha^{b_{ij}}$ has been normalized. The coefficient $K_{ij}(0,1)$ of $\beta^{-b_{ji}}$ enters both the reversal formula \eqref{revparam} and the deletion formula \eqref{oldscale}.

Throughout Sections~\ref{sec:seed}--\ref{sec:product} the polynomials on the arrows are arbitrary subject to \eqref{kernel-new}. In particular, any of the intermediate coefficients may vanish.

For each arrow $i\to j$ take one factor $K_{ij}(\alpha,\beta)$ for each of the $a_i c_j$ pairs of entries $\alpha\in\boldsymbol{\alpha}_i$, $\beta\in\boldsymbol{\beta}_j$. Their product is
\begin{equation}\label{edgeproduct}
 K=\prod_{i\to j}
   \prod_{\substack{\alpha\in\boldsymbol{\alpha}_i\\\beta\in\boldsymbol{\beta}_j}}
   \left(\sum_{s=0}^{m_{ij}/e_{ij}} K_{ij;s}\,
     \alpha^{b_{ij}-s e_{ij}/d_i}\beta^{s e_{ij}/d_j}\right).
\end{equation}
An empty product is $1$. Permuting the entries of any one list permutes the factors, so $K$ is separately symmetric and defines a class in \eqref{finite-ring}. Put
\[
 r(a,c)=\sum_i d_i a_i c_i-\sum_{i<j}m_{ij}a_i c_j,\qquad
 L_{a,c}=A_{a,c}/\ann_{A_{a,c}}(K).
\]
Here $\ann_{A_{a,c}}(K)=\{g\in A_{a,c}:Kg=0\}$. The integer subtracted in $r(a,c)$ is the degree of the product before reduction in the ring. For a fixed input degree $h$, consider the linear map
\[
 (A_{a,c})_h\longrightarrow
 (A_{a,c})_{h+\sum_{i<j}m_{ij}a_i c_j},\qquad g\longmapsto Kg.
\]
Two inputs have the same image if and only if their difference is in $\ann(K)_h$. Hence the rank of this map is $\dim_\Bbbk(L_{a,c})_h$. In particular, when $K=1$ we count all inputs in a homogeneous basis, and when $K=0$ the rank in every degree is zero. The contribution of input degree $h$ to the coefficient of $M_S(u-a\bt^t)$ is $\dim_\Bbbk(L_{a,c})_h\,v^{2h-r(a,c)}$.

\subsection{Definition and computation of a marked element}
\begin{definition}\label{finite}
Fix an acyclic seed $S$ and a family of polynomials as in \eqref{kernel-new}. For $u\in\Z^m$ compute $f=f(u)$ by \eqref{boxrec}. For each $0\le a\le f$, form $L_{a,f-a}$ using the product \eqref{edgeproduct} with $c=f-a$. The marked element indexed by $u$ is
\begin{equation}\label{mainformula}
 F_S(u)=\sum_{0\le a\le f(u)}
 \left(\sum_{h\ge0}\dim_{\Bbbk}(L_{a,f-a})_h\,v^{2h-r(a,f-a)}\right)
                     M_S(u-a\bt^t).
\end{equation}
We write $F(u)$ when the seed $S$ is fixed.
\end{definition}

The range $0\le a\le f(u)$ gives all candidate exponents. Distinct $a$ give distinct exponents by column independence of $\bt$. For fixed $a$, the coefficients in parentheses are nonnegative integers, so the sum is nonzero if and only if some homogeneous component $(L_{a,f-a})_h$ is nonzero. Hence
\[
 \supp_S(F_S(u))=
 \{u-a\bt^t:0\le a\le f(u),\ L_{a,f-a}\ne0\}.
\]
For $0\le a\le f$, the differences from $u$ to $u-a\bt^t$ and from $u-a\bt^t$ to $u-f\bt^t$ are $-a\bt^t$ and $-(f-a)\bt^t$, respectively. Hence
\[
 u\preceq u-a\bt^t\preceq u-f\bt^t.
\]
For $a=0$ or $a=f$, all lists on one side are empty, so $K=1$, $A_{a,c}=\Bbbk$ and $r(a,c)=0$. Both endpoints therefore occur with coefficient $1$. Thus $u$ and $u-f\bt^t$ are the minimum and maximum exponents of $F_S(u)$, respectively. In the terminology of \cite[Definitions~3.2.1--3.2.3]{QinT}, $F_S(u)$ is bipointed in $S$, with codegree $u$ and degree $u-f\bt^t$. If $f=0$ the endpoints coincide and are counted only once. In particular, if the mutable entries of $u$ are nonnegative, then $f=0$ and $F_S(u)=M_S(u)$.

\smallskip
\noindent\textbf{Example.} Take
\[
 B=\begin{pmatrix}0&2\\-3&0\end{pmatrix},\qquad
 \Lambda=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad u=(4,-3).
\]
Here $B^t\Lambda=\operatorname{diag}(3,2)$. By \eqref{boxrec},
\[
 f_2=[3]_+=3,\qquad f_1=[-4+2\cdot3]_+=2.
\]
The corresponding standard monomial has index $p=(4-2\cdot3,-3)=(-2,-3)$. It contains three copies of $X'_2$ followed by two copies of $X'_1$. Here $\mathbf{b}_1=(0,-3)^t$ and $\mathbf{b}_2=(2,0)^t$. For $a=(a_1,a_2)$ we obtain
\begin{eqnarray*}
 aB^t&=&a_1\mathbf{b}_1^t+a_2\mathbf{b}_2^t
       =a_1(0,-3)+a_2(2,0)=(2a_2,-3a_1),\\
 u-aB^t&=&(4,-3)-(2a_2,-3a_1)=(4-2a_2,-3+3a_1).
\end{eqnarray*}
Taking $a=(0,0)$ and $a=f=(2,3)$ gives the endpoints $(4,-3)$ and $(-2,3)$, respectively. The table lists these exponents for $0\le a_1\le2$ and $0\le a_2\le3$.
\[
\begin{array}{c|cccc}
 a_1\backslash a_2 &0&1&2&3\\ \hline
 0 &(4,-3)&(2,-3)&(0,-3)&(-2,-3)\\
 1 &(4,0)&(2,0)&(0,0)&(-2,0)\\
 2 &(4,3)&(2,3)&(0,3)&(-2,3)
\end{array}
\]
The upper left and lower right entries correspond to $a=0$ and $a=f$, respectively. Both have coefficient $1$. We compute two other coefficients.

For $M((2,-3))$ the first row and second column give $a=(0,1)$, so $c=f-a=(2,2)$. Since $\boldsymbol{\alpha}_1$ is empty, the first color contributes only scalars and $K=1$. The lists for the second color have lengths $1$ and $2$, so its ring is $\Bbbk[\alpha]/(\alpha^3)$ with $\deg \alpha=2$. Multiplication by $K$ is the identity. The basis $1,\alpha,\alpha^2$ gives rank $1$ in each of degrees $0,2,4$. Since $r(a,c)=2\cdot1\cdot2=4$, the coefficient in \eqref{mainformula} is
\[
 v^{2\cdot0-4}+v^{2\cdot2-4}+v^{2\cdot4-4}=v^{-4}+1+v^4.
\]

For the constant term, reach the exponent $(0,0)$ from each endpoint as follows.
\[
 (0,0)=(4,-3)-(1,2)B^t=(-2,3)+(1,1)B^t.
\]
Thus $a=(1,2)$ and $c=(1,1)$. The list lengths are $1,1$ for the first color and $2,1$ for the second. Write $\boldsymbol{\alpha}_1=(\alpha)$ and $\boldsymbol{\beta}_2=(\beta)$. Since $m_{12}=e_{12}=6$, the only indices in \eqref{kernel-new} are $s=0,1$. Write $\kappa=K_{12;1}\in\Bbbk^\times$. The two ring computations above give
\[
 A_{a,c}=\Bbbk[\alpha,\beta]/(\alpha^2,\beta^3),\qquad
 K=K_{12}(\alpha,\beta)=\alpha^2+\kappa\beta^3=0.
\]
Both pure powers vanish separately, so multiplication by $K$ has rank zero in every degree for every admissible $\kappa$. Thus the constant term of $F_S(u)$ vanishes. The entries $(2,-3)$ and $(0,0)$ in the table have coefficients $v^{-4}+1+v^4$ and zero, respectively. Hence $(2,-3)\in\supp_S(F_S(u))$ and $(0,0)\notin\supp_S(F_S(u))$. In $E_{(-2,-3)}$, choosing the second summand in one of the two copies of $X'_1$ and in two of the three copies of $X'_2$ gives $2\cdot3=6$ contributions to the constant term, all nonzero powers of $v$.

\smallskip
\noindent\textbf{A homogeneous basis of $A_{a,c}$.} Divide $t^{f_i}$ by the monic polynomial $D_{\boldsymbol{\alpha}_i}(t)$. The quotient must be $D_{\boldsymbol{\beta}_i}(t)$ and the remainder must vanish. This determines the elementary symmetric polynomials in $\boldsymbol{\beta}_i$ and leaves relations in those of $\boldsymbol{\alpha}_i$. For each $i$ choose a list $0\le h_1<\cdots<h_{a_i}<f_i$ and take
\[
              \frac{\det(\alpha_{ij}^{h_l})_{l,j=1}^{a_i}}
                   {\det(\alpha_{ij}^{l-1})_{l,j=1}^{a_i}} .
\]
In the polynomial ring before imposing the relations, both determinants change sign under a transposition of two variables. Setting two variables equal gives a zero numerator, so each difference of two variables divides it. These nonassociate linear factors have product equal to the denominator up to sign. Thus the ratio is a symmetric polynomial. The empty determinant is $1$. The degree of the ratio for color $i$ is
\[
 d_i\left(\sum_{l=1}^{a_i}h_l-\sum_{l=1}^{a_i}(l-1)\right)
 =d_i\sum_{l=1}^{a_i}(h_l-l+1).
\]
By Lemma~\ref{monic} the products of these polynomials over all colors form a basis of $A_{a,c}$. Choosing one list amounts to choosing $a_i$ elements of $\{0,\ldots,f_i-1\}$. Thus $\dim_{\Bbbk} A_{a,c}=\prod_i\binom{f_i}{a_i}$, the number of choices giving $M_S(u-a\bt^t)$ in $E_p$.

In each degree $h$, multiply the basis elements by $K$ and retain an image if it is independent of the preceding images.
Each retained image contributes once at $v^{2h-r(a,c)}$.
Proposition~\ref{sort} gives a rule on the lists that avoids multiplication in the quotient ring.
We next compare the ranks with the coefficients of the standard monomial, keeping track of every power of $v$.

For a graded vector space $V$ with finite-dimensional homogeneous components we write $\Hilb(V;t)=\sum_h \dim_\Bbbk(V_h)t^h$.
For $f=l\e_i$ the lists give the symmetric Gaussian polynomial of \cite[(4.11)--(4.12)]{BZ}
\[
 \Gauss{l}{j}_{v^{d_i}}
 :=\sum_{\substack{J\subseteq\{1,\ldots,l\}\\ |J|=j}}
             v^{d_i\sum_{s\in J}(2s-l-1)}
 \quad\text{at }a=j\e_i .
\]
Indeed, setting the list entries equal to $s-1$ gives the exponent
\begin{eqnarray*}
 2d_i\left(\sum_{s\in J}s-\frac{j(j+1)}2\right)-d_i j(l-j)
 &=&d_i\left(2\sum_{s\in J}s-j(l+1)\right)\\
 &=&d_i\sum_{s\in J}(2s-l-1).
\end{eqnarray*}
For $j=0$ the empty subset contributes $1$. For $j=l$ the exponents sum to zero. We set the Gaussian polynomial to zero for $j<0$ or $j>l$.

\begin{proposition}\label{standardbound}
Let $E_p$ have minimum exponent $u$, let $f=f(u)$ and put $c=f-a$ for $0\le a\le f$.
Then the coefficient of $M_S(u-a\bt^t)$ in $E_p$ is
\begin{equation}\label{standardcoeff}
 e_a(v)=v^{\sum_{i<j}m_{ij}a_ic_j}
          \prod_{i=1}^n\Gauss{f_i}{a_i}_{v^{d_i}} .
\end{equation}
For every choice of the edge polynomials we have
\[
                 e_a(v)-c^S_{u,a}(v)\in\N[v^{\pm1}].
\]
\end{proposition}
\begin{proof}
Put $t_i=-\e_i+[\widetilde{\mathbf{b}}_i^t]_+$.
In a copy of $X'_i$ write its chosen exponent as $t_i-\epsilon_i\widetilde{\mathbf{b}}_i^t$, where $\epsilon_i=0$ or $1$.
The normalization of $E_p$ cancels the total pairing for the choice of the first summand throughout.
The pairing with the initial monomial of $E_p$ is unchanged, since its $i$th coordinate is $[p_i]_+=0$ whenever $f_i>0$.

For $i<j$ the factor $X'_j$ precedes $X'_i$.
By \eqref{compat}, the change in their pairing is
\begin{eqnarray*}
 &&\Lambda(t_j-\epsilon_j\widetilde{\mathbf{b}}_j^t,
           t_i-\epsilon_i\widetilde{\mathbf{b}}_i^t)-\Lambda(t_j,t_i)\\
 &=&-\epsilon_j d_j(t_i)_j+\epsilon_i d_i(t_j)_i
                       +\epsilon_j\epsilon_i d_j b_{ji}\\
 &=&m_{ij}\epsilon_i(1-\epsilon_j).
\end{eqnarray*}
Here $(t_i)_j=0$, $(t_j)_i=b_{ij}$ and $d_j b_{ji}=-d_i b_{ij}$.
Thus exactly $a_i c_j$ pairs contribute $m_{ij}$.
Within a block of color $i$, the pairing is $d_i$ for a second summand followed by a first, $-d_i$ in the opposite order and zero for equal choices.
Number the copies from right to left. A second summand at position $s$ contributes $d_i((s-1)-(f_i-s))$ if we count all other positions.
Two second summands counted this way contribute opposite amounts to their mutual pairing and cancel.
Summing over all subsets of $a_i$ positions gives the symmetric Gaussian polynomial above. This proves \eqref{standardcoeff}.

The determinant lists of $A_{a,c}$ are chosen independently in each color.
The single-color calculation gives
\begin{eqnarray*}
 \prod_i\Gauss{f_i}{a_i}_{v^{d_i}}
 &=& v^{-\sum_i d_i a_i c_i}\Hilb(A_{a,c};v^2),\\
 e_a(v)-c^S_{u,a}(v)
 &=&v^{-r(a,c)}\big(\Hilb(A_{a,c};v^2)-\Hilb(L_{a,c};v^2)\big)\\
 &=&\sum_{h\ge0}\dim_{\Bbbk}\big(\ann_{A_{a,c}}(K)\big)_h\,v^{2h-r(a,c)} .
\end{eqnarray*}
The last equality follows by taking the quotient in each degree.
In particular, at $v=1$ we obtain $\dim_\Bbbk L_{a,c}\le\prod_i\binom{f_i}{a_i}$.
\end{proof}

\subsection{Mutation of a Laurent polynomial}
To expand $F_S(u)$ in other seeds, we first describe the effect of a single mutation on the coefficients of a Laurent polynomial.

We give the change of frame on each line parallel to an exchange column. For a finite sum with coefficients $c_x$ choose the step $Z=\widetilde{\mathbf{b}}_k^t$ or $Z=-\widetilde{\mathbf{b}}_k^t$. On the line $x+\Z Z$ form $\sum_{j\in\Z}c_{x+jZ}t^j$. Choosing $x+lZ$ as origin replaces $j$ by $j-l$, so the polynomial is multiplied by $t^{-l}$. This unit does not affect divisibility in $\coeff[t^{\pm1}]$.

For $h>0$ put
\[
 P_h^{(k)}(t)=\prod_{\nu=1}^h(1+v^{d_k(2\nu-h-1)}t),\qquad
 P_0^{(k)}=1,\qquad P_{-h}^{(k)}=1/P_h^{(k)}.
\]
We expand reciprocals at $t=0$ and use $[t^h]$ to extract coefficients of these series as well. The bar anti-involution sends $v$ to $v^{-1}$ and fixes each $M(x)$. Its restriction to the upper quantum cluster algebra $\U_q$ is independent of the seed by \cite[(6.2) and Proposition~6.2]{BZ}.

We keep the matrices of Berenstein and Zelevinsky and act on row vectors by right multiplication by their transposes. For $Z=\pm \widetilde{\mathbf{b}}_k^t$ define the matrix $E$ by $\e_k E^t=-\e_k+[-Z]_+$ and $\e_j E^t=\e_j$ for $j\ne k$. By \cite[(3.2)--(3.5) and Proposition~3.4]{BZ}, $E^2=I$ and $\Lambda'=E^t\Lambda E$ for either choice of sign. In particular $\Lambda'(xE^t,yE^t)=\Lambda(x,y)$.

\begin{lemma}\label{line}
In passing from the old frame to the new one we have
\begin{equation}\label{lineeq}
 M(x)=\sum_{h\ge0}[t^h]P_{x_k}^{(k)}(t)\, M'(xE^t+hZ).
\end{equation}
For $x_k<0$ this is a formal expansion in the direction $Z$. A finite sum is Laurent in the new frame if and only if, for each $x_k=-r<0$, the coefficient polynomial on each line $x+\Z Z$ is divisible by $P_r^{(k)}$.
\end{lemma}
\begin{proof}
We translate the inverse mutation in \cite[(4.20), (4.22) and Propositions~4.7, 4.10]{BZ} into our coordinates. Since $\widetilde{\mathbf{b}}'_k=-\widetilde{\mathbf{b}}_k$, write $Z=\varepsilon (\widetilde{\mathbf{b}}'_k)^t$ with $\varepsilon=\pm1$. The matrix in the inverse mutation sends $\e_k$ to $-\e_k+[-\varepsilon (\widetilde{\mathbf{b}}'_k)^t]_+=\e_k E^t$. Since $(xE^t)_k=-x_k$, compatibility gives
\[
 M'(Z)^h M'(xE^t)=v^{-\varepsilon d_k h x_k}M'(xE^t+hZ).
\]
For $x_k\ge0$, formula (4.20) of \cite{BZ} gives \eqref{lineeq} directly, with the symmetric Gaussian coefficients of $P_{x_k}^{(k)}$. For $x_k=-r<0$, formulas (4.7)--(4.8) of \cite{BZ} give the left factor
\[
 \prod_{p=1}^r(1+v^{-\varepsilon(2p-1)d_k}M'(Z))^{-1}
\]
in front of $M'(xE^t)$. By the displayed multiplication rule, the exponents in the factors become $\varepsilon d_k(r+1-2p)$ after normalization. In either order these are the exponents of $P_r^{(k)}$, so the coefficient series is $1/P_r^{(k)}(t)$. Each series on a coset of $\Z Z$ has a lower bound on its powers of $t$, so each coefficient of a product is a finite sum.

Finally $(x+jZ)E^t=xE^t+jZ$ and $Z_k=0$. Thus the coefficient of $M'(xE^t+lZ)$ on this line is
\[
 \sum_{j\le l}c_{x+jZ}[t^{l-j}]P_{x_k}^{(k)}(t)
 =[t^l]\left(\left(\sum_j c_{x+jZ}t^j\right)P_{x_k}^{(k)}(t)\right),
\]
where $E^2=I$ ensures that distinct lines have distinct images. For $x_k=-r<0$ the product on the right is the original line polynomial divided by $P_r^{(k)}$. This is the divisibility test of \cite[Lemma~5.6]{BZ} on each coset of $\Z Z$, even when $Z$ is not primitive.
\end{proof}

\begin{lemma}[Berenstein--Zelevinsky {\cite[Theorem~5.1 and Corollary~5.2]{BZ}}]\label{laurent}
For a seed $S$ let $\mathcal L(S)$ be its Laurent torus and put $S_k=\mu_k(S)$. Then
\[
 \U_q=\mathcal L(S)\cap\bigcap_{k=1}^n\mathcal L(S_k).
\]
Every normalized cluster monomial is Laurent in every reachable seed.
\end{lemma}

\section{A formal product and its change under mutation}\label{sec:transport}

The aim of this section is to replace a succession of mutations by changes of exponent lattices and conjugations. In Section~\ref{sec:ends} we apply the resulting formula to a single cluster monomial. We work first in an arbitrary seed and allow signed indices when comparing two lattices.

For $a,b\in\Z^n$ set $Z^a=M(-a\bt^t)$ and $L(a,b)=aDBb^t$. In this section $Z^a$ is a normalized monomial indexed by a vector, whereas $Z$ in Lemma~\ref{line} denoted a step along a single column.
The index $a$ has $n$ entries and the exponent $-a\bt^t$ has $m$ entries. In particular, all frozen coordinates are retained. By \eqref{compat},
\[
 \Lambda(-a\bt^t,-b\bt^t)=a\bt^t\Lambda\bt b^t=aDBb^t,\qquad
 \Lambda(-a\bt^t,x)=-\sum_{i=1}^n d_i a_i x_i.
\]
Thus $Z^a Z^b=v^{L(a,b)}Z^{a+b}$. Use formal series in $a\in\N^n$ over $\Q(v)$, filtered by $|a|=\sum_i a_i$. The support of such a series consists of the indices $a\in\N^n$ for which the coefficient of $Z^a$ is nonzero. The corresponding torus exponent is $-a\bt^t\in\Z^m$. We also multiply such series on either side of a finite Laurent sum. For any fixed initial and final exponents there is at most one total displacement index by column independence. A nonnegative index has only finitely many decompositions into a fixed number of nonnegative indices. For $d>0$ put
\[
 h_d(X)=\prod_{\nu\ge0}(1+v^{d(2\nu+1)}X),\qquad U_i=h_{d_i}(Z^{\e_i}).
\]
The variable $X$ in this product is a single indeterminate. The coefficient of $X^r$ counts choices of $r$ distinct factors. A choice $0\le j_1<\cdots<j_r$ contributes $v^{d\sum_s(2j_s+1)}$. For any fixed power of $v$ only finitely many choices contribute. Separating the choices according to whether they use $j=0$ gives
\[
 h_d(X)=(1+v^d X)h_d(v^{2d}X).
\]
Comparing coefficients, for $r>0$ we have
\begin{eqnarray*}
 {}[X^r]h_d&=&v^{2dr}[X^r]h_d+v^{d+2d(r-1)}[X^{r-1}]h_d,\\
 {}[X^r]h_d&=&\frac{v^{d(2r-1)}}{1-v^{2dr}}[X^{r-1}]h_d
 =\frac{v^{dr^2}}{\prod_{\nu=1}^r(1-v^{2d\nu})}.
\end{eqnarray*}
For the last equality use $[X^0]h_d=1$ and $\sum_{\nu=1}^r(2\nu-1)=r^2$. Thus each coefficient, initially defined in $\Q((v))$, belongs to $\Q(v)$. The constant term is $1$, so $U_i$ has a formal inverse. We obtain

\begin{equation}\label{ad}
 \Ad_{U_i} M(x)=\sum_{t\ge0}[z^t]P_{x_i}^{(i)}(z)\,M(x-t \widetilde{\mathbf{b}}_i^t),
 \qquad \Ad_G Y=GYG^{-1}.
\end{equation}
Indeed $\Lambda(-\widetilde{\mathbf{b}}_i^t,x)=-d_i x_i$ and $\Lambda(-\widetilde{\mathbf{b}}_i^t,-\widetilde{\mathbf{b}}_i^t)=0$. Consequently
\begin{eqnarray*}
 Z^{r\e_i}M(x)Z^{s\e_i}
 &=&v^{-rd_ix_i}M(x-r \widetilde{\mathbf{b}}_i^t)Z^{s\e_i}\\
 &=&v^{(s-r)d_ix_i}M(x-(r+s)\widetilde{\mathbf{b}}_i^t).
\end{eqnarray*}
For fixed $t$ sum over $r+s=t$, taking the coefficient of order $r$ in $h_{d_i}$ and that of order $s$ in its reciprocal. This is the coefficient of $z^t$ in
\[
 \frac{h_{d_i}(v^{-d_i x_i}z)}{h_{d_i}(v^{d_i x_i}z)}
       = P_{x_i}^{(i)}(z).
\]
For $x_i>0$ the numerator starts with $x_i$ factors whose exponents are $d_i(1-x_i),\ldots,d_i(x_i-1)$ in steps of $2d_i$. Its factor of index $x_i+j$ agrees with the factor of index $j$ in the denominator for every $j\ge0$. Cancelling leaves $P_{x_i}^{(i)}$. At $x_i=0$ the ratio is $1$. Replacing $x_i$ by $-x_i$ interchanges numerator and denominator, proving the remaining case.

For any additive real weight $\theta$ and any series $G$ with constant term 1, there is a unique factorization
\begin{equation}\label{three}
 G=G_+(\theta)G_0(\theta)G_-(\theta).
\end{equation}
All factors have constant term 1. Their remaining terms have respectively positive, zero and negative weight. In total degree $N$, subtract the products of the already determined terms of smaller positive degrees and assign the remainder according to its weight. This proves the assertion and shows that an additive support cone is preserved. Call $\theta$ generic if it is nonzero on every nonzero integral vector.
Explicitly, the coefficient at $a\ne0$ in \eqref{three} is a sum over ordered triples $b+c+d=a$. The term of a triple carries the power $v^{L(b,c)+L(b,d)+L(c,d)}$. All triples with at least two nonzero entries use only smaller degrees. Of the three triples with just one nonzero entry, exactly one is permitted by the sign of $\theta(a)$. This gives the recursion without any choice of order among indices of equal total degree.

If $G=1+X$ with $X$ of zero constant term, we use
\[
       G^{-1}=\sum_{j\ge0}(-1)^jX^j,\qquad
       \log G=\sum_{j\ge1}\frac{(-1)^{j-1}}{j}X^j.
\]
At a fixed nonzero $a$ only $j\le |a|$ can occur. Each product is read in its written order.

\begin{definition}\label{formal}
Let $H$ be the series with constant term 1 whose restrictions to the coordinate axes are $U_i$, and such that for each $a$ with at least two nonzero entries
\begin{equation}\label{initial}
 [Z^a]\log H_0(\theta_a)=0,\qquad \theta_a(b)=-L(b,a).
\end{equation}
\end{definition}
To see that these conditions determine $H$, start in total degree one with the prescribed axis coefficients. Suppose that the degrees less than $|a|$ have been obtained. As $\theta_a(a)=-L(a,a)=0$, the only as yet undetermined term at $a$ in \eqref{three} lies in the middle factor. Its coefficient is $[Z^a]H$ minus the contributions of triples with two or three nonzero entries. In the logarithm every term of order at least two is again a product of lower degrees. Thus the left side of \eqref{initial} is $[Z^a]H$ plus a known scalar. Setting this sum equal to zero determines $[Z^a]H$. This gives existence and uniqueness by induction.

\begin{lemma}\label{acyprod}
If $b_{ij}\ge0$ for $i<j$, then $H=U_n\cdots U_1$.
\end{lemma}
\begin{proof}
The restriction to an axis is $U_i$ because all other factors must contribute their constant terms. Fix $a$ with at least two nonzero entries. If $a_j=0$, every summand of every decomposition of $a$ has zero $j$th entry. Hence the recursion for the coefficient in \eqref{initial} is unchanged on omitting all such indices.

On the remaining indices, a vertex with no incident edge gives a commuting factor of weight zero. Move these factors to the middle in \eqref{three}. Since they commute, their contribution to the logarithm is a sum of logarithms on individual axes. No one of these contains $Z^a$. This proves the assertion if no edge remains.

Otherwise take the smallest nonisolated index $k$. Every neighbor of $k$ in the remaining graph has larger index, and at least one term in $\sum_{j>k}b_{kj}a_j$ is positive. Hence
\[
 \theta_a(\e_k)=-d_k\sum_{j>k} b_{kj}a_j<0.
\]
After removal of the isolated factors, $U_k$ is the rightmost factor. In \eqref{three} its product with the negative factor of the preceding product is still negative away from the constant term. By uniqueness the middle factor is unchanged. It has no term with positive $k$th entry, and the same is true of its logarithm. This proves \eqref{initial}.
\end{proof}

Fix a mutation in direction $k$. Write
\[
 A=U_k^{-1}H,\quad C=HU_k^{-1},\qquad
 \alpha(a)=\sum_j[b_{kj}]_+a_j,\quad \gamma(a)=\sum_j[-b_{kj}]_+a_j.
\]
Hold the entries $a_j$ for $j\ne k$ fixed. Write $A(X)$ for the one-variable series with coefficient $[Z^a]A$ at $X^{a_k}$, and define $C(X)$ in the same way. By $b_{kk}=0$,
\[
 (-a\bt^t)_k=-\sum_{j\ne k}b_{kj}a_j=\gamma(a)-\alpha(a).
\]
This number is independent of $a_k$. Since $U_k A U_k^{-1}=H U_k^{-1}=C$, the terms at $a$ are shifted by $t\e_k$ in \eqref{ad}. Summing on the line gives
\begin{equation}\label{AC}
 C(X)=P_{\gamma-\alpha}^{(k)}(X) A(X).
\end{equation}

\begin{lemma}\label{cone}
The supports of $A$ and $C$ satisfy respectively $a_k\le\alpha(a)$ and $a_k\le\gamma(a)$.
\end{lemma}
\begin{proof}
Induct on the sum of the entries off the $k$-axis. At sum zero the restriction of $H$ is $U_k$, so both $A$ and $C$ restrict to $1$. In particular neither has a nonconstant term on this axis. For an index $a$ of positive sum off the axis, we have
\[
 \theta_a(\e_k)=-d_k(\alpha(a)-\gamma(a)).
\]
Suppose first that $\alpha(a)>\gamma(a)$. In $H=CU_k$ the last factor has only negative weights off its constant term. It is absorbed into $C_-$, so $H_0=C_0$ at this weight. If $a_k>\gamma(a)$, then $a$ is mixed. By \eqref{initial} the coefficient of $Z^a$ in $\log C_0$ is zero. In the recursion just described, the linear contribution is $[Z^a]C$. Every other contribution uses a list $b^1+\cdots+b^j=a$ of nonzero indices of $C$ with $j\ge2$. Each has positive, strictly smaller sum off the axis. The induction hypothesis gives
\[
            a_k=\sum_s b^s_k\le\sum_s\gamma(b^s)=\gamma(a),
\]
a contradiction. Thus the coefficient of $C$ vanishes. By \eqref{AC}, $A(X)=P_{\alpha-\gamma}^{(k)}(X)C(X)$, of degree at most $\alpha$.

If $\alpha(a)<\gamma(a)$, then $\theta_a(\e_k)>0$. Write $H=(U_k A_+)A_0A_-$. Thus $H_0=A_0$. For $a_k>\alpha(a)$ the index is mixed and $[Z^a]\log A_0=0$. Apart from $[Z^a]A$, each contribution uses at least two nonconstant terms of $A$. None is supported on the $k$-axis by the base case. The induction hypothesis would give $a_k\le\sum_s\alpha(b^s)=\alpha(a)$, a contradiction. Therefore $\deg A(X)\le\alpha$. Equation \eqref{AC} gives $\deg C(X)\le(\gamma-\alpha)+\alpha=\gamma$.

It remains to consider $\alpha(a)=\gamma(a)$. At this weight $U_k$ has weight zero. Write
\[
 H=(U_kA_+U_k^{-1})(U_kA_0)A_-.
\]
The first factor has strictly positive weights off its constant term, so $H_0=U_k A_0$. For zero-weight indices $b+c=a$ we have $L(b,c)=L(b,a)=0$. Therefore the coefficient at $a$ of a product of zero-weight series is unchanged by cyclically moving the first factor to the end.

Indeed a term of index $b$ followed by one of index $c$ contributes the factor $v^{L(b,c)}$, whereas the reversed order contributes $v^{-L(b,c)}$. Both are $1$ here. For a product of more factors group all but the first into a single factor. This proves cyclic invariance of this particular coefficient without assuming that the series commute.

We prove the needed logarithm identity by counting cyclic words. Write $X=U_k-1$ and $Y=A_0-1$. In the logarithm of $(1+X)(1+Y)$ a term with $j$ blocks is a word in the blocks $X,Y,XY$ with weight $(-1)^{j-1}/j$. Fix a circle of $l$ individually numbered places bearing the letters $X,Y$. A division into blocks is obtained by joining any subset of the adjacent pairs $XY$, including the pair across the last and first places. Two such pairs cannot share a place. For a division into $j$ blocks there are $j$ choices of the first block. All give the same coefficient at $a$ by cyclic invariance, cancelling the divisor $j$. In summing over all numbered circles we divide by $l$, since each linear list of blocks has $l$ choices of the number of its first letter. This counts periodic words with the same convention.

A mixed circle has at least one pair $XY$. Toggle the join at the first such pair in the numbering. The expanded letters are unchanged, the number of blocks changes by one, and the two signs cancel. The pure circles give exactly the two separate logarithms. Thus
\[
 [Z^a]\log(U_kA_0)=[Z^a]\log U_k+[Z^a]\log A_0.
\]
The first term on the right vanishes for a mixed index. For $a_k>\alpha(a)$ the preceding list argument gives $[Z^a]A=0$, and \eqref{AC} gives $C(X)=A(X)$. This completes the induction.
\end{proof}

Put $\e_k E_\pm^t=-\e_k+[\pm \widetilde{\mathbf{b}}_k^t]_+$, with the other basis vectors fixed. We use the same symbol for the induced map on monomials, so $E_\pm M(x)=M'(x E_\pm^t)$. Define $\tau_\pm$ by \eqref{tau} below. Our $E_\pm$ and $\tau_\pm$ are respectively $E_{\mp}$ and $F_{\mp}$ of \cite[(3.1)--(3.5)]{BZ}. Since $\tau_\pm^2=I$, multiplying $\bt'=E_\pm\bt\tau_\pm$ on the right by $\tau_\pm$ gives $E_\pm\bt=\bt'\tau_\pm$. Transposing and multiplying on the left by $a$ gives
\begin{equation}\label{tau}
 a\bt^t E_\pm^t=a\tau_\pm^t(\bt')^t,\qquad
 (a\tau_+^t)_k=\gamma(a)-a_k,\quad
 (a\tau_-^t)_k=\alpha(a)-a_k,
\end{equation}
where $(a\tau_\pm^t)_j=a_j$ for $j\ne k$. Since $\tau_\pm^2=I$, the map $a\mapsto a\tau_\pm^t$ is its own inverse. Thus a weight is transported by composing it with this same map.

\begin{proposition}\label{transform}
The series of the mutated seed is
\begin{equation}\label{newH}
 H'=U'_k(E_+ C)=(E_- A)U'_k.
\end{equation}
If $Y,Y'$ are the expansions of the same Laurent element in these two seeds, put $\B_\theta(Y)=\Ad_{H_-(\theta)}Y$. For generic $\theta$ we have
\begin{equation}\label{travel}
 \B'_{\theta'}(Y')=E_\epsilon\B_\theta(Y),\qquad
 \theta'(a)=\theta(a\tau_\epsilon^t),\qquad
 \epsilon=\begin{cases}+&\theta(\e_k)<0,\\-&\theta(\e_k)>0.\end{cases}
\end{equation}
\end{proposition}
\begin{proof}
Fix all entries other than $k$. Lemma~\ref{cone} permits us to reverse each finite list of coefficients, padding by zeros up to $\gamma$ for $C$ and up to $\alpha$ for $A$. The new $k$th row of the exchange matrix has the opposite sign, so conjugation by $U'_k$ on this line multiplies by $P_{\alpha-\gamma}^{(k)}$. We first calculate in the rational function field $\Q(v)(X)$. For $h>0$ take $X^{-1}$ out of each factor of $P_h^{(k)}(X^{-1})$. The product of the powers of $v$ in these factors is $1$, since their exponents sum to zero. Reversing the remaining list gives
\[
          P_h^{(k)}(X^{-1})=X^{-h}P_h^{(k)}(X).
\]
At $h=0$ both sides are $1$. Taking reciprocals proves the identity for $-h$. In particular, we have made no substitution of $X^{-1}$ in an infinite expansion at zero. Using \eqref{AC} in the same field, we get
\begin{eqnarray*}
 P_{\alpha-\gamma}^{(k)}(X)X^\gamma C(X^{-1})
 &=&X^\gamma P_{\alpha-\gamma}^{(k)}(X)
                     P_{\gamma-\alpha}^{(k)}(X^{-1})A(X^{-1})\\
 &=&X^\alpha A(X^{-1}).
\end{eqnarray*}
By Lemma~\ref{cone}, $X^\gamma C(X^{-1})$ and $X^\alpha A(X^{-1})$ are polynomials in $X$. The only possible denominator on the left is a polynomial with constant term $1$. Expanding the equality at zero now gives $\Ad_{U'_k}(E_+C)=E_-A$. Multiplication on the right by $U'_k$ gives the equality of the two products in \eqref{newH}.

We verify that the common product in \eqref{newH} satisfies Definition~\ref{formal}. Both $A$ and $C$ restrict to $1$ on the $k$-axis, and $\tau_\pm$ leave the other coordinates unchanged. Thus the new $k$-axis has factor $U'_k$. For an index $a'$ off this axis set $\theta'=-L'(-,a')$. On a cone carried by $\tau_\pm$, put $a=a'\tau_\pm^t$. By \eqref{tau} and the isometry of $E_\pm$,
\[
 L'(b\tau_\pm^t,a\tau_\pm^t)
 =\Lambda'(-b\bt^t E_\pm^t,-a\bt^t E_\pm^t)=L(b,a).
\]
Thus $\theta'(b\tau_\pm^t)=\theta_a(b)$ and the signs at $\e_k$ are opposite since $\e_k\tau_\pm^t=-\e_k$. The same identity preserves every multiplication factor in the recursion \eqref{three}.

Suppose $\theta'(\e_k)>0$. In the first product in \eqref{newH} the left factor changes only the positive part. The support of $E_+C$ satisfies $0\le a'_k\le\gamma(a')$, by Lemma~\ref{cone} and reversal. This bound is additive, so its factors and their logarithms satisfy it too. Outside the bound the required coefficient is zero. Inside the bound, pull back by $\tau_+$. In $H=C U_k$ the right factor has negative weight away from its constant term. Hence the two middle logarithms have the same coefficient at $a'$ and $a$, respectively.

If $\theta'(\e_k)<0$, use $(E_-A)U'_k$. The right factor changes only the negative part. Here $0\le a'_k\le\alpha(a')$. Inside this bound $H=U_k A$ has the same middle factor as $A$ because $\theta_a(\e_k)>0$. Outside it the coefficient again vanishes.

If $\theta'(\e_k)=0$, then $\alpha(a')=\gamma(a')$. Put $\mathcal C=E_+ C$ for this paragraph and use subscripts $+,0,-$ at the indicated weights. Factor the two products as
\begin{eqnarray*}
 U'_k \mathcal C&=&(U'_k\mathcal C_+(U'_k)^{-1})(U'_k\mathcal C_0)\mathcal C_-,\\
 C U_k&=&C_+(C_0 U_k)(U_k^{-1} C_- U_k).
\end{eqnarray*}
For the second line use the weight $b\mapsto\theta'(b\tau_+^t)$, which vanishes at $\e_k$. The conjugations preserve the strict signs because the conjugating series have weight zero. The middle factors are therefore the ones displayed. By the cyclic calculation in Lemma~\ref{cone}, the coefficient at $a'$ of $\log(U'_k\mathcal C_0)$ is that of $\log \mathcal C_0$, since $\log U'_k$ is supported on the $k$-axis. If $a'_k>\gamma(a')$, the latter coefficient vanishes by the cone bound. Otherwise $a=a'\tau_+^t$ is nonnegative and off the $k$-axis, and the pulled back weight is $\theta_a$. The coefficient equals $[Z^a]\log C_0$, which is $[Z^a]\log(C_0 U_k)$ by the same cyclic calculation. This gives the required comparison also for zero weight at $\e_k$.

It remains to check that we have compared like indices. With at least two nonzero entries off the $k$-axis the old and new indices are both mixed. If only the $j$th entry is nonzero off that axis, then $\theta'(\e_k)=d_k b_{kj}a'_j$. For positive sign $\gamma=0$, for negative sign $\alpha=0$, and for zero sign both vanish. In the bound used in each case this forces $a_k=a'_k=0$. Thus the indices $l\e_j$ with $j\ne k$ correspond to themselves. On such an axis the weight for the test is zero, so the restriction of the middle factor equals the restriction of the entire series. Equality of the logarithmic coefficients for every $l>0$ implies equality of the restricted series by the triangular recursion for the logarithm. Every mixed test gives zero, proving \eqref{newH}.

Finally let $\theta$ be generic. For $\theta(\e_k)<0$ we have $H_-=C_-U_k$ and $H'_-=E_+C_-$, because $\theta'(\e_k)>0$. By \eqref{ad} and \eqref{lineeq}, $E_+\Ad_{U_k}Y=Y'$. Therefore
\[
 E_+(H_-YH_-^{-1})=(E_+C_-)Y'(E_+C_-)^{-1}=H'_-Y'(H'_-)^{-1}.
\]
For $\theta(\e_k)>0$ we have $H_-=A_-$ and $H'_-=(E_-A_-)U'_k$. Applying the inverse change of frame gives $\Ad_{U'_k}Y'=E_-Y$. In this case
\[
 H'_-Y'(H'_-)^{-1}=(E_-A_-)(E_-Y)(E_-A_-)^{-1}=E_-(H_-YH_-^{-1}).
\]
This proves \eqref{travel}. In the first calculation, $\Ad_{U_k}Y$ is finite by Lemma~\ref{line}, since $Y$ is Laurent in both frames. In the second, the same argument applies to $\Ad_{U'_k}Y'$ in the opposite direction. The other factors and their inverses stay in the cones of Lemma~\ref{cone} by additivity of the bounds.
\end{proof}

\section{The two endpoints in an acyclic seed}\label{sec:ends}

In Section~\ref{sec:seed} we obtained \eqref{boxrec} by counting factors in a standard monomial. A normalized cluster monomial in another seed need not be such a product. We now determine its two endpoints in $S$ directly and prove that their difference is governed by the same recursion.

Let $Y=M_T(w)$ with $w_i\ge0$ for $1\le i\le n$.
Start at $T$ with a generic weight positive on all coordinate vectors, and follow a path to $S$. At $T$ the negative factor is 1. Begin with exponent $w$. At each edge choose $\epsilon$ from the sign of the current weight on $\e_k$ as in \eqref{travel}. Replace the current exponent $x$ by $xE_\epsilon^t$ and the weight $\theta$ by $a\mapsto\theta(a\tau_\epsilon^t)$. The weight remains generic since $\tau_\epsilon$ is an integral lattice isomorphism. Initially the conjugated element is the single monomial $M_T(w)$. If it is a single monomial at one step, \eqref{travel} sends it to a single monomial with coefficient 1 at the next. Denote the final weight by $\theta$ and the final exponent by $u$. We have
\begin{equation}\label{top}
 H_-(\theta)YH_-(\theta)^{-1}=M(u),\qquad
 Y=\sum_{a\in\N^n}y_a M(u-a\bt^t),\qquad y_0=1.
\end{equation}
To obtain the second equality write $Y=H_-^{-1}M(u)H_-$. A term from the left with index $a$ and a term from the right with index $b$ give exponent $u-(a+b)\bt^t$. Since $a,b\ge0$ and the columns of $\bt$ are independent, the only pair contributing to $M(u)$ is $(0,0)$. Both constant terms are $1$. Lemma~\ref{laurent} gives finiteness of the resulting expansion.
By \eqref{top}, $u$ occurs with coefficient $1$ and $u\preceq x$ for every $x\in\supp_S(Y)$. Thus $u$ is the minimum exponent.

Replace $(\bt,\Lambda,v)$ by $(-\bt,-\Lambda,v^{-1})$. The normalized product is unchanged since $(v^{-1})^{-\Lambda(x,y)}=v^{\Lambda(x,y)}$, and the two summands of each exchange relation are interchanged. Replacing $\bt$ by $-\bt$ reverses $\preceq$. Applying the minimum exponent argument to the reversed data therefore gives the maximum exponent for the original order, again with coefficient $1$. Write this maximum as $u-f\bt^t$. The vector $f\in\N^n$ is unique by column independence and is the width of $Y$ in $S$. Each exponent is both $u-a\bt^t$ and $u-f\bt^t+b\bt^t$ for some $a,b\in\N^n$. Column independence gives $a+b=f$, hence $0\le a\le f$.

\begin{lemma}\label{axis}
On the line $u+\Z \widetilde{\mathbf{b}}_i^t$ the polynomial of $Y$, starting at $u$ with step $-\widetilde{\mathbf{b}}_i^t$, is $P_{[-u_i]_+}^{(i)}$. The analogous assertion holds starting at the maximum exponent $u-f\bt^t$ with step $\widetilde{\mathbf{b}}_i^t$.
\end{lemma}
\begin{proof}
In the inverse conjugation just used, $a+b$ can lie on the $i$-axis only if both $a$ and $b$ lie on that axis. The restriction of $H_-$ to the axis is $1$ for $\theta(\e_i)>0$ and $U_i$ for $\theta(\e_i)<0$. In the second case inverse conjugation interchanges the numerator and denominator in the proof of \eqref{ad}. The two possibilities for the line polynomial are therefore $1$ and $P_{-u_i}^{(i)}$.

If $u_i>0$, the latter is the reciprocal of a polynomial with nonzero terms in degrees $0$ and $u_i$. It cannot be a Laurent polynomial, so only $1$ is possible. If $u_i<0$, Lemma~\ref{line} requires divisibility by $P_{-u_i}^{(i)}$. Its width is $-u_i>0$, so it cannot divide $1$. At $u_i=0$ both choices give $1$. This proves the assertion. Reversing the data sends $-\widetilde{\mathbf{b}}_i^t$ to $\widetilde{\mathbf{b}}_i^t$ and interchanges the endpoints. The exponents in $P_h^{(i)}$ occur in opposite pairs, so replacing $v$ by $v^{-1}$ leaves it unchanged.
\end{proof}

\begin{proposition}\label{width}
Suppose that the mutable indices are ordered so that $b_{ij}\ge0$ for $i<j$. Then
\begin{equation}\label{widthformula}
 f_i=\left[-u_i+\sum_{j>i} b_{ij} f_j\right]_+,\qquad
 u_i=-f_i+\sum_{j>i}b_{ij} f_j+\delta_i,\quad
 \delta_i\ge0,\quad \delta_i f_i=0 .
\end{equation}
For the mutations $1,\ldots,n$ in this order, let $E$ be the product of the successive matrices $E_+$ with the last matrix on the left. Thus an exponent $x$ is sent to $xE^t$. The final expression for $Y$ is
\begin{equation}\label{sweep}
 E(HYH^{-1}),\qquad (uE^t)_{\rm mut}=-u_{\rm mut},\qquad E\bt=-\bt^{\rm end}.
\end{equation}
Here $\bt^{\rm end}$ is the extended exchange matrix after the last mutation.
\end{proposition}
\begin{proof}
A source is a vertex with no incoming arrows. Initially every edge goes from a smaller to a larger index. Vertex 1 is a source. Suppose the first $i-1$ steps have reversed only edges incident to the vertex being mutated. An edge from $j<i$ to $i$ has then been reversed exactly once. An edge from $i$ to $j>i$ has not yet been reversed. Thus every edge at $i$ points away from it. There is no oriented two-path through a source, so only incident edges are reversed in the principal part. Its $i$th column is nonpositive and its $i$th row is nonnegative. Consequently $E_+$ just changes the sign of the $i$th mutable coordinate in the mutable projection, and $\tau_+$ just changes the sign of the $i$th column index.

For clarity, after the first $i-1$ mutations use the image of the original $u$ as the origin, without shifting it to a new endpoint. Subtract $a\bt^t$ from this origin to obtain a current exponent, using the current exchange matrix and allowing signed indices $a$. Initially the minimum and maximum of $a_j$ are 0 and $f_j$. At a source step in direction $i$, fix all the other indices. Equation \eqref{ad} multiplies the line polynomial by $P_{x_i}^{(i)}$, where $x_i$ is constant on the line. The lowest index of a nonzero line is unchanged since the multiplier has constant term 1, even when division is required. The result is finite by Lemma~\ref{laurent}. By \eqref{tau} we then negate the $i$th index. Thus the maximum of this index becomes zero, and the ranges of every other index stay unchanged, since a nonzero line remains nonzero.

The maximum exponent assertion applies at each intermediate seed. Thus the simultaneous maxima just before and just after step $i$ are, respectively,
\[
 (\underbrace{0,\ldots,0}_{i-1},f_i,\ldots,f_n)
 \quad\hbox{and}\quad
 (\underbrace{0,\ldots,0}_{i},f_{i+1},\ldots,f_n).
\]
Fix the other indices at their displayed common values. The old maximum on this line is $f_i$. The new maximum is $0$. Before negating the index, multiplication or exact division by a polynomial of constant term $1$ preserves the lowest index. The old minimum on this particular line must therefore be the negative of the new maximum, namely $0$. This proves that its width is $f_i$, without assuming that every intermediate coefficient is nonzero. The $i$th mutable exponent on the line is
$u_i-\sum_{j>i}b_{ij} f_j$, since earlier indices are zero and entries between unmutated vertices are unchanged. Lemma~\ref{axis} at the maximum exponent now gives \eqref{widthformula}. Explicitly $\delta_i=[u_i-\sum_{j>i}b_{ij}f_j]_+$. Subtracting the two positive parts recovers $u_i-\sum_{j>i}b_{ij}f_j=\delta_i-f_i$, and at most one part is nonzero. Hence $\delta_i f_i=0$.

Finally, for $j>i$ the source mutation at $i$ fixes $\e_j$ under $\tau_+$, so it carries $U_j$ to the factor with the same index in the next seed. After the first two steps the conjugating product pulled back to $S$ is $U_2U_1$, since
\[
 U_2(U_1YU_1^{-1})U_2^{-1}=(U_2U_1)Y(U_2U_1)^{-1}.
\]
At step $i$ the new factor similarly multiplies on the left. Induction gives $U_n\cdots U_1=H$ by Lemma~\ref{acyprod}. The composite of the index maps is $-I_n$. Applying \eqref{tau} successively gives $(-a\bt^t)E^t=a(\bt^{\rm end})^t$. Each mutable entry of the origin changes sign once, while the frozen entries are transported by the full matrices $E_+$. This proves \eqref{sweep}.
\end{proof}

\section{Alternating polynomials and ordered decompositions}\label{sec:poly}

We now give a polynomial interpretation of $H$. Throughout this section the order of the colors is the acyclic order of Proposition~\ref{width}. For lists of sizes $a,b$ put $m(a,b)=\sum_{i,j}m_{ij}a_i b_j$. As $d_i b_{ij}=-d_j b_{ji}$, subtraction of the two positive parts gives
\[
 m_{ij}-m_{ji}=d_i b_{ij},\qquad
 m(a,b)-m(b,a)=\sum_{i,j}d_i b_{ij}a_i b_j=L(a,b).
\]
Here $b_j$ in the sum denotes an entry of the size vector $b$.

For $a\in\N^n$ take ordered lists $\boldsymbol{\alpha}_i=(\alpha_{i1},\ldots,\alpha_{ia_i})$. Write $\boldsymbol{\alpha}=(\boldsymbol{\alpha}_1,\ldots,\boldsymbol{\alpha}_n)$ for the family of lists over all colors, and use the same convention for $\boldsymbol{\beta}=(\boldsymbol{\beta}_1,\ldots,\boldsymbol{\beta}_n)$.
Let $R_a$ be the $\Bbbk$-vector space of polynomials alternating in each list, and let $S_a$ be the ring of polynomials symmetric in each list. Here alternating means that a transposition within one list reverses the sign. Symmetric means that such a transposition fixes the polynomial. The lists for distinct colors may be permuted independently. Write
\[
 \Delta_a(\boldsymbol{\alpha})=\prod_i\det(\alpha_{ij}^{h-1})_{1\le h,j\le a_i}.
\]
For each pair of entries of the same color, an alternating polynomial vanishes when the two entries coincide. Their difference is therefore a factor. These distinct linear factors together give $\Delta_a=\prod_i\prod_{s<t}(\alpha_{it}-\alpha_{is})$. The quotient is symmetric, proving $R_a=\Delta_a S_a$. There is also a direct list model. A monomial with a repeated exponent in a color has coefficient zero in an alternating polynomial. Sort the exponents within every other monomial into increasing order. The coefficients in each orbit of permutations are then prescribed by the sign and the coefficient of the sorted monomial. Thus each tuple of strictly increasing lists supplies one independent product of determinants. A row of coordinates below records the coefficients at the sorted monomials. For colored lists put
$K(\boldsymbol{\beta},Z)=\prod_{i,j}\prod_{\beta\in \boldsymbol{\beta}_i,z\in Z_j}K_{ij}(\beta,z)$.
For $f\in R_b$ and $g\in R_c$ set
\begin{equation}\label{shuffle}
 (f*g)(\boldsymbol{\alpha})=\sum_{\boldsymbol{\beta}\sqcup Z=\boldsymbol{\alpha}}\sgn(\boldsymbol{\beta},Z) f(\boldsymbol{\beta})g(Z)K(\boldsymbol{\beta},Z).
\end{equation}
For every $i$ choose $b_i$ positions of $\boldsymbol{\alpha}_i$ for $\boldsymbol{\beta}_i$ and give the remaining $c_i$ positions to $Z_i$, preserving both orders. Count an inversion for each pair in which a position of $Z_i$ precedes one of $\boldsymbol{\beta}_i$. The sign $\sgn(\boldsymbol{\beta},Z)$ is $(-1)$ raised to the sum of these counts. For example a list of length three split into lengths two and one has possible first position sets $\{1,2\},\{1,3\},\{2,3\}$ with signs $+,-,+$.

For instance, in one color the shuffle of the determinant with exponents $(0,1)$ and the monomial $\alpha^2$ is
\begin{eqnarray*}
 (\alpha_2-\alpha_1)\alpha_3^2-(\alpha_3-\alpha_1)\alpha_2^2+(\alpha_3-\alpha_2)\alpha_1^2
 &=&\det\begin{pmatrix}1&1&1\\\alpha_1&\alpha_2&\alpha_3\\\alpha_1^2&\alpha_2^2&\alpha_3^2\end{pmatrix}.
\end{eqnarray*}
In general interchange adjacent positions in one list of $\boldsymbol{\alpha}$. If both are in the same sublist, alternation of the corresponding input gives a minus sign. If they are in different sublists, pair the term with the term having the two assignments exchanged. The inversion count changes by one and the evaluated kernels agree. This proves that \eqref{shuffle} lies in $R_{b+c}$.

For three factors, first choose the positions of the first two together and then separate them. Alternatively choose those of the first factor and separate the other two. Either choice gives each assignment to three lists once. An inverted pair is counted at exactly the step where its entries separate. At that same step a pair of variables in different factors supplies its kernel in the order of the two factors. Thus the signs and all the factors agree, proving associativity.

More explicitly, for three ordered sublists $\boldsymbol{\beta},Z,W$ the kernel in the first parenthesization is
\[
 K(\boldsymbol{\beta},Z)K(\boldsymbol{\beta}\sqcup Z,W)
 =K(\boldsymbol{\beta},Z)K(\boldsymbol{\beta},W)K(Z,W)
 =K(Z,W)K(\boldsymbol{\beta},Z\sqcup W).
\]
The exponent of $-1$ on either side is the sum of the three pairwise inversion counts. The argument also shows that the empty list gives a two-sided unit.

A polynomial symmetric in the whole list is separately symmetric on any two sublists. To expand it, group its monomials into orbits under permutations within each sublist. Each orbit sum is the product of the two corresponding orbit sums. It follows that the span of the shuffle products for a fixed subdivision is stable under $S_a$ whenever both input spaces are stable under symmetric multiplication.

We give a homogeneous basis element of $R_a$ of degree $h$ weight $v^{\phi(a)+2h} Z^a$, where
\[
             \phi(a)=\sum_i d_i a_i-m(a,a).
\]
This weight is multiplicative for tensor products mapped by \eqref{shuffle}, since
the degree of the kernel on lists of sizes $a,b$ is $m(a,b)$ and
\begin{eqnarray*}
 \phi(a+b)+2m(a,b)
 &=&\phi(a)+\phi(b)-m(a,b)-m(b,a)+2m(a,b)\\
 &=&\phi(a)+\phi(b)+L(a,b).
\end{eqnarray*}
As in Section~\ref{sec:seed}, we write $\Hilb(V;t)=\sum_h\dim_\Bbbk(V_h)t^h$.
Here $V_h$ consists of the vectors of degree $h$, and $\dim_\Bbbk V_h$ counts independent labels in that degree. For a quotient, first retain independent rows spanning the relations and then retain rows from the full list only when they increase the rank. The latter rows count the quotient. Lemma~\ref{labels} gives a finite determinant test over $\Bbbk$.

\begin{lemma}\label{hilbr}
We have $\sum_a v^{\phi(a)}\Hilb(R_a;v^2)Z^a=H$.
\end{lemma}
\begin{proof}
For color $i$ the determinant on exponents $0\le h_1<\cdots<h_r$ has degree $d_i\sum_j h_j$. Since $m(r\e_i,r\e_i)=0$, its weight is
\[
 v^{d_i r+2d_i\sum_j h_j}Z^{r\e_i}
      =\prod_{j=1}^r \big(v^{d_i(2h_j+1)} Z^{\e_i}\big).
\]
This is precisely the choice of factors numbered $h_1,\ldots,h_r$ in $U_i$. The empty choice gives $1$. In decreasing color order, each pair of distinct colors has kernel $1$ and there is just one assignment of the lists to the color blocks. Thus the products of the one-color determinants give every determinant tuple once. Their weights multiply in the order $n,\ldots,1$, giving $U_n\cdots U_1=H$ by Lemma~\ref{acyprod}.
\end{proof}

To decompose these polynomials, fix two additive real functions $\eta,\lambda$ on $\Z^n$ with $\lambda(\e_i)>0$. For $a\ne0$ put $\mu(a)=\eta(a)/\lambda(a)$ and call it the slope of $a$. For nonzero $b,c$,
\[
 \mu(b+c)=\frac{\lambda(b)\mu(b)+\lambda(c)\mu(c)}
                 {\lambda(b)+\lambda(c)}.
\]
In particular, $\mu(b)>\mu(c)$ if and only if $\mu(b)>\mu(b+c)$. We separate the products having this strict inequality by setting
\[
 I_a=\sum_{\substack{b+c=a,\ b,c\ne0\\ \mu(b)>\mu(c)}} R_b*R_c,
 \qquad M_a=R_a/I_a.
\]
Here and below a product of vector spaces denotes the linear span of the indicated products. Choose a graded subspace $V_a\subset R_a$ which maps isomorphically onto $M_a$. We distinguish this quotient $M_a$ from a normalized monomial $M(x)$ by its subscript.
In other words each class in $M_a$ has one representative in $V_a$. Such representatives can be chosen in each degree from the determinant lists by the row test above. A subdivision means an ordered list of nonzero vectors with the prescribed sum. Its prefix of length $j$ consists of the first $j$ parts, and its suffix of length $j$ consists of the last $j$ parts.

\begin{theorem}\label{decomp}
For every $a\ne0$ the shuffle maps give a graded vector space isomorphism, with the indicated kernel degrees added,
\begin{equation}\label{hn}
 \bigoplus_{\substack{a^1+\cdots+a^k=a\\
             \mu(a^1)>\cdots>\mu(a^k)}}
 V_{a^1}\otimes\cdots\otimes V_{a^k}\ \longrightarrow\ R_a .
\end{equation}
All parts in the sum are nonzero. For every list of integers $t_i\ge0$ multiplication by $\prod_{i,j}\alpha_{ij}^{t_i}$ is injective on $M_a$.
\end{theorem}

\begin{proof}
We prove the two claims together by induction on $|a|$. For $a=\e_i$ there is no proper split. The quotient is $\Bbbk[\alpha_{i1}]$, and multiplying by $\alpha_{i1}^{t_i}$ adds $t_i$ to each distinct exponent. Suppose now that $|a|\ge2$ and both claims hold for every smaller positive size.

For example, if $a=\e_i+\e_j$ with $i\ne j$ and $\mu(\e_i)>\mu(\e_j)$, the only proper decreasing subdivision is $(\e_i,\e_j)$. For each pair of input monomials the shuffle is $\alpha^r \beta^s K_{ij}(\alpha,\beta)$. Thus $I_a=K_{ij}(\alpha,\beta)\Bbbk[\alpha,\beta]$. If $K_{ij}=1$ the one-part quotient is zero. In larger sizes there can be many subdivisions, so we must also prove that their images are independent.

For a subdivision start at $(0,0)$ and add the vectors $(\lambda(a^h),\eta(a^h))$ successively. Join consecutive vertices by segments. The horizontal length of each segment is positive and its slope is $\mu(a^h)$. We say that one line lies weakly below another if its height never exceeds the other's at any horizontal coordinate. Lines which cross need not be compared.

First we prove spanning. In a split $b+c$ the height of the bend minus the height of the chord at horizontal coordinate $\lambda(b)$ is
\[
 \eta(b)-\lambda(b)\frac{\eta(b)+\eta(c)}{\lambda(b)+\lambda(c)}
 =\frac{\lambda(b)\lambda(c)}{\lambda(b)+\lambda(c)}
                  \big(\mu(b)-\mu(c)\big).
\]
This determines the direction of each change. By the definition of the quotient, $R_a$ is spanned by $V_a$ and the products defining $I_a$. Expand their proper parts by induction. Whenever two adjacent slopes are nondecreasing, expand their product again using the decomposition for their sum. In this procedure their sum is always proper. Indeed the first two-block split has a vertex strictly above the total chord. This property persists under the replacements described below, whereas two nondecreasing segments alone would lie on or below that chord. Each replacement is on or above the chord of the two original parts. If the original slopes increase strictly, the line rises on an open interval. For equal slopes, equality of the lines requires that the two parts have merged into one. There are only finitely many lines and subdivisions. Repeating gives the spanning assertion. The same argument shows that $I_a$ is spanned by the strictly decreasing products having at least two parts, since their first part has slope above the total average, and an initial strict bend above the chord cannot be lost.

For clarity, consider the equality case in this procedure. On an interval with two equal consecutive slopes the old line is its chord. If the replacement has at least two strictly decreasing slopes, its first slope is greater than its average and the new line lies strictly above the chord at the first bend. Otherwise the two parts have been replaced by their sum. Thus a step either raises the line or, on a fixed line, shortens the subdivision. Since a subdivision has at most $|a|$ parts and each coordinate is bounded by the corresponding entry of $a$, this process terminates on every summand.

We describe the tests for independence. The direct sum in \eqref{hn} uses chosen lifts $V_b$ of the quotients $M_b$. A test projects back to these quotients after putting the variables into rows. Thus we never have to assume that the lifts are closed under symmetric multiplication. Fix a decreasing subdivision $\pi=(a^1,\ldots,a^k)$. Divide each list of variables into consecutive rows of these sizes, restrict a polynomial to these rows and then project each row to its $M_{a^h}$. In a product with another subdivision as columns, group the summands according to the array of colored sizes in the intersections of rows and columns. Within each group the shuffling sign is the product of the row signs times one sign determined by the array. Kernels between different rows are symmetric separately in the variables of each cell. Expanding them as sums of tensors of such symmetric factors, and restricting each column polynomial to its cells, leaves in each row a shuffle product of the cell polynomials. This follows directly from \eqref{shuffle}, because all pairs of cells in a common row and different columns carry exactly the row kernels. In particular the group vanishes in the test if a proper nonempty initial collection of columns in any row has slope greater than that row.
Indeed, if the prefix and the remainder in a row have nonzero sizes $b,c$, then $\mu(b+c)$ is the weighted average of $\mu(b)$ and $\mu(c)$ with positive weights $\lambda(b),\lambda(c)$. Hence $\mu(b)>\mu(b+c)$ implies $\mu(b)>\mu(c)$. Group the factors in the prefix by associativity and do the same for the remainder. Their product belongs to $I_{b+c}$, so the projection of that row is zero.

For example, in two rows and two columns let $b^1,c^1$ be the cell sizes in row one and $b^2,c^2$ those in row two. Apart from inversions inside the rows, precisely the entries of the first column in row two cross those of the second column in row one. The additional sign is
\[
 (-1)^{\sum_i b_i^2 c_i^1},
\]
where the superscripts denote rows. The factors between rows are the kernels from the first column in one row to the second column in the other row. They are symmetric in each cell separately. After expanding them into sums of products of cell polynomials, each summand is a tensor of two row shuffles. The same count applies to each pair of rows and columns in a larger array.

For a surviving array let $x_h$ be the $\lambda$-length occupied in row $h$ by a given column prefix. Its height in that row is at most $\mu(a^h)x_h$, with equality for the empty or full row. For fixed $\sum_h x_h$ the upper bound $\sum_h\mu(a^h)x_h$ is maximized by filling the rows successively from the first. Indeed, if $h<j$, transferring a length $s>0$ from row $j$ to an unfilled row $h$ increases the bound by $s(\mu(a^h)-\mu(a^j))>0$. The only maximizing allocation has all rows before a possible partially filled row full, and all later rows empty. Thus at each column boundary the height is at most the height of $\pi$, and between boundaries the same follows by concavity of $\pi$. For equal polygonal lines the strict breakpoints coincide. At each such breakpoint the unique maximizing allocation fills the corresponding initial rows exactly. Thus the array must be diagonal and the vector subdivisions agree.

To see the last implication, the first column fills the first row and no other row. Subtract this first column from the prefix ending at the second breakpoint. The second column then fills precisely the second row. Repeating gives the assertion for every column, including the last one by the total size. Since the cells record the number of variables of each color, equality here is equality of vectors, not merely equality of lengths.

For this diagonal array the test of the product is its tensor of classes multiplied by the external kernel
\[
                   D_\pi=\prod_{h<j} K(\boldsymbol{\alpha}^{h},\boldsymbol{\alpha}^{j}).
\]
Here $\boldsymbol{\alpha}^h$ denotes the lists in row $h$. We show that multiplication by $D_\pi$ is injective on $T_\pi=\bigotimes_h M_{a^h}$. Fix two rows $h<j$ and two colors $i,l$ with $m_{il}>0$. In their group of kernel factors the term of highest degree in row $h$ is obtained only by selecting the pure power of the first variable in every factor of \eqref{kernel-new}. It is
\[
       \prod_{\alpha\in \boldsymbol{\alpha}_i^h}\alpha^{b_{il}a_l^j}.
\]
Choosing the pure power of the second variable throughout gives, up to the nonzero scalar $K_{il}(0,1)^{a_i^h a_l^j}$, $\prod_{\beta\in \boldsymbol{\alpha}_l^j}\beta^{-b_{li}a_i^h}$, of highest degree in row $j$. Both exponents are nonnegative. For at least two rows each row has size less than $|a|$. By induction either extreme monomial is injective on its row. In a nonzero tensor sum take the component of highest degree in row $h$. Its product with the first extreme monomial is nonzero and no term of smaller row degree can reach this degree. This proves injectivity for the group. Apply it to the groups one at a time. For a single row the multiplier is $1$.

In this argument a homogeneous component in the other rows can be a vector in a quotient. Choose a vector space basis there and write the highest part as a finite sum with distinct basis vectors. At least one coefficient in the selected row is nonzero. The extreme monomial keeps that coefficient nonzero by the induction hypothesis. Linear independence of the other basis vectors prevents cancellation.

In a proposed nonzero relation, collect all terms of the same subdivision into one tensor. Choose a minimal line among those with nonzero tensor and test a subdivision $\pi$ on that line. Every surviving column line must lie below or equal to $\pi$. Minimality excludes a strictly lower line and the preceding allocation excludes every different subdivision of equal height. Thus the only surviving tensor is multiplied by $D_\pi$. Injectivity contradicts its being nonzero. This proves independence.

It remains to prove the assertion on multiplication, since the chosen representatives need not be preserved by ordinary multiplication. Denote the proposed monomial by $P$ and its restriction in row $h$ by $P_h$. For $k\ge2$ the multiplier $D_\pi$ is also injective on
$T_\pi/(P_1\cdots P_k)T_\pi$. In fact use the filtration
\[
 T_\pi\supseteq P_1T_\pi\supseteq P_1P_2T_\pi\supseteq\cdots
       \supseteq P_1\cdots P_k T_\pi .
\]
For the $h$th step multiply by $P_1\cdots P_{h-1}$. By induction this map on $T_\pi$ is injective, and it carries $P_hT_\pi$ onto $P_1\cdots P_hT_\pi$. Hence the quotient of the two consecutive spaces is $T_\pi/P_hT_\pi$, up to the degree shift. Taking a basis in each of the other rows identifies it with the tensor product in which just row $h$ is taken modulo $P_h$. For every pair of rows choose an unquotiented row and take the highest degree in that row. The coefficient is again an injective variable product times a nonzero scalar, using the pure power at the end belonging to the unquotiented row. Every mixed monomial has strictly smaller degree in that row. This is where we need the end coefficient at the second variable as well as the one at the first. This proves injectivity on each successive quotient. To pass to the whole quotient, suppose that $D_\pi f\in P_1\cdots P_kT_\pi$. In particular $D_\pi f\in P_1T_\pi$. Injectivity on $T_\pi/P_1T_\pi$ gives $f\in P_1T_\pi$. If $f\in P_1\cdots P_{h-1}T_\pi$, then
\[
  D_\pi f\in P_1\cdots P_kT_\pi\subseteq P_1\cdots P_hT_\pi .
\]
The class of $f$ in the $h$th successive quotient is therefore killed by $D_\pi$. This class is zero, so $f\in P_1\cdots P_hT_\pi$. Repeating up to $h=k$ gives $f\in P_1\cdots P_kT_\pi$, as required.

We now use this injectivity to remove one subdivision at a time. The issue is that a product of a chosen lift with a symmetric polynomial may cease to be the chosen lift of its class.

Suppose $Pf\in I_a$. Expand $Pf$ by \eqref{hn} and take a minimal polygonal line and a subdivision $\pi$ present in this expansion. It has at least two rows. When the variables are put into rows, $P$ becomes $\prod_h P_h$. Thus the test of $Pf$ is zero modulo $(\prod_h P_h)T_\pi$. By minimality this test is $D_\pi$ times the chosen tensor. Injectivity on the quotient just proved forces the tensor itself to lie in $(\prod_h P_h)T_\pi$. Lift a preimage using the row representatives, and take their shuffle product $g\in I_a$. Subtract $Pg$. Multiplication by $P$ distributes to the $P_h$ on the rows. In each row write the resulting product as its chosen representative plus an element of $I_{a^h}$. The term using only representatives gives the chosen tensor, so it cancels. Every other term contains a factor in some $I_{a^h}$. By the spanning assertion this factor is a sum of decreasing products with at least two parts. Replacing that row by these parts raises its line strictly on an interval. Further straightening never lowers the line. Thus no term of the subdivision just eliminated, or of a lower subdivision, is reintroduced. Successively eliminating the finitely many subdivisions in an order extending increasing height gives $P(f-\sum g)=0$ in $R_a$. Ordinary polynomial multiplication by $P$ is injective there, so $f\in I_a$. This closes the induction.
For the last implication, the equality in $R_a$ is an equality of ordinary polynomials. Since $P$ is a nonzero monomial it implies $f=\sum g$. All the terms $g$ used here are in $I_a$, which proves that the class of $f$ was zero.
\end{proof}

For generic $\theta$ take $\eta=\theta$ and $\lambda(a)=|a|$. Then $H_0(\theta)=1$ since no nonzero index has weight zero. Define
\[
 N_a^- = R_a\Big/\sum_{\substack{b+c=a\\\theta(b)>0}}R_b*R_c,\qquad
 N_a^+ = R_a\Big/\sum_{\substack{b+c=a\\\theta(c)<0}}R_b*R_c.
\]
The other block may be empty and $R_0=\Bbbk$. Write $\mathcal S^\pm=\{a:N_a^\pm\ne0\}$.

\begin{lemma}\label{supports}
We have $\supp H_-(\theta)=\mathcal S^-$ and $\supp H_+(\theta)=\mathcal S^+$. Each of the two supports is closed under addition.
\end{lemma}
\begin{proof}
A product with positive prefix has a vertex of strictly positive height. Straightening it leaves a decreasing product starting with a positive part. Conversely every such product has a positive prefix. For a negative suffix the corresponding vertex lies strictly above the final height, so straightening leaves a negative last part. Conversely that last part is a negative suffix. The quotients thus retain exactly the all-negative and all-positive products, respectively.

In detail, a decreasing list of slopes has a unique cut immediately after its last positive part, allowing an empty list on either side. Its weight is the product in that order by \eqref{shuffle} and the calculation of $\phi$. Hence the two series for $N^+$ and $N^-$ multiply to $H$. Their constant terms are $1$, and every other term has the indicated strict sign. Uniqueness of \eqref{three} identifies them with $H_+(\theta)$ and $H_-(\theta)$, respectively. The Hilbert series in a fixed position has nonnegative coefficients, so it vanishes exactly when that quotient is zero.

We check injectivity of the variable products $P$ of Theorem~\ref{decomp} on each of these quotients. In $N_a^-$, if $\theta(a)>0$ the entire space is killed by the split $(a,0)$. In $N_a^+$ the same holds for $\theta(a)<0$ by the split $(0,a)$. The case $a=0$ is immediate. In the remaining cases the one-part subdivision does not belong to the denominator. Every denominator subdivision therefore has at least two parts. For $N_a^-$ its line has a vertex above height zero. For $N_a^+$ it has a vertex above the final height. Raising a line preserves the corresponding strict inequality.

Suppose $Pf$ lies in the denominator. Take a minimal subdivision in its expansion and restrict to its rows as in the proof of Theorem~\ref{decomp}. Modulo $\prod_hP_h$ the test vanishes, so injectivity of $D_\pi$ there forces the selected tensor to be a multiple of $\prod_hP_h$. Subtract $Pg$ using a lift $g$ of the divided tensor. The chosen subdivision belongs to the denominator, so $g$ does too. All error terms have higher lines and remain in the denominator by the strict inequality above. The finite elimination of Theorem~\ref{decomp} gives $P(f-\sum g)=0$ in $R_a$, hence $f=\sum g$ belongs to the denominator. This proves injectivity on both quotients.

For $a,b\in\mathcal S^-$ restrict to two rows and project to $N_a^-\otimes N_b^-$. Any positive prefix has a positive prefix in at least one row, since their weights add. The cell expansion used in Theorem~\ref{decomp} therefore gives a well-defined map on $N_{a+b}^-$. The class of $\Delta_a$ in $N_a^-$ is nonzero, since it generates $R_a$ over $S_a$ and the denominator is stable under $S_a$. The same holds for $\Delta_b$. The image of $\Delta_{a+b}$ is their tensor times the product of the same-color differences across the rows. Its highest degree in the first row multiplies, up to sign, by $\prod_i\prod_{\alpha\in \boldsymbol{\alpha}_i^1} \alpha^{b_i}$, where $b_i$ here counts the slots of color $i$ in the second row. This multiplication is injective by the preceding paragraph. The image is nonzero. In the positive case a negative suffix is negative in some row, and the identical restriction and highest-degree test apply to $N_a^+\otimes N_b^+$. This proves additivity.
\end{proof}

\section{One marked position and the coefficient formula}\label{sec:mark}

Fix $u\in\Z^m$. We want to replace the ordinary series of Section~\ref{sec:poly} by a series whose term at position $a$ has exponent $u-a\bt^t$. For this purpose we insert one mark. The powers contributed on its two sides are determined by the positive and negative parts of the entries of $u$. Put
\[
 P_a=\prod_{i=1}^n\prod_{j=1}^{a_i} \alpha_{ij}^{[u_i]_+},
 \qquad Q_a=\prod_{i=1}^n\prod_{j=1}^{a_i} \alpha_{ij}^{[-u_i]_+}.
\]
Here $P_a,Q_a$ are monomials in the colored variables, whereas $P_h^{(k)}(t)$ is the one-variable factor used in mutation. Introduce a further color $*$ occurring once, with no variable. An ordinary variable $\alpha$ of color $i$ before the mark contributes $\alpha^{[-u_i]_+}$, and one after the mark contributes $\alpha^{[u_i]_+}$. Thus a marked row with ordinary vector $a$ has full space $R_a$ as a vector space. In this row we shall also use the smaller space
\begin{equation}\label{marked}
 \T_a=\sum_{b+c=a}(Q_b R_b)*(P_c R_c)\ \subseteq R_a ,
\end{equation}
where the product on the right is the ordinary shuffle. This is the span obtained by placing ordinary blocks on the two sides of the empty mark. It is stable under $S_a$ and under adjoining ordinary blocks using the marked rules. We use $\star$ for a product involving a marked block. Thus $f\star g=(Q_b f)*g$ if $f\in R_b$ is ordinary and $g$ is marked, and $g\star f=g*(P_b f)$. Associativity follows from the pairwise definition.
For instance, put one letter of color $i$ to the left of the mark and one of color $j\ne i$ to its right. If both input powers are zero, the result is $\alpha^{[-u_i]_+}\beta^{[u_j]_+}K_{ij}(\alpha,\beta)$. For equal colors the two assignments have opposite signs and give $\alpha^{[-u_i]_+}\beta^{[u_i]_+}-\beta^{[-u_i]_+}\alpha^{[u_i]_+}$. Thus the mark changes powers and leaves the inversion count on ordinary letters unchanged.

For a single letter of color $i$ we can compute the quotient below directly. In the variable $\alpha=\alpha_{i1}$ the two orders span
\[
 \alpha^{[-u_i]_+}\Bbbk[\alpha]+\alpha^{[u_i]_+}\Bbbk[\alpha]=\Bbbk[\alpha],
\]
since at least one of the two exponents is zero. Killing the terms in which the letter precedes the mark leaves $\Bbbk[\alpha]/(\alpha^{[-u_i]_+})$. This space is zero when $u_i\ge0$. When $u_i=-r<0$ it has basis $1,\alpha,\ldots,\alpha^{r-1}$.

\begin{lemma}\label{markeddecomp}
The decreasing decomposition of Theorem~\ref{decomp} holds in mark degree one, both for the full marked spaces and for $\T$. The marked row quotient is formed in the chosen space by the sums of products for which the first part has strictly larger slope than the second.
\end{lemma}
\begin{proof}
Assign a positive $\lambda$-length and any real $\eta$-weight to the mark. A marked block of ordinary size $b$ has slope $(\eta(*)+\eta(b))/(\lambda(*)+\lambda(b))$. With no ordinary letters there is just the mark, so the assertion holds and the only representative is $1$. On restricting a member of $\T_a$ to rows with the mark assigned to one of them, the image lies in the tensor product of $\T$ in that row and the ordinary spaces in the other rows. To check this, expand \eqref{marked} by its two columns. For each fixed array of intersections the cross-row multipliers are symmetric in the cells. In the marked row the left cell still carries its $Q$ and the right cell its $P$. Absorbing the symmetric factors in the cells leaves exactly products in \eqref{marked}. This proves the assertion also when one cell is empty.

For example, if the left ordinary list splits as $\boldsymbol{\beta}^1\sqcup \boldsymbol{\beta}^2$ and the right list as $Z^1\sqcup Z^2$, with the mark in row two, then
\[
 Q(\boldsymbol{\beta}^1\sqcup \boldsymbol{\beta}^2)P(Z^1\sqcup Z^2)
 =Q(\boldsymbol{\beta}^1)P(Z^1)\,Q(\boldsymbol{\beta}^2)P(Z^2),
\]
where $Q$ and $P$ denote the products just defined on the indicated lists. The first two factors are ordinary polynomial multipliers in row one. The other two are exactly the factors required for the mark in row two. No division by a variable is involved.

For spanning, start with a product with a strict downward bend. Decompose its two factors by induction, using Theorem~\ref{decomp} on the ordinary factor and induction on the number of ordinary variables on the marked factor. Straighten every adjacent nondecreasing pair. If one member contains the mark, its union with the other is a proper marked part and has fewer ordinary variables. The height increases or an equal-slope pair merges, just as for ordinary factors. For the row test, put the mark in the intersection of its prescribed row and column. By the restriction just proved the marked cell still gives an allowed factor. If a column prefix exceeds the slope of its row, projecting that row kills the term. The length allocation argument applies to the full lengths including that of the mark. Hence equal polygons force the same diagonal array, including the position of the mark. For a diagonal test we must check injectivity of the external factors on the tensor of the row quotients.
For any two rows $h<j$ choose an unmarked one. Consider the product of the $K_{il}$ between color $i$ in row $h$ and color $l$ in row $j$ for an arrow $i\to l$. If row $h$ is chosen, the term of highest degree there is
\[
       \prod_{\alpha\in\boldsymbol{\alpha}_i^h}\alpha^{b_{il}a_l^j}.
\]
If row $j$ is chosen, the term of highest degree there is
\[
       K_{il}(0,1)^{a_i^h a_l^j}
             \prod_{\beta\in\boldsymbol{\alpha}_l^j}\beta^{-b_{li}a_i^h}.
\]
In either case its action on the other row is scalar, and the scalar is nonzero by \eqref{kernel-new}. All remaining terms have strictly smaller degree in the chosen row. By Theorem~\ref{decomp} the displayed term acts injectively there, so the highest nonzero component of a tensor in that row cannot disappear. A factor contributed by the mark itself is $Q$ on a preceding ordinary row or $P$ on a following ordinary row. It acts injectively by the same theorem. The row quotients admit these symmetric multipliers by the stability of the defining product spaces. Applying the factors successively proves injectivity without any assumption on multiplication in the marked quotient.

In a putative relation choose a minimal polygonal line carrying a nonzero tensor and a subdivision on it with such a tensor. The row test kills all other subdivisions by the prefix and equality criteria above. It sends the selected tensor to its product with the injective external factors, a contradiction. This proves both decompositions.
\end{proof}

In the following quotients the second factor carries the mark.
\[
 \U_a=\T_a\Big/\sum_{0<b\le a}R_b\star\T_{a-b},\qquad
 W_a=R_a\Big/\sum_{0<b\le a}R_b\star R_{a-b}.
\]
The denominator of the first quotient consists of words having a nonempty ordinary block before the mark. Indeed, such a word can be split immediately after this block. Conversely each product in the denominator has such a block. Hence the classes in $\U_a$ are spanned by the words starting with the mark. In particular, $\U_0=W_0=\Bbbk$ with generator the mark alone.
Here $0<b\le a$ means $0\ne b\le a$ componentwise. The last $R_{a-b}$ is the full marked space. Define
\[
 \psi_u(a)=\phi(a)-\sum_i d_i|u_i|a_i,\qquad
 \widehat F(u)=\sum_{a\ge0}v^{\psi_u(a)}\Hilb(\U_a;v^2)M(u-a\bt^t).
\]
This is a formal series. We shall prove $\widehat F(u)=F_S(u)$ by comparing the two coefficient formulas in Theorem~\ref{duality}. All identities are valid coefficientwise over $\Q((v))$. The weight $v^{\psi_u(a)+2h} M(u-a\bt^t)$ of a marked element of degree $h$ is multiplicative with the ordinary weights in the appropriate order. Indeed for an ordinary vector $b$ on the left the additional exponent is
\[
 2\sum_i d_i [-u_i]_+ b_i-\sum_i d_i|u_i|b_i
    =-\sum_i d_i u_i b_i=\Lambda(-b\bt^t,u).
\]
On the right it is $2\sum_i d_i [u_i]_+ b_i-\sum_i d_i|u_i|b_i=\Lambda(u,-b\bt^t)$.

For instance, when $u_i=-r<0$ the single-letter calculation gives weight
\[
 v^{d_i(1-r)}\sum_{j=0}^{r-1}v^{2d_i j}
 =\sum_{j=1}^{r}v^{d_i(2j-r-1)}
 =[t]P_r^{(i)}(t)
\]
at position $\e_i$. This also checks the sign of the shift in $\psi_u$.

\begin{proposition}\label{readout}
Let $\theta$ be generic. Fix $a$ and consider the box $0\le b\le a$. Set $\eta(*)=0$, $\lambda(*)=N$, $\eta(b)=\theta(b)$ and $\lambda(b)=|b|$. Take $N$ large enough that every marked block has slope strictly between the two classes of ordinary slopes in this box. Let $C_a(\theta)$ be the marked row quotient of $\T_a$ for these slopes. Explicitly,
\[
 C_a(\theta)=\T_a\Big/
 \left(\sum_{\substack{0<b\le a\\ \theta(b)>0}}R_b\star\T_{a-b}
       +\sum_{\substack{0<b\le a\\ \theta(b)<0}}\T_{a-b}\star R_b\right).
\]
Then
\begin{equation}\label{count}
 [M(u-a\bt^t)]\Ad_{H_-(\theta)}\widehat F(u)
       =v^{\psi_u(a)}\Hilb(C_a(\theta);v^2).
\end{equation}
\end{proposition}
\begin{proof}
First give all ordinary colors numerator and denominator $1$, and the mark numerator zero and denominator $1$.
The slope of an ordinary block is $1$, whereas that of a marked block of size $c$ is $|c|/(1+|c|)<1$.
A decreasing decomposition therefore consists of a marked block alone or one ordinary block followed by the marked block.
The marked quotient is precisely $\U_c$. Summing these products over $b+c=a$, including $b=0$, and applying Lemmas~\ref{hilbr} and~\ref{markeddecomp} gives the total weighted series $H\widehat F(u)$ of $\T$.

For $a\ne0$ choose $N>0$ so that
\[
 N\min_{0<b\le a}|\mu(b)|>\max_{0\le b\le a}|\theta(b)|,\qquad
 \mu(b)=\theta(b)/|b|\quad (b\ne0).
\]
For every $0\le c\le a$ and every $0<b\le a$ the marked slope satisfies
\[
 \left|\frac{\theta(c)}{N+|c|}\right|
 \le\frac{\max_{0\le d\le a}|\theta(d)|}{N}<|\mu(b)|.
\]
Hence in a decreasing split with an ordinary block on the left, the block must have positive weight. If it is on the right it must have negative weight. This proves the displayed description of the quotient. In a full decreasing decomposition the mark separates all positive ordinary blocks from all negative ones. Conversely any two such decreasing lists and a representative of the intervening marked quotient give an allowed decomposition.

Let $C$ denote the sum of the weights of these marked representatives in the box, with the weight of a row of size $b$ and degree $h$ equal to $v^{\psi_u(b)+2h}M(u-b\bt^t)$. Count the same tuples of determinant coordinates by the two decompositions. Lemmas~\ref{hilbr} and~\ref{markeddecomp} give, within the box,
\begin{eqnarray*}
 H\widehat F(u)&=&H_+(\theta)C H_-(\theta),\\
 H_-(\theta)\widehat F(u)&=& C H_-(\theta),\\
 H_-(\theta)\widehat F(u)H_-(\theta)^{-1}&=& C .
\end{eqnarray*}
For the second equality use $H=H_+H_-$ and multiply on the left by $H_+^{-1}$. For the last multiply on the right by $H_-^{-1}$. The inverse series have constant term 1 and nonnegative displacement indices. A sum giving an index at most $a$ uses only indices at most $a$. Thus the truncation is valid in each of these products. Reading the coefficient of $M(u-a\bt^t)$ proves \eqref{count}. For $a=0$ only the empty ordinary lists occur and both sides equal 1.
\end{proof}

\begin{lemma}\label{injection}
The natural map $\U_a\longrightarrow W_a$ is injective. Its image is the image of $P_a R_a$.
\end{lemma}
\begin{proof}
Inclusion $\T_a\subseteq R_a$ sends each relation of $\U_a$ to a relation of $W_a$. A representative $f\in\T_a$ maps to zero exactly when it lies in the denominator of $W_a$. Two such representatives determine the same element of the kernel exactly when their difference lies in the denominator of $\U_a$. Thus the kernel is zero precisely when
\[
 \T_a\cap\left(\sum_{0<b\le a}R_b\star R_{a-b}\right)
       =\sum_{0<b\le a}R_b\star\T_{a-b}.
\]
Here the second factor in each product carries the mark. Every summand on the right lies in $\T_a$ by stability under left multiplication, and lies in the sum on the left since $\T_{a-b}\subseteq R_{a-b}$. We prove the reverse inclusion.

Use the first slopes in the proof of Proposition~\ref{readout} for the full marked space. For every $c$ choose representatives $V'_c$ of $W_c$ by first lifting a basis of $\im(\T_c\to W_c)$ inside $\T_c$, then extending to a basis. We have
\[
                  R_a=\bigoplus_{b+c=a} R_b\star V'_c .
\]
Let $f\in\T_a$ map to zero in $W_a$. Its component with $b=0$ vanishes. Among its nonzero components choose one with smallest $|b|$. Restrict to two rows of sizes $b,c$, the second marked, and project the second row to $W_c$. If any part of a first block of the expansion enters the second row it is killed there by the nonempty left factor, by the cell expansion of Theorem~\ref{decomp}. Write $b'$ for the size of a surviving first block. Since all its slots are in the first row, $b'\le b$. Minimality gives $|b'|\ge |b|$. Equality of the sums with componentwise inequality forces $b'=b$, so the first row is filled exactly. Thus only the selected component contributes. Its tensor is multiplied by $Q_b K(\boldsymbol{\alpha}^1,\boldsymbol{\alpha}^2)$.

By the restriction assertion of Lemma~\ref{markeddecomp} the result lies in
$R_b\otimes\im(\T_c\to W_c)$. The external multiplier acts injectively on
\[
             R_b\otimes\big(W_c/\im(\T_c\to W_c)\big).
\]
Indeed the image in $W_c$ is stable under symmetric multiplication, so the multiplier acts on this quotient. The term of highest first-row degree in $Q_bK(\boldsymbol{\alpha}^1,\boldsymbol{\alpha}^2)$ is
\[
 Q_b\prod_i\prod_{\alpha\in \boldsymbol{\alpha}_i^1}\alpha^{\sum_{j>i} b_{ij}c_j}.
\]
It is obtained by using $K_{ij}(\alpha,0)=\alpha^{b_{ij}}$ for every arrow. It acts on $R_b$ by multiplication by a nonzero monomial and acts as the identity on the second row. For a nonzero tensor take its part of highest first-row degree. Multiplication by the displayed monomial keeps that part nonzero, and no other term reaches the same degree. This proves the asserted injectivity.

To recover the original component, expand its tensor in a basis of $R_b$ in the first row. If a coefficient in the second row were outside $\im(\T_c\to W_c)$, the projected tensor would be nonzero. Injectivity would then give a nonzero projected test, contrary to the restriction assertion. Therefore every second-row coefficient belongs to this image.

By the choice of $V'_c$, the lifts of these coefficients belong to $\T_c$. The selected component therefore lies in $R_b\star\T_c$. Since $b\ne0$, subtracting it leaves the class in $\U_a$ unchanged. It also removes precisely one component of the direct sum. There are only finitely many $b\le a$, so repetition proves the reverse inclusion. Finally, the summands of \eqref{marked} with $b\ne0$ vanish in $W_a$. The summand with $b=0$ is exactly $P_a R_a$, proving the assertion about the image.
\end{proof}

\section{Monic division and the support of the marked quotient}\label{sec:cut}

Our purpose is to compare the quotient of marked words with the finite ring in \eqref{finite-ring}. First we determine the relations in $W_a$. We then describe a basis and a pairing by division by monic polynomials. Finally we use the pairing to decide when the image of $P_a$ is zero and to compute its graded dimensions.

Dividing an alternating polynomial by $\Delta_a$ identifies $R_a$ with $S_a$. In symmetric coordinates the product of two elements of sizes $b,c$ takes the form
\begin{equation}\label{symm}
 \sum_{\boldsymbol{\beta}\sqcup Z=\boldsymbol{\alpha}}
 \frac{f(\boldsymbol{\beta})g(Z)K(\boldsymbol{\beta},Z)}
 {\prod_i\prod_{\beta\in \boldsymbol{\beta}_i,z\in Z_i}(\beta-z)}
\end{equation}
up to the constant sign $(-1)^{\sum_i b_i c_i}$. Indeed place the $\boldsymbol{\beta}_i$ positions first and the $Z_i$ positions last in $\Delta_a$. The sign of this permutation cancels the shuffle sign. Cancelling the two within-list Vandermondes leaves one factor $z-\beta$ in the denominator for each pair across the split. Replacing it by $\beta-z$ gives the indicated common sign. We use only the image space when ignoring this sign. Write $b\cut a$ if $0\le b\le a$ and $\Delta_a$ belongs to the span of $R_b*R_{a-b}$. Equivalently \eqref{symm} with sizes $b,a-b$ can give a nonzero constant. Indeed homogeneous terms of output degree zero suffice, and a sum giving a nonzero constant has at least one nonzero summand of degree zero. Moreover we may take $g=1$. Express the elementary symmetric functions of $Z_i$ in those of $\boldsymbol{\alpha}_i,\boldsymbol{\beta}_i$ by dividing the monic polynomial with roots $\boldsymbol{\alpha}_i$ by the one with roots $\boldsymbol{\beta}_i$. Each term containing a global multiplier of positive degree leaves an output of negative degree and hence zero. We shall use
\begin{equation}\label{negative}
 f\in\mathcal S^-,\quad 0\ne a\cut f\quad\Longrightarrow\quad\theta(a)<0.
\end{equation}
In fact a positive prefix would kill $\Delta_f$ in $N_f^-$, and genericity rules out equality.

For example, in one color with two entries and one slot on each side of the split, taking $f(\beta)=\beta$, $g(z)=1$ in \eqref{symm} gives
\[
 \frac{\alpha_1}{\alpha_1-\alpha_2}+\frac{\alpha_2}{\alpha_2-\alpha_1}=1.
\]
Here the denominators cancel only after the two choices have been added. More generally the result before division is alternating, so the Vandermonde divides it. We always form the polynomial sum before specializing any two entries to the same value.

For the list polynomials $D_{\boldsymbol{\alpha}_i}$ of Section~\ref{sec:seed}, put
\[
 G_i(t)=t^{[-u_i]_+}\prod_{j>i}\prod_{\beta\in \boldsymbol{\alpha}_j}K_{ij}(t,\beta),\qquad
 N_i=[-u_i]_++\sum_{j>i} b_{ij} a_j.
\]
The degree of $K_{ij}(t,\beta)$ in $t$ is $b_{ij}$ for $j>i$, so $N_i$ is the degree of $G_i$ in $t$. For a monic divisor, repeatedly subtract its multiple cancelling the largest remaining power of $t$. This gives the unique remainder of degree less than that of the divisor, also when the coefficient ring has zero divisors. Let $J_a\subset S_a$ be generated by the coefficients of the remainders of $G_i$ upon division by $D_{\boldsymbol{\alpha}_i}$, for $1\le i\le n$.

For instance, division by $D_{\boldsymbol{\alpha}_i}(t)=t-\alpha$ gives the single relation $G_i(\alpha)=0$. If $a_i=2$, use
\[
 t^2=(\alpha_{i1}+\alpha_{i2})t-\alpha_{i1}\alpha_{i2}\pmod {D_{\boldsymbol{\alpha}_i}(t)}
\]
to reduce every higher power. The two relations are the coefficients of $1$ and $t$ in the result. No inverse of a difference of two variables is needed for this division.

\begin{lemma}\label{full}
In symmetric coordinates $W_a=S_a/J_a$. Hence $\U_a$ is identified with the ideal generated by $P_a$ in this quotient.
\end{lemma}
\begin{proof}
Every $R_b$ is spanned by products of one-variable factors, since we can use decreasing color order and alternate the chosen powers within each color. Associativity shows that the denominator defining $W_a$ is generated by one-variable left products. For color $i$, \eqref{symm} gives their images as sums
\begin{equation}\label{lag}
       \sum_{\alpha\in \boldsymbol{\alpha}_i}\frac{\alpha^h G_i(\alpha)}{D'_{\boldsymbol{\alpha}_i}(\alpha)} .
\end{equation}
Here $D'_{\boldsymbol{\alpha}_i}(\alpha)=\prod_{\beta\in \boldsymbol{\alpha}_i,\ \beta\ne \alpha}(\alpha-\beta)$ for independent variables. Symmetric multipliers in the remaining variables can be expressed in $\alpha$ and the full symmetric functions by dividing $D_{\boldsymbol{\alpha}_i}(t)$ by $t-\alpha$. Conversely the image is stable under full symmetric multiplication.

To see this reduction explicitly, the elementary symmetric polynomial of order $l$ in the entries apart from $\alpha$ is the corresponding polynomial on the full list minus $\alpha$ times the polynomial of order $l-1$ on the smaller list. Starting with order zero gives the assertion by induction. Hence powers $\alpha^h$, $h\ge0$, suffice in \eqref{lag}.

Suppose $a_i>0$. To compute the remainder of $t^hG_i(t)$ modulo $D_{\boldsymbol{\alpha}_i}(t)$, form
\[
 \sum_{\alpha\in \boldsymbol{\alpha}_i} \alpha^hG_i(\alpha)
                \prod_{\beta\in \boldsymbol{\alpha}_i,\ \beta\ne \alpha}\frac{t-\beta}{\alpha-\beta}.
\]
Its degree is less than $a_i$, and at each $\alpha$ exactly one summand survives with value $\alpha^hG_i(\alpha)$. Thus it is the remainder and its top coefficient is \eqref{lag}. The equality holds first for independent variables and then as a polynomial identity by monic division. To see that these coefficients generate $J_a$, write $G_i\bmod D_{\boldsymbol{\alpha}_i}=\sum_{l=0}^{a_i-1}c_l t^l$. At $h=0$ the top coefficient is $c_{a_i-1}$. At $h=1$ it is $c_{a_i-2}$ plus a multiple of $c_{a_i-1}$ if $a_i\ge2$. For $0\le h<a_i$ the term $l=a_i-1-h$ contributes $c_l$ with coefficient 1. Smaller $l$ cannot reach the top degree and larger $l$ have already been recovered. Thus all remainder coefficients are obtained successively. Larger $h$ give combinations of the same coefficients. For $a_i=0$ the divisor is 1 and there is no relation. This proves the assertion on $W_a$. Apply Lemma~\ref{injection}.
\end{proof}

We record the precise finite division argument, including the case of a coefficient ring with zero divisors.

\begin{lemma}\label{monic}
Let $G(t)$ be monic of degree $N$ over a commutative $\Bbbk$-algebra $A$. Let $\boldsymbol{\alpha}=(\alpha_1,\ldots,\alpha_r)$ and take the symmetric polynomial ring over $A$ modulo the coefficients of $G\bmod D_{\boldsymbol{\alpha}}$. The quotient is zero if $r>N$. Otherwise it is free over $A$ with basis
\[
       s_E=\frac{\det(\alpha_j^{e_i})}{\Delta(\boldsymbol{\alpha})},\qquad
       0\le e_1<\cdots<e_r<N.
\]
For $r=0$ use the basis $1$. The coefficient of the last basis vector, $E=(N-r,\ldots,N-1)$, is
\begin{equation}\label{res}
 \mathcal I_{G,r}(\phi)=[\alpha_1^{-1}\cdots \alpha_r^{-1}]
       \Delta(\boldsymbol{\alpha})\phi(\boldsymbol{\alpha})\prod_{j=1}^r\frac{\alpha_j^{r-j}}{G(\alpha_j)} ,
\end{equation}
where each reciprocal is expanded at infinity. Explicitly, factor out $\alpha_j^N$ from $G(\alpha_j)$, then invert the remaining series of constant coefficient 1 by the geometric series. Only finitely many powers can contribute to the displayed coefficient. The pairing $(\phi,\xi)\mapsto\mathcal I_{G,r}(\phi\xi)$ is perfect, that is, it identifies the quotient with its $A$-linear dual.
\end{lemma}
\begin{proof}
For $r=0$ the empty product gives $1$ and the pairing is multiplication in $A$. For $r>N$ the remainder of $G$ is $G$ itself, so the remainder ideal contains its leading coefficient $1$. Assume $1\le r\le N$. Multiply a symmetric polynomial $\phi$ by $\Delta(\boldsymbol{\alpha})$ and reduce successively modulo $G(\alpha_1),\ldots,G(\alpha_r)$. The result is alternating. Every exponent is between $0$ and $N-1$. If two coincide, interchanging the corresponding variables fixes the monomial but reverses its coefficient. The coefficient is therefore zero. Each remaining orbit gives a scalar multiple of one alternating determinant. We must check that division of this reduced polynomial by $\Delta$ still represents $\phi$ in the quotient.

Write the difference between $\Delta\phi$ and its reduction as $\sum_j G(\alpha_j)h_j(\boldsymbol{\alpha})$. The reduction commutes with permuting the variables, since the same monic polynomial is used in each variable. Thus the difference is unchanged by applying the signed average over all permutations. In the average, first fix the variable $\alpha$ carrying $G(\alpha)$ and alternate in the other variables. This produces their Vandermonde times a symmetric polynomial in those variables. After division by $\Delta$ the missing factors are exactly $\prod_{\beta\ne \alpha}(\alpha-\beta)$ up to a common sign. Express the symmetric polynomial in the remaining entries in terms of $\alpha$ and the full symmetric functions, as above. Term by term we obtain symmetric multiples of \eqref{lag}, which belong to the remainder ideal. Division by $\Delta$ here is unambiguous over $A$, since every difference $\alpha_j-\alpha_i$ is monic in $\alpha_j$ and hence is a non-zero-divisor. Thus the polynomials $s_E$ span the quotient.

The functional \eqref{res} kills every multiple of every remainder coefficient. Indeed by \eqref{lag} multiplying such a generator by $\Delta$ expresses the result as a sum of $G(\alpha_j)$ times polynomials, which cannot contribute the exponent $-1$ in $\alpha_j$ after cancellation. For the reduced determinant the exponent assigned to $\alpha_j$ must be at least $N-r+j-1$. For $j=r$ only $N-1$ can occur. For $j=r-1$ only $N-2$ remains, and continuing backwards forces $N-r,\ldots,N-1$ in that order. Each reciprocal then contributes its leading term, giving 1. When $r>N$, the first variable already has exponent at least $r-1-N\ge0$ in the expansion of \eqref{res}. This gives zero as required for the zero quotient.

For example, let $G(t)=t^3$ and $r=2$. The exponent lists $(0,1),(0,2),(1,2)$ give $1,\alpha_1+\alpha_2,\alpha_1\alpha_2$, respectively. The functional takes the coefficient of $\alpha_1^{-1}\alpha_2^{-1}$ in
\[
 (\alpha_2-\alpha_1)\phi(\alpha_1,\alpha_2)\alpha_1^{-2}\alpha_2^{-3}.
\]
Equivalently it takes the coefficient of $\alpha_1 \alpha_2^2$ in $(\alpha_2-\alpha_1)\phi$. The three values are $0,0,1$, respectively.

For $F=(f_1,\ldots,f_r)$ put $F^\vee=(N-1-f_r,\ldots,N-1-f_1)$. Averaging \eqref{res} over all permutations replaces $\Delta(\boldsymbol{\alpha})\prod_j \alpha_j^{r-j}$ by $(-1)^{r(r-1)/2}\Delta(\boldsymbol{\alpha})^2/r!$. Expand the two determinants of $s_E s_{F^\vee}$ and reverse the rows of the second. Row reversal has sign $(-1)^{r(r-1)/2}$, cancelling the preceding sign. In a pair of permutations prescribe which exponent $N-1-f_j$ is matched to each $e_i$. There are $r!$ ways to assign the resulting pairs to the variables. All have the same product of signs, namely the sign of the matching, and the same extracted coefficient. This cancels $1/r!$. Summing over the matchings gives
\[
 \mathcal I_{G,r}(s_E s_{F^\vee})=
 \det\left([t^{-1}]\frac{t^{e_i+N-1-f_j}}{G(t)}\right)_{i,j=1}^r .
\]
Since $1/G(t)$ begins with $t^{-N}$, an entry is zero when $e_i<f_j$ and is $1$ when $e_i=f_j$. If $e_i<f_i$ for even one $i$, then $e_l\le e_i<f_i\le f_j$ for all $l\le i$ and $j\ge i$. Thus the first $i$ rows can use only $i-1$ columns in a nonzero permutation term. The determinant vanishes. If $E=F$ the inner determinant is lower triangular with diagonal $1$. Order the lists by any total order extending componentwise comparison. The resulting pairing matrix, with columns indexed by $F$ using $s_{F^\vee}$, is triangular with diagonal $1$. Its determinant is a unit in $A$. Pairing a proposed relation with all $s_{F^\vee}$ and multiplying by the inverse matrix gives zero for every coefficient. This proves independence. Since $F\mapsto F^\vee$ permutes the lists, the same matrix identifies the quotient with its dual.
\end{proof}

Since $G_i$ uses only later colors as coefficients, the full quotient is obtained by adjoining the colors from $n$ down to 1 using Lemma~\ref{monic}. Nonvanishing requires $a_i\le N_i$. First $a_n\le [-u_n]_+$. Once the later coordinates have been bounded, inserting their upper bounds in $[-u_i]_++\sum_{j>i}b_{ij}a_j$ gives a bound for $a_i$, since every $b_{ij}$ used here is nonnegative. Descending to $1$ gives a finite box. In each multidegree the quotient has finite dimension. In particular $\widehat F(u)$ is a finite Laurent sum with coefficient 1 at $M(u)$. Denote by $\mathcal I_W$ the composition of the functionals \eqref{res} in order $1,\ldots,n$. It pairs $W_a$ perfectly over $\Bbbk$. Indeed a nonzero coefficient in a free basis can first be extracted with the dual basis and then paired nontrivially over the coefficient ring by induction. On a zero quotient we use the zero functional.

\begin{proposition}\label{cutprop}
Let $u\in\Z^m$ and $f=f(u)$. For every $a\in\N^n$ we have
\[
                 \U_a\ne0\quad\Longleftrightarrow\quad
                 a\le f\ \hbox{ and }\ a\cut f .
\]
\end{proposition}
\begin{proof}
Keep $u$ arbitrary. For $1\le i\le n$ put
\[
 \delta_i=\left[u_i-\sum_{j>i}b_{ij}f_j\right]_+ .
\]
By \eqref{boxrec}, $u_i=-f_i+\sum_{j>i}b_{ij}f_j+\delta_i$ and $\delta_i f_i=0$. These equalities hold for every $u$, whether or not it is the minimum exponent of a cluster monomial.

By Lemma~\ref{full}, $\U_a$ is nonzero if and only if $P_a$ is nonzero in $W_a$. By the perfect pairing on $W_a$ this is equivalent to the existence of $\phi\in S_a$ such that $\mathcal I_W(P_a\phi)\ne0$. For $a\le f$, use a complementary list $\boldsymbol{\beta}_i$ of size $f_i-a_i$ for each color, determined in symmetric coordinates by
\[
                 D_{\boldsymbol{\alpha}_i}(t)D_{\boldsymbol{\beta}_i}(t)=t^{f_i}.
\]
Symmetric functions of $\boldsymbol{\beta}_i$ are interpreted by monic division. Let $\mathcal I_f$ use $G(t)=t^{f_i}$ at each color in \eqref{res}. We claim that for every $\phi\in S_a$
\begin{equation}\label{cutid}
       \mathcal I_W(P_a\phi)=
       \mathcal I_f\left(\phi\prod_{i<j}K_{ij}(\boldsymbol{\alpha}_i,\boldsymbol{\beta}_j)\right),
\end{equation}
where a kernel on lists means its product over pairs.

For a polynomial $\Phi$ symmetric separately in the lists of colors $i,\ldots,n$, set
\[
 T_i\Phi=\mathcal I_{G_i,a_i}
   \left(\Phi\prod_{\alpha\in\boldsymbol{\alpha}_i}\alpha^{[u_i]_+}\right).
\]
Compute this coefficient before imposing any relations on the later colors. Since $G_i$ is monic with coefficients symmetric in the later lists, $T_i\Phi$ is a polynomial in their elementary symmetric functions. For $a_i=0$ the operation is the identity. The other factors of $P_a$ can be taken outside the extraction at color $i$ if they involve only later lists. Thus
\[
          \mathcal I_W(P_a\phi)=T_n\cdots T_1\phi .
\]

Fix $i$ and suppose only that $a_j\le f_j$ for $j>i$. Work in the complementary quotients for these later colors. For an indeterminate $t$ and $j>i$ we have
\[
 K_{ij}(t,\boldsymbol{\beta}_j)K_{ij}(t,\boldsymbol{\alpha}_j)
       =K_{ij}(t,0)^{f_j}=t^{b_{ij}f_j}.
\]
Indeed, the product is symmetric in the union of the two lists, whose elementary symmetric functions of positive order vanish. It therefore has the value obtained by setting the whole union equal to zero. The last equality uses \eqref{kernel-new} for an arrow and $K_{ij}=1$ if $b_{ij}=0$. Neither list separately needs to have vanishing elementary symmetric functions.

Each $K_{ij}(t,\boldsymbol{\alpha}_j)$ is monic in $t$, so we may invert it at infinity even over a ring with zero divisors. Using the formula for $u_i$ gives
\begin{eqnarray}
 \frac{t^{[u_i]_+}}{G_i(t)}
 &=&\frac{t^{u_i}}{\prod_{j>i}K_{ij}(t,\boldsymbol{\alpha}_j)}
     \nonumber\\
 &=&t^{u_i-\sum_{j>i}b_{ij}f_j}\prod_{j>i}K_{ij}(t,\boldsymbol{\beta}_j)
     \nonumber\\
 &=&\frac{t^{\delta_i}}{t^{f_i}}\prod_{j>i}K_{ij}(t,\boldsymbol{\beta}_j).
 \label{extract-general}
\end{eqnarray}
Apply \eqref{extract-general} at each entry of $\boldsymbol{\alpha}_i$ in \eqref{res}. Coefficient extraction commutes with passage to the later quotients because each required coefficient of a monic reciprocal is a finite polynomial in its coefficients. Hence the image of $T_i\Phi$ there is
\begin{equation}\label{extract-step}
 \mathcal I_{t^{f_i},a_i}\left(
 \Phi\prod_{\alpha\in\boldsymbol{\alpha}_i}\alpha^{\delta_i}
 \prod_{j>i} K_{ij}(\boldsymbol{\alpha}_i,\boldsymbol{\beta}_j)\right).
\end{equation}
For $a_i>f_i$ we read the right hand side directly as the coefficient in \eqref{res}. It uses no complementary list of color $i$.

For any $i$ such that $a_j\le f_j$ for all $j\ge i$, we have $a_j\delta_j=0$ for every such $j$. In particular the first product in \eqref{extract-step} equals $1$. Put
\[
 K^{[i]}=\prod_{i\le p<j\le n} K_{pj}(\boldsymbol{\alpha}_p,\boldsymbol{\beta}_j)
\]
and let $\mathcal I_{f,\ge i}$ be the composition of the functionals for $t^{f_j}$ on colors $j=i,\ldots,n$. We prove by descending induction that
\[
          T_n\cdots T_i\Phi=\mathcal I_{f,\ge i}(K^{[i]}\Phi).
\]
For $i=n+1$ both operations are the identity and the product is empty. Assume the assertion for $i+1$ and apply it to the polynomial $T_i\Phi$. In the resulting expression $\mathcal I_{f,\ge i+1}(K^{[i+1]}T_i\Phi)$ we can replace $T_i\Phi$ by \eqref{extract-step}, since the functional factors through the later quotients. The factor $K^{[i+1]}$ is independent of color $i$, so it may be taken inside the extraction for that color. Its product with the remaining factors in \eqref{extract-step} is exactly $K^{[i]}$. This proves the induction step. Taking $i=1$ when $a\le f$ gives \eqref{cutid}.

Suppose instead that $a\not\le f$, and take the largest $i$ with $a_i>f_i$. Set $\Phi=T_{i-1}\cdots T_1\phi$, with $\Phi=\phi$ for $i=1$. All later colors satisfy their bounds, so the descending induction just proved applies from $i+1$ onward. It suffices to show that the image of $T_i\Phi$ in the later quotients is zero. In \eqref{extract-step} the numerator is a polynomial, including the factor with exponent $\delta_i\ge0$. In \eqref{res} for $G(t)=t^{f_i}$ the first variable already carries the power $\alpha_{i1}^{a_i-1-f_i}$, whose exponent is nonnegative. Multiplying by the Vandermonde and the polynomial numerator cannot produce $\alpha_{i1}^{-1}$. Thus the extraction is zero. This proves $\mathcal I_W(P_a\phi)=0$ for every $\phi$ and hence $\U_a=0$.

It remains to identify the test for $a\le f$. Replace $t^{f_i}$ temporarily by a monic polynomial with independent roots $Z_i$. In one color, interpolation gives
\[
 \mathcal I_{D_Z,r}(\xi)
  =\sum_{\substack{\boldsymbol{\alpha}\subseteq Z\\ |\boldsymbol{\alpha}|=r}}
     \frac{\xi(\boldsymbol{\alpha})}{\prod_{\alpha\in \boldsymbol{\alpha},z\in Z\setminus \boldsymbol{\alpha}}(\alpha-z)} .
\]
Indeed the averaged form of \eqref{res} contains $\Delta^2/r!$ up to its displayed sign. In one variable first reduce the numerator modulo $D_Z$. The polynomial quotient has no power $t^{-1}$. The top coefficient of the remainder equals the sum of its values at $\alpha\in Z$ divided by $D'_Z(\alpha)$, by the calculation of Lemma~\ref{full}. Apply this independently in each variable. A repeated choice of a root gives zero because two columns of the Vandermonde coincide. The $r!$ orderings of distinct roots cancel the factorial, and each pair $\alpha,\beta$ of selected roots contributes $(\alpha-\beta)(\beta-\alpha)=-(\alpha-\beta)^2$ to the product of derivatives. These factors cancel the signed Vandermonde square, leaving exactly the differences between selected and unselected roots. Applying this to all colors with $\boldsymbol{\beta}_i=Z_i\setminus \boldsymbol{\alpha}_i$ gives precisely \eqref{symm} with first factor $\phi$ and second factor 1. This is a polynomial in the full root lists. Set all roots equal to zero after the summation. The result is the right hand side of \eqref{cutid}, since monic division commutes with this specialization.

If $\U_a\ne0$, choose $\phi$ with nonzero pairing. The corresponding polynomial in the full lists has nonzero value at the origin. Its degree-zero part is therefore a nonzero constant. Keeping the homogeneous part of $\phi$ which gives output degree zero yields $a\cut f$. Conversely, if $a\cut f$, take the first factor giving a nonzero constant in \eqref{symm} with second factor $1$. Specialization preserves this constant, so \eqref{cutid} gives a nonzero pairing and $P_a\ne0$ in $W_a$.
\end{proof}

Recall the symmetric quotient $A_{a,c}$ and the product $K$ in Definition~\ref{finite}. For $c=f-a$ write $t_0=\sum_i d_i a_i c_i$ and $r=r(a,c)=t_0-m(a,c)$. By monic division the elementary symmetric functions of $\boldsymbol{\beta}_i$ are determined by those of $\boldsymbol{\alpha}_i$, and the remainder conditions are precisely the relations of the complementary quotient used in \eqref{cutid}.

\begin{theorem}\label{duality}
Let $u\in\Z^m$ and compute $f$ by \eqref{widthformula}. Then $\widehat F(u)=F_S(u)$. More precisely, for $0\le a\le f$ we have
\begin{equation}\label{dualformula}
     [M(u-a\bt^t)]\widehat F(u)=\sum_{k\ge0}\dim_\Bbbk (L_{a,c})_k\,v^{2k-r}.
\end{equation}
If the coefficient is nonzero, then $r\ge0$ and the degrees $k$ and $r-k$ of $L_{a,c}$ are perfectly paired. The coefficients of $v^{-r}$ and $v^r$ are both 1. In particular $\overline{F(u)}=F(u)$.
\end{theorem}
\begin{proof}
Fix $0\le a\le f$ and put $c=f-a$. Consider the surjective graded maps from $S_a$ to $W_a$ in symmetric coordinates and to $A_{a,c}$. For $\phi\in S_a$ we have
\begin{eqnarray*}
 P_a\phi=0\text{ in }W_a
 &\Longleftrightarrow& \mathcal I_W(P_a\phi\xi)=0\quad\text{for all }\xi\in S_a\\
 &\Longleftrightarrow& \mathcal I_f(K\phi\xi)=0\quad\text{for all }\xi\in S_a\\
 &\Longleftrightarrow& K\phi=0\text{ in }A_{a,c}.
\end{eqnarray*}
For the first equivalence the images of $\xi$ fill $W_a$. If $P_a\phi$ were nonzero, perfectness would give one $\xi$ detecting it. For the last equivalence the images of $\xi$ fill $A_{a,c}$ since the complementary elementary symmetric functions have already been eliminated. Apply the same reasoning to $K\phi$. The middle equivalence is \eqref{cutid}. Thus the maps
\[
 S_a\longrightarrow L_{a,c},\quad \phi\longmapsto [\phi],
 \qquad
 S_a\longrightarrow\U_a,\quad \phi\longmapsto [\Delta_aP_a\phi]
\]
have the same kernel. The first is onto by monic division and the second by Lemmas~\ref{injection} and~\ref{full}. Hence the second induces an isomorphism from $L_{a,c}$ to $\U_a$ as vector spaces, with degree shift
\[
             s=\sum_i d_i\left(\frac{a_i(a_i-1)}2+[u_i]_+a_i\right).
\]
The first term in $s$ counts the $\binom{a_i}{2}$ differences in the Vandermonde of color $i$. The second counts the $a_i$ factors of $P_a$ in that color. Since $0\le a_i\le f_i$ and $\delta_i f_i=0$, we have $\delta_i a_i=0$. Multiply \eqref{widthformula} by $d_i a_i$ and sum. The contribution from $j>i$ is $\sum_{i<j} d_i b_{ij}a_i f_j=m(a,f)$. Hence
\[
         \sum_i d_i a_i u_i=-\sum_i d_i a_i f_i+m(a,f).
\]
Using $2[u_i]_+-|u_i|=u_i$, we obtain
\begin{eqnarray*}
 \psi_u(a)+2s
 &=&\sum_i d_i\big(a_i-|u_i|a_i+a_i(a_i-1)+2[u_i]_+a_i\big)-m(a,a)\\
 &=&\sum_i d_i a_i(a_i+u_i)-m(a,a)\\
 &=&-\sum_i d_i a_i(f_i-a_i)+m(a,f)-m(a,a)=-r.
\end{eqnarray*}
A class of degree $k$ in $L_{a,c}$ has image of degree $k+s$ in $\U_a$. Consequently
\begin{eqnarray*}
 v^{\psi_u(a)}\Hilb(\U_a;v^2)
 &=&\sum_{k\ge0}\dim_\Bbbk(L_{a,c})_k\,v^{\psi_u(a)+2(k+s)}\\
 &=&\sum_{k\ge0}\dim_\Bbbk(L_{a,c})_k\,v^{2k-r}.
\end{eqnarray*}
This is \eqref{dualformula}.

The functional $\mathcal I_f$ extracts degree $t_0$ by Lemma~\ref{monic}. If $K\phi=0$, then $\mathcal I_f(K\phi\xi)=0$ for every $\xi$. Conversely if all these values vanish, perfectness on $A_{a,c}$ gives $K\phi=0$. Consequently the pairing descends to the quotient by $\ann(K)$ and has zero kernel on both sides. For $K\ne0$ the degree of $K$ is $m(a,c)$, so a class of degree $k$ can pair only with degree $t_0-m(a,c)-k=r-k$. It follows that these two dimensions are equal. In particular degree zero contains the nonzero class of $1$ and has dimension one. Hence $r\ge0$, degree $r$ has dimension one and larger degrees cannot occur. Finally,
\[
                  2(r-k)-r=-(2k-r).
\]
Grouping the two contributions of degrees $k$ and $r-k$ in the dimension sum therefore fixes the sum under $v\mapsto v^{-1}$. When $2k=r$ the term is fixed individually. In particular if $r=0$ the two extreme terms are counted just once. Outside the box all coefficients vanish by Proposition~\ref{cutprop}.
\end{proof}

\begin{corollary}\label{reverse}
For the reversed data $(-\bt,-\Lambda)$ use the reverse topological order. For each original arrow $i\to j$ take
\begin{equation}\label{revparam}
 K_{ji}^{\rm rev}(\beta,\alpha)
       =\frac{K_{ij}(\alpha,\beta)}{K_{ij}(0,1)} .
\end{equation}
Set the remaining factors equal to $1$. This polynomial is monic in $\beta$ of degree $-b_{ji}$, and its other end coefficient is $1/K_{ij}(0,1)$. Repeating the rule returns the original polynomial. With normalized monomials identified by their exponent vectors, we have
\[
              F^{B}(u)=F^{-B}(u-f\bt^t).
\]
Here the superscripts indicate the orientation, and the complete columns are used in both expansions.
\end{corollary}
\begin{proof}
Set $u'=u-f\bt^t$. Subtract the $i$th entry of $f\bt^t$ from the expression for $u_i$ in \eqref{widthformula}. Since $b_{ii}=0$, we obtain
\begin{eqnarray*}
 u'_i&=&-f_i+\sum_{j>i}b_{ij}f_j+\delta_i-\sum_j b_{ij}f_j\\
     &=&-f_i+\sum_{j<i}[-b_{ij}]_+ f_j+\delta_i.
\end{eqnarray*}
The indices $j<i$ are precisely the later indices in the reverse order. Since $\delta_i\ge0$ and $\delta_i f_i=0$, taking the positive part gives the same $f_i$ in the reversed recursion.
For $c=f-a$ the reversed position is $c$, since $u'+c\bt^t=u-f\bt^t+(f-a)\bt^t=u-a\bt^t$. Interchange $\boldsymbol{\alpha}_i$ and $\boldsymbol{\beta}_i$ in \eqref{finite-ring}. Its defining relations are unchanged. By \eqref{revparam} the reversed product on these lists is
\[
  K\prod_{i\to j}K_{ij}(0,1)^{-a_i c_j}.
\]
The scalar is nonzero, so the annihilator and the graded dimensions are unchanged. The first sum in $r(a,c)$ is symmetric in $a,c$, and the second is unchanged because $m^{\rm rev}(c,a)=m(a,c)$. The two coefficients agree by \eqref{dualformula}. Inverting $v$ to identify the torus products preserves this equality by bar invariance.
\end{proof}

\section{The marked basis of the quantum cluster algebra}\label{sec:main}

We first show that every normalized cluster monomial is the marked element indexed by its minimum exponent. Next we check the Laurent condition one direction at a time. This will allow us to apply the change of frame in Section~\ref{sec:transport} to the marked element itself. Finally we prove linear independence and spanning in $\U_q$ and use acyclicity to obtain the assertion for $\A_q$.

Let $Y=M_T(w)$ be a normalized cluster monomial and let $S$ be acyclic. Take $u,f$ from Section~\ref{sec:ends} and the weight $\theta$ obtained at $S$ from a positive generic weight at $T$ as in \eqref{top}.

\begin{proposition}\label{identify}
In the torus of $S$ we have $F(u)=Y$.
\end{proposition}
\begin{proof}
We compare the two expansions obtained from the factors of $H$. By \eqref{top} and $H=H_+(\theta)H_-(\theta)$, suppressing the argument $\theta$, we obtain
\begin{equation}\label{twoeq}
 Y=H_-^{-1}M(u)H_-,\qquad HYH^{-1}=H_+ M(u) H_+^{-1}.
\end{equation}
Since the coefficient of $M(u-f\bt^t)$ in $Y$ is 1, some summand in the first product has displacement $f$. Expand $H_-^{-1}=\sum_{j\ge0}(1-H_-)^j$. At displacement $f$ only $j\le |f|$ can contribute. Each term uses $j$ nonzero indices from $H_-$ on the left of $M(u)$ and one possibly zero index on the right. The quantum powers change the coefficient but their displacements add. Since the final coefficient is nonzero, at least one such list sums to $f$. It follows that $f$ is a sum of indices in $\supp H_-$. Lemma~\ref{supports} gives $f\in\mathcal S^-$. Proposition~\ref{width} identifies this width with $f(u)$ in \eqref{boxrec}. By Theorem~\ref{duality}, a displacement $a$ occurs in $F(u)$ precisely when $\U_a\ne0$, because its coefficient is a shifted Hilbert series. Proposition~\ref{cutprop} then gives $a\cut f$. Thus \eqref{negative} gives
\begin{equation}\label{negtest}
       F(u)=M(u)+\sum_{\theta(a)<0} c_a M(u-a\bt^t).
\end{equation}

For the other side let $V=HYH^{-1}$. By \eqref{sweep}, $EV$ is the expansion of the same cluster monomial after the source sequence. Reverse the entire exchange matrix and form at that seed and invert the parameter. Its principal part is $-B$ and its displacements are $(-a\bt^t)E^t=a(\bt^{\rm end})^t$. The second equality in \eqref{twoeq} shows that $EV$ has minimum exponent $uE^t$ in the reversed data, with mutable projection $-u_{\rm mut}$. Let $f^\vee$ be its width vector. By Proposition~\ref{width}, now in the opposite topological order,
\[
      -u_i=-f_i^\vee+\sum_j[-b_{ij}]_+ f_j^\vee+\delta_i^\vee,
      \qquad \delta_i^\vee\ge0,\quad \delta_i^\vee f_i^\vee=0 .
\]
We show that $f^\vee\in\mathcal S^+$.

By \eqref{twoeq}, $V=H_+M(u)H_+^{-1}$. In the inverse on the right, the term of order $j$ is $(1-H_+)^j$. At displacement $f^\vee$ the indices of the left and right factors add to $f^\vee$ and $j\le |f^\vee|$. The coefficient at the maximum exponent of $EV$ in the reversed order is $1$, so at least one choice has nonzero contribution. Each index in that choice is in $\mathcal S^+$, so repeated application of Lemma~\ref{supports} gives the claim, also for $f^\vee=0$ since the constant coefficient is $1$.

To determine the support of $HF(u)H^{-1}$, give every ordinary color numerator and denominator 1, and give the mark numerator 2 and denominator 1. The marked block now has slope greater than 1. By Lemma~\ref{markeddecomp} the total marked series is the series of the quotients
\[
              \T_a\Big/\sum_{0<b\le a}\T_{a-b}\star R_b
\]
multiplied by $H$ on the right. Indeed, the slope of the marked part of size $c$ is $(2+|c|)/(1+|c|)>1$. The ordinary parts all have slope one, so at most one can occur and it must follow the mark. Thus the same weighted series is obtained in the two orders. By Proposition~\ref{readout} and Theorem~\ref{duality} it equals $HF(u)$. Multiplying on the right by $H^{-1}$ shows that the right quotients compute $HF(u)H^{-1}$.

Reverse the order of multiplication and the orientation of every edge. Take the reversed factors of \eqref{revparam}. When the two lists of sizes $b,c$ exchange places, each of the $\sum_i b_i c_i$ same-color pairs changes its inversion status. For each original arrow $i\to j$ there are $b_i c_j$ cross factors. The reversed shuffle therefore differs from the original shuffle by
\[
   (-1)^{\sum_i b_i c_i}\prod_{i\to j}K_{ij}(0,1)^{-b_i c_j}.
\]
This nonzero scalar is independent of the assignment of slots, so the span for each split is unchanged. Interchanging $P$ and $Q$ changes $u_{\rm mut}$ to $-u_{\rm mut}$. Thus the right quotient has exactly the same underlying graded space as the left quotient for the reversed data. Only the set of nonzero displacements is needed, so inversion of the parameter is immaterial. Explicitly, a summand with a nonempty ordinary suffix of size $b$ in the marked denominator becomes a summand with that ordinary prefix. Each summand is obtained in both directions because \eqref{revparam} is involutive. In the unmarked denominator of $N^+$ the suffix has $\theta(b)<0$, so the new prefix has $(-\theta)(b)>0$. Consequently $N^+$ becomes $N^-$ for the reversed data and weight $-\theta$. By Proposition~\ref{cutprop} every displacement of this quotient gives a cut into $f^\vee$ for the reversed kernels. Applying \eqref{negative} with $-\theta$ proves
\begin{equation}\label{postest}
         HF(u)H^{-1}=M(u)+\sum_{\theta(a)>0} c'_a M(u-a\bt^t).
\end{equation}
This argument does not require $-\theta$ to be transported from a positive weight in the reversed pattern.

Since $H=H_+H_-$, in this order,
\begin{eqnarray*}
 H_+^{-1}(HF(u)H^{-1})H_+
 &=&H_+^{-1}H_+ H_-F(u)H_-^{-1}H_+^{-1}H_+\\
 &=&H_-F(u)H_-^{-1}.
\end{eqnarray*}
Every nonconstant term of $H_-^{\pm1}$ has negative weight, since a sum of strictly negative weights is negative. By \eqref{negtest} the right hand side has only negative weights away from displacement zero. The same reasoning for $H_+^{\pm1}$ and \eqref{postest} gives only positive weights on the left away from zero. A displacement cannot satisfy both strict inequalities. Thus the common series equals its zero-displacement term $M(u)$. Multiply by $H_-^{-1}$ on the left and $H_-$ on the right to obtain $F(u)=H_-^{-1}M(u)H_-=Y$ by \eqref{twoeq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $u\in\Z^m$ and let $F=F_S(u)$. By \eqref{mainformula} and Theorem~\ref{duality}, $F$ is finite, has minimum exponent $u$ with coefficient $1$ and is fixed by bar. We prove the other assertions in four steps.

\smallskip
\noindent\emph{Step 1. Laurent expansions at the neighbors of $S$.}
Fix a mutable index $k$. We first show that every coefficient of the formal series $\Ad_{U_k}F$ is a Laurent polynomial with nonnegative coefficients. The series has displacements $-a\bt^t$ from $u$ with $a\ge0$. For any one of them choose a generic weight $\xi$ with $\xi(\e_k)<0$ and $\xi(b)>0$ for $0\le b\le a$ off the $k$-axis. For example, first choose $\xi(\e_k)=-1$ and all other entries larger than $a_k+1$, then perturb within these strict inequalities. In the box $0\le b\le a$ the negative factor in \eqref{three} can only use terms on the $k$-axis. Its restriction to that axis equals $U_k$. Indeed, when all $b_j=0$ for $j\ne k$ the weight is negative for $b\ne0$. Otherwise one positive entry contributes more than $a_k+1$ before perturbation and the $k$th entry subtracts at most $a_k$. Shrinking the perturbation preserves these signs. On the axis the other two factors have only their constant terms. Thus $H_-(\xi)$ agrees with $U_k$ in the box. In the expansion of its inverse, a sum of nonnegative indices bounded by $a$ can use only indices bounded by $a$. The same is true after inserting $F$, since all its displacements from $u$ have nonnegative indices. Hence
\[
 [M_S(u-a\bt^t)]\Ad_{U_k}F
     =[M_S(u-a\bt^t)]\Ad_{H_-(\xi)}F .
\]
 By Theorem~\ref{duality} we can substitute $F$ for $\widehat F(u)$ in \eqref{count}. This gives nonnegative coefficients in every power of $v$ at the chosen displacement. This coefficient is a Laurent polynomial by \eqref{ad}, since only finitely many terms of $F$ contribute and each fixed coefficient of a reciprocal $P_{-s}^{(k)}$ is a Laurent polynomial.

For completeness, on a line with negative $k$th entry write $P_s^{(k)}(t)=1+\sum_{j=1}^s c_jt^j$. Its inverse has coefficients $1$ in degree zero and
\[
 [t^l](P_s^{(k)})^{-1}
 =-\sum_{j=1}^{\min(l,s)}c_j[t^{l-j}](P_s^{(k)})^{-1}
 \quad(l>0).
\]
This proves integrality by induction. The nonnegativity obtained from \eqref{count} concerns the resulting coefficient after multiplying by the original line polynomial. The coefficients of the inverse alone may have either sign.

Consider a line of $k$-degree $-s<0$. By \eqref{ad}, on this line the conjugation divides its coefficient polynomial by $P_s^{(k)}$. If infinitely many coefficients of the quotient were nonzero, multiplication by $P_s^{(k)}$ would leave infinitely many nonzero coefficients. Indeed its constant coefficient is $1$ and there is no cancellation by the preceding paragraph. This contradicts finiteness of $F$. The quotient is finite, and the nonnegative layers involve only multiplication by polynomials. Lemma~\ref{line} proves that $F$ is Laurent in the neighbor. We have proved this for each $k$. Since $F$ is already Laurent in $S$, Lemma~\ref{laurent} gives $F\in\U_q$.

\smallskip
\noindent\emph{Step 2. The coefficient in an arbitrary seed.}
Let $R$ be the seed of expansion. Start with a generic positive weight at $R$ and follow a path from $R$ to $S$. Write $\xi$ for the resulting weight at $S$ and $G$ for the product of the matrices $E_\epsilon$ in \eqref{travel}, with the last matrix on the left. The composite sends $x$ to $xG^t$. At $R$ the negative factor is $1$. Applying \eqref{travel} at each edge to the element of Step~1 gives
\[
 [M_R(x)]F=[M_S(xG^t)]\Ad_{H_-(\xi)}F.
\]
Indeed, at the first seed the conjugated expression is just $F$. At one step $E_\epsilon$ takes $M(x)$ to $M'(xE_\epsilon^t)$ with no scalar. It is injective, so two distinct exponents cannot merge. Induction along the path preserves the coefficient and gives the displayed equality.
The right hand side is zero unless $xG^t-u=-a\bt^t$ with $a\in\N^n$. If such an $a$ exists it is unique by \eqref{compat}. In that case Proposition~\ref{readout} gives
\begin{equation}\label{final}
             [M_R(x)]F_S(u)
       =\sum_{h\ge0}\dim_\Bbbk C_a(\xi)_h\,v^{\psi_u(a)+2h}.
\end{equation}
Since $b_{kk}=0$, each step sends the $k$th basis vector to its negative plus an integral combination of the remaining basis vectors and fixes all the others. Applying this same linear map twice gives the identity. Hence $G$ has integral inverse. The path and initial weight can be chosen independently of $u$. The exponent condition gives
\[
 xG^t=u-a\bt^t,\qquad x=(u-a\bt^t)(G^t)^{-1}.
\]
The second equality follows by right multiplication by $(G^t)^{-1}$. Distinct $a$ give distinct exponents by column independence of $\bt$ and invertibility of $G$. Denote the right hand side of \eqref{final} by $c^R_{u,a}(v)$. Distinct $h$ give distinct powers with nonnegative integer coefficients. Since the Laurent expansion of $F_S(u)$ in $R$ is finite, only finitely many $a$ contribute, each with finitely many nonzero terms. Summing over $a\in\N^n$ gives the expansion in~(2). If $R=S$ and the path is empty, then $G=I_m$. By \eqref{mainformula} the coefficient vanishes whenever $a\not\le f(u)$. The bar operations agree along the path by Section~\ref{sec:seed}. All these changes use the complete exchange columns.
The transport matrix itself is independent of the path and of the initial positive generic weight.
Indeed, for $1\le j\le m$ apply \eqref{top} to the normalized cluster monomial $M_R(\e_j)$ along this path.
It follows that $\e_jG^t$ is its minimum exponent in $S$.
This exponent is uniquely determined by the Laurent expansion of $M_R(\e_j)$ in $S$.
These $m$ rows determine $G^t$, including the rows for the frozen variables.
Moreover, $C_0(\xi)=\Bbbk$ in degree zero and $\psi_u(0)=0$, so \eqref{final} gives $c^R_{u,0}(v)=1$.

In particular, for an integer $l$, the coefficient of $v^l$ in \eqref{final} is zero if $l-\psi_u(a)$ is odd or negative. Otherwise it is the dimension in degree $(l-\psi_u(a))/2$. Section~\ref{sec:example} explains how to compute this dimension from finite lists.

\smallskip
\noindent\emph{Step 3. Linear independence and spanning.}
Suppose that $\sum_w c_wF_S(w)=0$ is a nontrivial finite relation. Choose a minimal element $u$ of $\{w:c_w\ne0\}$ under the partial order of Section~\ref{sec:seed}. If $M_S(u)$ occurs in $F_S(w)$, then $w\preceq u$, since $w$ is the minimum exponent of $F_S(w)$. For $c_w\ne0$ the minimality of $u$ forces $w=u$.

The coefficient of $M_S(u)$ in $F_S(u)$ is $1$, so comparison of coefficients gives
\[
 0=\sum_{w\preceq u}c_w[M_S(u)]F_S(w)=c_u[M_S(u)]F_S(u)=c_u .
\]
This contradicts $c_u\ne0$. We only need a minimal element of the finite index set, which need not have a minimum.

For spanning, split an element of $\U_q$ into cosets of $\Z^n\bt^t$ in the initial frame $S$. Each line of Lemma~\ref{line} is contained in a single coset. Keeping a single coset either leaves a line unchanged or sets its polynomial equal to zero. Both operations preserve the required divisibility. Thus each component is Laurent in $S$ and in all $S_k$, and belongs to $\U_q$ by Lemma~\ref{laurent}. Choose an origin $z$ in one such coset by taking the componentwise minima of the indices relative to any initial origin. Its support is then contained in a finite box
\begin{equation}\label{supportbox}
                  \{z-a\bt^t:0\le a\le l\},\qquad l\in\N^n .
\end{equation}
For clarity, first write the exponents in the coset as $z_0-r\bt^t$ for a finite collection of integer vectors $r$. Subtract the componentwise minimum of these vectors from every $r$ and subtract the product of that minimum row vector with $\bt^t$ from $z_0$. This gives the new indices $a$ and the new origin $z$. The indices are nonnegative, and their componentwise maximum gives $l$. The minima may occur at different support points, so $z$ need not itself occur.

Order the positions $a$ in the box lexicographically, comparing coordinate $1$ first. This order applies to the positions, while $\preceq$ compares the exponents $z-a\bt^t$. Take the first position $a$ with nonzero coefficient. Set $u=z-a\bt^t$. We claim that $a+f(u)\le l$. Starting at $a$, visit the coordinates $n,n-1,\ldots,1$. Just before visiting $i$ we are at a nonzero position
\[
             a+\sum_{j>i}s_j\e_j,\qquad s_j\ge f_j(u).
\]
All entries with indices $1,\ldots,i$ still equal those of $a$. Decreasing the $i$th entry would therefore give a position preceding $a$, irrespective of the later entries. Thus the current point is the lowest nonzero position on this line. Its $i$th mutable exponent is $r=u_i-\sum_{j>i}b_{ij}s_j$. Let $s_i$ be the distance from this point to the highest nonzero position on the line. With this point as origin the two extreme powers of the line polynomial are $0$ and $s_i$.

If $r<0$, Lemma~\ref{line} gives a divisor of degree $-r$ with both extreme coefficients 1. The lowest power of the quotient is then 0, and its highest power is $s_i-(-r)=s_i+r$. Hence $s_i+r\ge0$. If $r\ge0$, we have $s_i\ge0$ by construction. Combining the two cases gives
\[
           s_i\ge [-r]_+\ge
           \left[-u_i+\sum_{j>i}b_{ij}f_j(u)\right]_+=f_i(u).
\]
The second inequality uses $b_{ij}\ge0$ for $j>i$. Move to the indicated highest position. At the end $a+f(u)\le a+s\le l$.

For $i=n$ the sum is empty, so the first step gives $s_n\ge[-u_n]_+=f_n(u)$. At the step from $i+1$ to $i$, the positions chosen in the later coordinates remain fixed. The new point is a nonzero coefficient on the same line, so the next step can start there. Thus after the last step the single position $a+s$ occurs in the original support.

Let $\alpha$ be the coefficient at $M_S(z-a\bt^t)$. Each position $b$ in $F_S(u)$ gives
\[
 u-b\bt^t=z-(a+b)\bt^t,\qquad a\le a+b\le a+f(u)\le l.
\]
Only $b=0$ returns the starting position, with coefficient $1$. Subtraction of $\alpha F_S(u)$ cancels this coefficient and does not introduce a lexicographically earlier one. The remainder is still in $\U_q$ by Step~1. Since the box has only $\prod_i(l_i+1)$ positions, repetition ends after at most that many subtractions. The coefficients used belong to $\coeff$ and no nonunit has been inverted. Adding the expansions of the finitely many cosets gives spanning.

\smallskip
\noindent\emph{Step 4. Equality with the cluster algebra and inclusion of cluster monomials.}
Choose the acyclic seed $S$ as the initial seed. We give the short argument for $\A_q=\U_q$ in the present notation, recovering \cite[Theorem~7.5]{BZ}.
In Step~3, at each first nonzero position $a$ put $u=z-a\bt^t$ and choose $p$ as in Section~\ref{sec:seed} so that $E_p$ has minimum exponent $u$.
The proof of $a+f(u)\le l$ uses only divisibility on the lines and the acyclic order.
By \eqref{standardcoeff}, $E_p$ has the same coefficient $1$ at $u$ and is supported in the same box of candidate positions as $F_S(u)$.
Since $E_p$ is a product of cluster variables and frozen units up to a power of $v$, it belongs to $\A_q\subseteq\U_q$ by Lemma~\ref{laurent}.
Subtracting $\alpha E_p$ therefore leaves an element of $\U_q$ supported in the box and strictly increases the first nonzero position unless the remainder vanishes.
The same finite elimination expresses every element of $\U_q$ as a $\coeff$-linear combination of standard monomials in $\A_q$.
Together with Step~3 this gives
\[
 \A_q=\U_q=\bigoplus_{u\in\Z^m}\coeff F_S(u).
\]
For any normalized cluster monomial take its minimum exponent $u$ in $S$ as in \eqref{top}. Proposition~\ref{identify} gives $M_T(w)=F_S(u)$. If another index gave the same monomial, subtraction would contradict Step~3. This completes the proof.
\end{proof}

\begin{corollary}\label{boxbasis}
Fix $z\in\Z^m$ and $l\in\N^n$. The submodule of $\U_q$ supported in \eqref{supportbox} has basis
\[
          \{F_S(z-a\bt^t):0\le a\le l,\ a+f(z-a\bt^t)\le l\}.
\]
Its rank is the number of these indices.
\end{corollary}
\begin{proof}
Every displayed element belongs to the submodule by \eqref{mainformula}. Step~3 of the proof of Theorem~\ref{main} uses only these indices when applied to a member of this submodule. Independence follows from the same theorem.
\end{proof}

\begin{corollary}\label{degreebound}
Let $R,\xi$ and $a$ be as in \eqref{final}. Put
\[
                    \delta(a)=\sum_i d_i\binom{a_i}{2}.
\]
With zero components understood in negative degrees, we have
\[
 \dim_\Bbbk C_a(\xi)_h
 =\dim_\Bbbk C_a(\xi)_{-\psi_u(a)-h}.
\]
In particular, only the degrees $\delta(a)\le h\le-\psi_u(a)-\delta(a)$ can contribute to \eqref{final}.
\end{corollary}
\begin{proof}
Since bar fixes $F_S(u)$ and every $M_R(x)$, the coefficients of $v^j$ and $v^{-j}$ in \eqref{final} agree.
For $j=\psi_u(a)+2h$, solving $\psi_u(a)+2h'=-j$ gives $h'=-\psi_u(a)-h$.
This proves the equality of dimensions.
Every alternating polynomial in $R_a$ is divisible by $\Delta_a$ of degree $\delta(a)$.
As $C_a(\xi)$ is a graded quotient of a subspace of $R_a$, both $h$ and $-\psi_u(a)-h$ must be at least $\delta(a)$ for the corresponding component to be nonzero.
\end{proof}
We now specialize the coefficient formula to normalized cluster monomials.

\begin{corollary}\label{laurentpositive}
For any reachable seeds $R,T$ and any normalized cluster monomial $M_T(w)$, the coefficient of every $M_R(x)$ lies in $\N[v^{\pm1}]$.
\end{corollary}
\begin{proof}
Transport a positive generic weight from $T$ to $S$ as in \eqref{top}. The successive lattice maps send $w$ to $u$, and Proposition~\ref{identify} gives $M_T(w)=F_S(u)$. Now transport a positive generic weight from $R$ to $S$ independently, obtaining $G$ and $\xi$ as in Step~2. Solve $a\bt^t=u-xG^t$. If there is no solution in $\N^n$, the coefficient is zero. Otherwise the solution is unique. For an integer $j$, the equation $2h=j-\psi_u(a)$ has at most one solution $h\in\N$. By \eqref{final} the coefficient of $v^jM_R(x)$ is zero if there is no such $h$, and is $\dim_\Bbbk C_a(\xi)_h$ otherwise. Taking $w=\e_i$ gives the cluster variable case.
\end{proof}

\section{Finite objects and examples}\label{sec:example}

We give a finite rule for \eqref{final}. To compute $[v^lM_R(x)]F_S(u)$, carry $x$ and a positive weight along the given path from $R$ to $S$ by \eqref{travel}. Represent the coordinates of the initial weight by the successive unit lists of length $n$. Add and subtract these lists according to the integer maps in \eqref{travel}. The sign of a list is the sign of its first nonzero entry. Indeed, replacing its $i$th unit list by $\varepsilon^{i-1}$ gives this sign for every sufficiently small positive $\varepsilon$. Only finitely many comparisons occur on the path and in the final box, so the signs agree with a real generic weight, taking $\varepsilon$ transcendental and sufficiently small. The list operations themselves require only integers.

For example, the list $(0,-2,5)$ represents $-2\varepsilon+5\varepsilon^2$. It is negative for $0<\varepsilon<2/5$. In general divide by the lowest power with nonzero coefficient. The remaining polynomial has nonzero constant term and retains its sign near zero. Intersecting finitely many such intervals gives one choice for all comparisons. An integral change of lattice takes a nonzero list to a nonzero list, so a sign needed along the path cannot be lost.

The exponent test can be carried out without searching for $a$. Pair $u-xG^t$ with each $\e_i$ on the right. By \eqref{compat} one must have
\[
                  a_i=\Lambda(u-xG^t,\e_i)/d_i,\qquad 1\le i\le n.
\]
Indeed $u-xG^t=\sum_j a_j \widetilde{\mathbf{b}}_j^t$ implies
\[
 \Lambda(u-xG^t,\e_i)=\sum_j a_j\Lambda(\widetilde{\mathbf{b}}_j^t,\e_i)
 =\sum_j a_j d_j\delta_{ji}=a_i d_i .
\]
Here $\delta_{ji}$ is $1$ if $j=i$ and $0$ otherwise. These pairings give a candidate. They do not dispense with checking the full vector equality, including the frozen coordinates.
Reject the index if a value is negative or nonintegral, or if $a\bt^t\ne u-xG^t$ in any of the $m$ entries. Then set $h=(l-\psi_u(a))/2$. By Corollary~\ref{degreebound}, reject again unless $h$ is an integer with $\delta(a)\le h\le-\psi_u(a)-\delta(a)$.
For an accepted degree we may use the smaller of $h$ and $-\psi_u(a)-h$ to compute the dimension. The labels below refer to the original degree $h$. On the remaining box Lemma~\ref{markeddecomp} and Proposition~\ref{readout} require only the signs of the nonzero vectors $b\le a$ under the transported weight.

For each color use a strictly increasing list of nonnegative exponents and attach its alternating determinant. Order tuples of lists lexicographically, comparing the first unequal entries in increasing color and slot order, and multiply the determinants over all colors. They are coordinates for $R_a$ in each weighted degree. To produce the numerator list in degree $h$, take all splits $b+c=a$ and all pairs of such determinant tuples in \eqref{marked}, with the degree of $Q_b$, $P_c$ and the kernels included in the sum $h$. For the denominator take all two-part splits of the marked vector with first slope greater than the second. Use the preceding numerator lists on the marked side and the ordinary tuples on the other side. Include all cross kernels and the mark factors in the degree. This constructs finite row lists by signed shuffles. The coordinate at a determinant tuple is the coefficient of its increasing monomial.

To make the degree restriction explicit, let the input determinant tuples in the two ordinary spaces $R_b,R_c$ have degrees $r,s$. The resulting numerator row has degree
\[
 r+s+\sum_i d_i\big([-u_i]_+b_i+[u_i]_+c_i\big)+m(b,c).
\]
Indeed the first two extra sums are the degrees of $Q_b$ and $P_c$, and the last term counts the cross kernels. Discard the pair unless this expression equals $h$. For an ordinary block of size $b$ on the left of a marked block of size $c$, the marked degree already includes the factors internal to that block. Add only $m(b,c)+\sum_i d_i[-u_i]_+b_i$ to the two input degrees. For a marked block of size $c$ on the left and an ordinary block of size $b$ on the right, add $m(c,b)+\sum_i d_i[u_i]_+b_i$. Thus a mark factor is never counted twice.

Read the denominator rows first and then the numerator rows. Order each list lexicographically by its split, the position of the mark and the exponent tuples. Start with an empty list of accepted rows. Append the next row temporarily, and let $j$ be the new length. Keep the row if some choice of $j$ columns gives a nonzero determinant in $\Bbbk$. Otherwise remove it, including when there are fewer than $j$ columns. A counted object is the label of a kept numerator row. Its weight is $v^{\psi_u(a)+2h}$. A successful row is counted once, regardless of the number of nonzero minors witnessing its independence.

Each entry of the array is a sum of signed products of edge coefficients. To evaluate a minor, choose one cell in each row and each column and one summand in each chosen cell. Multiply the chosen summands by one another and by the sign of the column permutation. The test succeeds precisely when the sum of these weights in $\Bbbk$ is nonzero.

\begin{lemma}\label{labels}
For a fixed $a,h$ the procedure terminates and the number of counted labels is $\dim_\Bbbk C_a(\xi)_h$.
\end{lemma}
\begin{proof}
The positive degrees of the variables bound the entries of every exponent list by $h$. All shuffle kernels and mark factors have nonnegative degree. There are finitely many splits, lists, shuffles and choices of columns. Write $\mathfrak S_j$ for the permutations of $\{1,\ldots,j\}$ and $\operatorname{inv}(\sigma)$ for the number of pairs $r<s$ with $\sigma(r)>\sigma(s)$. In a fixed square array with entries $b_{rs}$, a choice of one cell per row and column gives one permutation $\sigma$. Over $\Bbbk$ the sum of the signed products is
\[
               \sum_{\sigma\in\mathfrak S_j}
               (-1)^{\operatorname{inv}(\sigma)}
               \prod_{i=1}^j b_{i,\sigma(i)} .
\]
Distributing the product over the summands of the entries gives exactly the weights above. Their sum is the determinant. If one row is a linear combination of earlier rows, expand along that row by linearity. Each resulting array has two equal rows. Exchanging the columns selected in these two rows preserves the product of entries and changes the sign, so the determinant vanishes.

Conversely suppose the earlier $j-1$ rows have a nonzero minor on $j-1$ columns. For $j=1$ use the empty minor 1. Subtract a linear combination of those rows from the new row to make it zero in those columns. For the coefficient of a kept row replace it in the chosen minor by the new row and divide the resulting determinant by the original one. Indeed the previously kept rows restricted to the chosen columns form a basis on these coordinates. In expanding the replacement by linearity all other coefficients disappear by the repeated-row cancellation just proved. This subtraction leaves every $j$-row determinant unchanged by the repeated-row cancellation. If the remaining row has a nonzero entry, adjoining its column gives a determinant equal up to sign to that entry times the earlier minor. If no entry remains, the row was already in the span. Thus the finite test keeps precisely the rows which increase the span.

After each test the kept rows are therefore independent and span all rows read so far, since a rejected row lies in their span. At the end of the first list they form a basis of the denominator. At the end of the second they form a basis of the numerator, which contains the denominator by the stability of \eqref{marked}. The additional rows project to a basis of the quotient. This proves the assertion and, by \eqref{final}, the counting statement of Theorem~\ref{main}.
\end{proof}

For example, take the single denominator row $(1,1)$ and the numerator rows $(1,0),(0,1)$ in this order. The first numerator row gives the determinant $-1$ with the denominator row, so it is kept. There are only two columns and no three-row minor. The last row is discarded, in agreement with $(0,1)=(1,1)-(1,0)$. Hence the quotient has one counted label.

There is a shorter calculation for the acyclic seed itself. We describe it entirely on lists. Let $f=a+c$ and put $r=r(a,c)$. At color $i$ make $a_i$ front slots and $c_i$ back slots, in that order. Fill the front slots with a strictly increasing list $E_i$ in $\{0,\ldots,f_i-1\}$, and fill the back slots independently with such a list $J_i$. Define
\[
 \deg E=\sum_i d_i\sum_{s=1}^{a_i}(E_{is}-s+1),\qquad
 \deg J=\sum_i d_i\sum_{s=1}^{c_i}(J_{is}-s+1).
\]
For a fixed $h$ index the rows by $\deg E=h$ and the columns by $\deg J=r-h$. If either list of indices is empty the rank is zero.

\begin{enumerate}
\item For each pair consisting of a front slot of color $i$ and a back slot of color $j$ with $b_{ij}>0$, choose $0\le s\le m_{ij}/e_{ij}$ in \eqref{kernel-new}.
\item Add $b_{ij}-s e_{ij}/d_i$ to the front entry and $s e_{ij}/d_j$ to the back entry. Multiply the weight of the choice by $K_{ij;s}$, starting with weight $1$.
\item Discard the choice unless each resulting color list is a permutation of $0,\ldots,f_i-1$. For a surviving choice let $I$ be the sum of the inversion numbers of these lists.
\end{enumerate}
Write $D_h(E,J)$ for the sum of the resulting weights times $(-1)^I$ over the surviving choices. Its subscript distinguishes it from the symmetrizer $D$. We sum in $\Bbbk$ before testing whether the entry vanishes.

\begin{proposition}\label{sort}
For $0\le a\le f$ and $h\ge0$, we have
\[
 [v^{2h-r} M_S(u-a\bt^t)]F_S(u)=\operatorname{rank}_{\Bbbk} D_h .
\]
Equivalently the coefficient counts the kept row labels $E$ of $D_h$ in the test of Lemma~\ref{labels}, starting with no denominator rows.
\end{proposition}
\begin{proof}
Write $s_E(\boldsymbol{\alpha})$ and $s_J(\boldsymbol{\beta})$ for the products of the determinant quotients of Lemma~\ref{monic}. Each of the two families, as its lists vary in all degrees, is a basis of $A_{a,c}$. For the second family perform monic division in the opposite order. By the perfect pairing of Theorem~\ref{duality}, the matrix
\[
                 \big(\mathcal I_f(Ks_E(\boldsymbol{\alpha})s_J(\boldsymbol{\beta}))\big)_{E,J}
\]
in the indicated degrees has rank $\dim_\Bbbk(L_{a,c})_h$. Indeed its left kernel consists of the degree $h$ elements annihilated by $K$, since no degree other than $r-h$ can pair nontrivially with them after multiplication by $K$.

To evaluate an entry, let $W_i$ be a list of $f_i$ independent variables. In the interpolation formula of Proposition~\ref{cutprop}, take $\boldsymbol{\alpha}_i$ from $W_i$ and let $\boldsymbol{\beta}_i$ be its complement. Both retain their original order. The resulting polynomial has weighted degree $h+(r-h)+m(a,c)-\sum_i d_i a_i c_i=0$. It is constant, so it already equals its value at zero. Multiply by $\Delta_f(W)$. For each split the factors within each sublist cancel the two determinant denominators. Each cross factor has sign $-1$ relative to the interpolation denominator when the front slot comes first. Reordering the variables from the split order back to their original order contributes the shuffle sign. Thus the product is
\[
 (-1)^{\sum_i a_i c_i}
 \sum_{\boldsymbol{\alpha}\sqcup \boldsymbol{\beta}=W}\sgn(\boldsymbol{\alpha},\boldsymbol{\beta})
   \big(\Delta_a(\boldsymbol{\alpha})s_E(\boldsymbol{\alpha})\big)\big(\Delta_c(\boldsymbol{\beta})s_J(\boldsymbol{\beta})\big)K(\boldsymbol{\alpha},\boldsymbol{\beta}).
\]
Extract the monomial $\prod_{i,s}w_{is}^{s-1}$, whose coefficient in $\Delta_f(W)$ is $1$.

To see exactly which terms contribute, name each slot by its original determinant row. A determinant permutation assigns those slots to the variables of a chosen sublist. The two permutations together with the shuffle are equivalent to a single bijection from the named slots to all variable positions of the color. Its sign is the product of the three signs. Expanding $K$ chooses one monomial of each factor, with the product of its coefficients as weight. The final exponents on the named slots are the entries after the additions above. There is a bijection giving the target monomial precisely when these exponents are $0,\ldots,f_i-1$ in some order at every color. In that case the bijection is unique, with sign $(-1)^I$. The extracted coefficient is therefore $(-1)^{\sum_i a_i c_i}D_h(E,J)$. This common sign does not affect the rank. Apply \eqref{mainformula}.
\end{proof}

\begin{remark}\label{finiteness}
There is also a bound for listing the objects without first computing signed coefficients. In a single mutation $k$ suppose that the current finite expansion is supported in $\|x\|_\infty\le L$, with all parameter exponents of absolute value at most $J$. Choose $L\ge1$ and $B_0=\|\widetilde{\mathbf{b}}_k\|_\infty$. Formula \eqref{lineeq} uses the linear map $E$ and a displacement $hZ$. On positive layers $h\le L$. On a negative layer solve the division from the constant end. The support of the quotient is between the two extreme line indices of the input, since the divisor has constant and leading terms 1. Every input contributing to a quotient coefficient then has $0\le h\le 2L$, by taking a coordinate of $Z$ of absolute value at least 1. In either case the extra parameter degree is at most $2d_k L^2$ in absolute value, by the subset expansion or the geometric expansions of the reciprocal factors. Thus valid next bounds are
\[
             L'=(1+3B_0)L,\qquad J'=J+2d_k L^2.
\]
Indeed $\|xE^t\|_\infty\le(1+B_0)L$ and $\|hZ\|_\infty\le2LB_0$. Each chosen factor changes the parameter exponent by at most $d_k(L-1)$, and at most $2L$ choices are required, counting repetitions in a reciprocal. This gives the stated bounds. For $F_S(u)$ start at $S$ with
\[
 L=\max\left(1,\|u\|_\infty+\sum_i f_i\|\widetilde{\mathbf{b}}_i\|_\infty\right),
 \qquad J=\sum_i d_i\left\lfloor f_i^2/4\right\rfloor .
\]
In fact $0\le a_i\le f_i$ gives the bound on $L$ by the triangle inequality. When the coefficient is nonzero, Theorem~\ref{duality} bounds the absolute parameter exponent by $r(a,c)\le\sum_i d_i a_i(f_i-a_i)\le J$, since $4a_i(f_i-a_i)=f_i^2-(f_i-2a_i)^2$. For a cluster monomial start instead at $T$ with $L=\max(1,\|w\|_\infty)$ and $J=0$. Iterate along the chosen path to $R$.
\end{remark}

In the next three examples we keep all the coefficients allowed by \eqref{kernel-new} for the indicated exchange matrices.

\begin{example}\label{unequal}
Take $D=\operatorname{diag}(2,3)$,
$B=\left(\begin{smallmatrix}0&3\\-2&0\end{smallmatrix}\right)$,
$\bt=\binom B{I_2}$ and
$\Lambda=\left(\begin{smallmatrix}0&-D\\D&B^tD\end{smallmatrix}\right)$.
Take $R=S$ and $Y=M_{S_{12}}(\e_2)$. At $S_1$ the second column is $(-3,0,3,1)^t$. Undoing mutation $2$ therefore gives the two exponents
\[
 -\e_2+(0,0,3,1)=(0,-1,3,1),\qquad
 -\e_2+(3,0,0,0)=(3,-1,0,0).
\]
The first is fixed by the next mutation. The other expands on a line starting at $(-3,-1,3,0)$ with step $(0,2,-1,0)$. Put $u=(0,-1,3,1)$. The starting point of this line is $u-\widetilde{\mathbf{b}}_2^t$ and its step is $-\widetilde{\mathbf{b}}_1^t$. Thus $u$ is the minimum exponent. To find $x=(-3,3,1,0)$, compute
\[
 (2,1)\bt^t=(3,-4,2,1)=u-x.
\]
Hence the position is $(2,1)$. All ordinary slopes are positive, so $C_a(\xi)=\U_a$. Since $[u_1]_+=[u_2]_+=0$, we have $P_a=1$, and Lemma~\ref{full} identifies $\U_a$ with $W_a$ in symmetric coordinates.

Here $m_{12}=e_{12}=6$, so $K_{12}(t,\beta)=t^3+\kappa\beta^2$ with $\kappa=K_{12;1}\in\Bbbk^\times$. The color 2 relation $t-\beta\mid t$ gives $\beta=0$. Hence $K_{12}(t,\beta)=t^3$ in the quotient and the color 1 relation becomes $(t-\alpha_1)(t-\alpha_2)\mid t^3$. The lists of Lemma~\ref{monic} are $(0,1),(0,2),(1,2)$. After division by the Vandermonde their weighted degrees are $0,2,4$. Since $\psi_u(2,1)=7-12-3=-8$ is the shift for the alternating space, we restore the Vandermonde of degree 2. Thus the three contributions in \eqref{final} are
\[
                  v^{-8+2\cdot2}+v^{-8+2\cdot4}+v^{-8+2\cdot6}
                    =v^{-4}+1+v^4 .
\]
This distinction between symmetric and alternating degrees is essential when a color occurs more than once.

We illustrate the independence test in degree 6. Write
\[
        A_{ij}=\alpha_1^i \alpha_2^j-\alpha_2^i \alpha_1^j\qquad (i<j).
\]
The ambient list in degree 6 consists of $A_{03},A_{12}$. Indeed a monomial involving $\beta$ would require $2(i+j)+3k=6$ with $k>0$ and $0\le i<j$, which is impossible. The ordinary left block consisting of one variable of color 1, with both input polynomials equal to 1, gives the denominator row
\[
    (\alpha_1^3+\kappa\beta^2)-(\alpha_2^3+\kappa\beta^2)=-A_{03}.
\]
The quotient calculation above shows that the denominator has rank one in this degree. The numerator with empty left block supplies the two coordinate rows. The first is discarded and the second raises the rank to two. This leaves a single contribution $v^4$ in degree 6.

For comparison, on the second line above we have
\[
 (-3,-1,3,0)+2(0,2,-1,0)=(-3,3,1,0).
\]
By Lemma~\ref{line} the required coefficient at step $2$ is
\[
      [t^2](1+v^{-4}t)(1+t)(1+v^4t)=v^{-4}+1+v^4 .
\]
\end{example}

\begin{example}\label{mixed}
Keep the rank two seed of Example~\ref{unequal}. Take $u=(1,-2,0,0)$ and $a=(2,1)$. Here $f=(5,2)$, $c=(3,1)$ and $r=2\cdot2\cdot3+3-6\cdot2=3$. The second color has one variable $\beta$ and one complementary variable $z$, with $z=-\beta$ and $\beta^2=0$. Since $z^2=0$, we obtain
\[
       K=(\alpha_1^3+\kappa z^2)(\alpha_2^3+\kappa z^2)=(\alpha_1\alpha_2)^3 .
\]
In the first color multiplication by $K$ adds $3$ to each exponent of a determinant list.
The list $(0,1)$ becomes $(3,4)$, whereas every other list has second entry at least $2$ and hence vanishes after the shift and reduction modulo $t^5$.
The symmetric representative of $(0,1)$ is $1$.
Thus $1,\beta$ give a basis of $L_{a,c}$ in degrees $0,3$.
Since $r=3$, the two powers of $v$ are $2\cdot0-3=-3$ and $2\cdot3-3=3$.
By \eqref{dualformula} the coefficient of $M(-2,2,-2,-1)$ in $F(u)$ is $v^{-3}+v^3$, where
\[
 (1,-2,0,0)-(3,-4,2,1)=(-2,2,-2,-1).
\]
\end{example}

\begin{example}\label{ex}
Let
\[
 B=\begin{pmatrix}0&2&0\\-1&0&1\\0&-2&0\end{pmatrix},
 \quad D=\operatorname{diag}(1,2,1),\quad
 \bt=\binom B{I_3},\quad
 \Lambda=\begin{pmatrix}0&-D\\D&B^tD\end{pmatrix}.
\]
Then $\bt^t\Lambda=(D\mid0)$. Write $S$ for this seed, $R=S_2$, and $T=S_{123}$, where letters are read from left to right. The principal part at $R$ is
\[
                \begin{pmatrix}0&-2&2\\1&0&-1\\-2&2&0\end{pmatrix}.
\]
We compute the coefficient of $M_R(x)$ in $Y=M_T(\e_3)$ for $x=(-2,0,1,1,0,0)$.

On the path from $T$ to $S$ the successive indices are sinks, and $\tau_-$ negates just the current index. Thus all three steps use $E_-$. Immediately before the third mutation from $S$ the frozen part of column 3 is $(2,1,1)^t$ and the mutable part is nonpositive. Undoing this mutation sends $\e_3$ to $(0,0,-1,2,1,1)$, which the next two maps fix. Hence $u=(0,0,-1,2,1,1)$. From $R$ to $S$ take a positive generic weight $(\rho_1,\rho_2,\rho_3)$ with $\rho_3>\rho_2$. Here $xG^t=x$ since $x_2=0$, and
\[
 \xi=(\rho_1+\rho_2,-\rho_2,\rho_3),\qquad
 x-u=-(1,1,1)\bt^t .
\]
To check the weight, the second row at $R$ is $(1,0,-1)$, so $\tau_-$ acts on a vector $(a_1,a_2,a_3)$ by replacing $a_2$ by $a_1-a_2$. This map is its own inverse. Pairing its image with the original weight gives $(\rho_1+\rho_2)a_1-\rho_2 a_2+\rho_3 a_3$. For a nonempty subset of the three colors only $\{2\}$ has negative weight. In particular, the weight of $\{2,3\}$ is $\rho_3-\rho_2>0$.
Use one variable $\alpha_i$ of each color. Both arrows have $m_{ij}=e_{ij}=2$. Write
\[
 K_{12}(\alpha_1,\alpha_2)=\alpha_1^2+\kappa_{12}\alpha_2,\qquad
 K_{23}(\alpha_2,\alpha_3)=\alpha_2+\kappa_{23}\alpha_3^2,
\]
where $\kappa_{12},\kappa_{23}\in\Bbbk^\times$ can be chosen independently. Since $P=1$, the marked numerator is the whole polynomial ring. A nonempty ordinary subset is positive exactly when it contains $1$ or $3$. Every left block containing $3$ contributes the mark factor $\alpha_3$, and the block $\{3\}$ contributes just $\alpha_3$. The other positive left blocks $\{1\}$ and $\{1,2\}$ give $K_{12}$ and $K_{23}$, respectively. The only negative right block $\{2\}$ gives $K_{12}$. Thus the denominator ideal is
\[
 (\alpha_3,\alpha_1^2+\kappa_{12}\alpha_2,\alpha_2+\kappa_{23}\alpha_3^2)
     =(\alpha_3,\alpha_2,\alpha_1^2).
\]
Indeed, modulo the first ideal $\alpha_3=0$, so $\alpha_2=-\kappa_{23}\alpha_3^2=0$ and then $\alpha_1^2=-\kappa_{12}\alpha_2=0$. Conversely each generator of the first ideal belongs to the second. Hence
\[
 C_{(1,1,1)}(\xi)\simeq\Bbbk[\alpha_1]/(\alpha_1^2).
\]
The basis $1,\alpha_1$ has degrees $0,1$. Since $\psi_u(1,1,1)=4-4-1=-1$, the coefficient is $v^{-1+2\cdot0}+v^{-1+2\cdot1}=v^{-1}+v$.

We check this coefficient by quantum mutation. Separate the frozen coordinates by a vertical bar. Undoing mutation $3$ gives
\[
 Y=M_{S_{12}}(0,0,-1\,|\,2,1,1)+M_{S_{12}}(0,1,-1\,|\,0,0,0).
\]
The first term has second coordinate zero. For the other term use column $2$ of $S_1$, namely $(-2,0,-2\,|\,2,1,0)^t$. Thus
\begin{eqnarray*}
 Y&=&M_{S_1}(0,0,-1\,|\,2,1,1)+M_{S_1}(0,-1,-1\,|\,2,1,0)\\
  &&{}+M_{S_1}(2,-1,1\,|\,0,0,0).
\end{eqnarray*}
Only the last term changes on returning to $S$. Its first coordinate is $2$. Since $d_1=1$,
\[
 P_2^{(1)}(t)=(1+v^{-1}t)(1+vt)=1+(v^{-1}+v)t+t^2.
\]
The first exponent is $(-2,-1,1\,|\,2,0,0)$ and the step is $(0,1,0\,|\,-1,0,0)$. Consequently
\begin{eqnarray*}
 Y&=&M_S(0,0,-1\,|\,2,1,1)+M_S(0,-1,-1\,|\,2,1,0)\\
  &&{}+M_S(-2,-1,1\,|\,2,0,0)+(v^{-1}+v)M_S(-2,0,1\,|\,1,0,0)\\
  &&{}+M_S(-2,1,1\,|\,0,0,0).
\end{eqnarray*}
For mutation $2$ from $S$ to $R$, the second and third terms have second coordinate $-1$. Their exponents differ by $\widetilde{\mathbf{b}}_2^t=(2,0,-2\,|\,0,1,0)$, and division by $P_1^{(2)}(t)=1+t$ leaves one term. The last term has second coordinate $1$ and gives two terms. The first and fourth terms have second coordinate zero and stay fixed. We obtain
\begin{eqnarray*}
 Y&=&M_R(0,-1,1\,|\,0,1,0)+M_R(-2,-1,3\,|\,0,0,0)\\
 &&{}+(v^{-1}+v)M_R(-2,0,1\,|\,1,0,0)\\
 &&{}+M_R(-2,1,-1\,|\,2,0,0)+M_R(0,0,-1\,|\,2,1,1).
\end{eqnarray*}
\end{example}

We now examine the dependence on the edge polynomials. One change of variables preserves all the ranks.
Choose $\lambda_i\in\Bbbk^\times$ for each color $i$ and replace each polynomial on an arrow $i\to j$ by
\[
 \lambda_i^{-b_{ij}}K_{ij}(\lambda_i\alpha,\lambda_j\beta).
\]
Scaling every entry of both lists of color $i$ by $\lambda_i$ multiplies the elementary symmetric function of order $s$ on their union by $\lambda_i^s$.
Hence this substitution induces a graded automorphism of $A_{a,c}$.
It carries the old product to the new one up to a nonzero scalar. The ranks in \eqref{mainformula} are therefore unchanged.
The following proposition detects a change that does affect the ranks.
\begin{proposition}\label{oneedge}
Fix an arrow $i\to j$. Let $f_i=b_{ij}$, $f_j=-b_{ji}$ and $f_k=0$ for $k\ne i,j$. Choose
\[
 u_k=-f_k+\sum_{l>k}b_{kl}f_l\quad (1\le k\le n)
\]
and arbitrary frozen entries. At $a_i=1$, $a_j=f_j-1$, $a_k=0$ for $k\ne i,j$, the coefficient
\[
 [v^{-r(a,f-a)}M_S(u-a\bt^t)]F_S(u)
\]
is $1$ if $K_{ij}$ has a nonzero mixed term and $0$ otherwise.
\end{proposition}
\begin{proof}
The recursion \eqref{boxrec} recovers the prescribed $f$. All other colors have empty lists. Retain the single entry $\alpha$ of $\boldsymbol\alpha_i$ and the single entry $\beta$ of $\boldsymbol\beta_j$. Eliminating the two complementary lists in \eqref{finite-ring} gives
\[
 A_{a,f-a}=\Bbbk[\alpha,\beta]/(\alpha^{b_{ij}},\beta^{-b_{ji}}),
 \qquad K=K_{ij}(\alpha,\beta).
\]
Both pure powers vanish. For $0<s<m_{ij}/e_{ij}$ both exponents in \eqref{kernel-new} are strictly below the respective truncation bounds. These monomials are distinct members of the monomial basis, so their sum with the specified coefficients vanishes precisely when every mixed coefficient is zero. The desired coefficient is the rank of multiplication by $K$ on the constants. This proves the assertion.
\end{proof}

In particular, suppose that $m_{ij}/e_{ij}>1$ and two families differ only on the arrow $i\to j$. If one polynomial has a nonzero mixed coefficient and the other has none, the two marked bases are distinct. Indeed, the minimum exponent $u$ identifies the element uniquely in either family. This argument works in any rank.

For example, take $b_{12}=-b_{21}=2$, $d_1=d_2=2$ and $u=(2,-2)$ without frozen variables. At $a=(1,1)$ the degree $r(a,f-a)$ is zero. In the above ring
\[
 K_{12}(\alpha,\beta)=\alpha^2+K_{12;1}\alpha\beta+K_{12;2}\beta^2
                   =K_{12;1}\alpha\beta .
\]
Thus the constant term of $F_S(2,-2)$ is $1$ for $K_{12;1}\ne0$ and $0$ for $K_{12;1}=0$, with $K_{12;2}\ne0$ in both cases.

\section{The marked elements in type \texorpdfstring{$A_1^{(1)}$}{A1(1)}}\label{sec:kron}

We now determine the marked elements in the coefficient-free Kronecker case for every polynomial allowed by \eqref{kernel-new}. Let
\[
 B=\begin{pmatrix}0&2\\-2&0\end{pmatrix},\qquad
 \Lambda=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad D=2I_2 .
\]
Write
\[
 K_{12}(\alpha,\beta)=\alpha^2+\kappa_1\alpha\beta+\kappa_2\beta^2
                    =(\alpha-\rho\beta)(\alpha-\sigma\beta),
 \qquad \kappa_2=\rho\sigma\ne0 .
\]
Here $\kappa_1=-(\rho+\sigma)$ may vanish. We may pass to a splitting field, since a matrix over $\Bbbk$ has the same nonzero minors after any field extension.
Set $\zeta=\sigma/\rho$. Interchanging the two roots replaces $\zeta$ by $\zeta^{-1}$ and preserves its multiplicative order.
The quantum parameter $v$ remains an indeterminate throughout.
Write $X_1=M(\e_1)$ and $X_2=M(\e_2)$. Then $X_1X_2=qX_2X_1$. In this torus \cite[(4.14), (4.19)]{BZ} give
\begin{equation}\label{rank2product}
 X^{(a,b)}=v^{-ab}X_1^a X_2^b,\qquad
 X^{(a,b)}X^{(c,d)}=v^{ad-bc}X^{(a+c,b+d)} .
\end{equation}

Put $F(s,t)=F_S((s,t))$. Then $f_2=[-t]_+$, $f_1=[-s+2f_2]_+$, and position $(i,j)$ gives $X^{(s-2j,t+2i)}$. At $(-1,0)$ the width is $(1,0)$ and at $(2,-1)$ it is $(0,1)$. Both positions on the respective axes have coefficient $1$. Hence
\[
 F(-1,0)=X^{(-1,0)}+X^{(-1,2)},\qquad
 F(2,-1)=X^{(2,-1)}+X^{(0,-1)} .
\]
These are the two single mutations.

For $(s,t)=(l,-l)$ with $l\in\N$, we have $f=(l,l)$. At $l=1$ the position $(1,0)$ has kernel $K_{12}(\alpha,\beta)$ in the ring with $\alpha=\beta=0$, hence its coefficient vanishes. The other three positions have empty kernel products. Put
\begin{equation}\label{zdef}
 Z=F(1,-1)=X^{(1,-1)}+X^{(-1,-1)}+X^{(-1,1)} .
\end{equation}
At $l=2$ and $(i,j)=(1,1)$ the first front list and the second complementary list have one entry each, say $\alpha$ and $\beta$. The two complementary relations give
\[
 A_{a,c}=\Bbbk[\alpha,\beta]/(\alpha^2,\beta^2),\qquad
 K=\kappa_1\alpha\beta.
\]
Multiplication by $K$ sends $1$ to $\kappa_1\alpha\beta$ and kills $\alpha,\beta,\alpha\beta$. Write $\varepsilon$ for its rank. Thus $\varepsilon=1$ if $\kappa_1\ne0$ and $\varepsilon=0$ otherwise. Since $r(a,c)=0$, the constant term of $F(2,-2)$ is $\varepsilon$.

We can also compute this rank by Proposition~\ref{sort}. All four slots start at zero. To obtain a permutation of $0,1$ in each color, the two exponents added by $K_{12}$ must both be $1$. Only the index $s=1$ can contribute. It has weight $\kappa_1$ and gives the lists $(1,0)$ and $(0,1)$. Thus $I=1$ and the one-entry matrix is $D_0=(-\kappa_1)$, of rank $\varepsilon$.

The row $i=0$ and the column $j=2$ have the single-color Gaussian coefficients. The three positions with $i>j$ vanish by the degree bound in Lemma~\ref{diagonal} below. We obtain
\begin{eqnarray*}
 F(2,-2)&=&X^{(2,-2)}+(q+q^{-1})X^{(0,-2)}+X^{(-2,-2)}\\
 &&{}+\varepsilon+(q+q^{-1})X^{(-2,0)}+X^{(-2,2)}.
\end{eqnarray*}
There are nine ordered choices of two letters from \eqref{zdef}. The three equal pairs give $X^{(2,-2)},X^{(-2,-2)},X^{(-2,2)}$. Both ordered pairs of opposite letters give $1$, since their pairing vanishes. For the remaining four pairs use \eqref{rank2product}. For example,
\[
 X^{(1,-1)}X^{(-1,-1)}=v^{-2}X^{(0,-2)},\qquad
 X^{(-1,-1)}X^{(1,-1)}=v^2X^{(0,-2)}.
\]
The two orders of $(-1,-1)$ and $(-1,1)$ give $v^{-2}X^{(-2,0)}$ and $v^2X^{(-2,0)}$. Since $q=v^2$, all nonconstant terms of $Z^2$ agree with those of $F(2,-2)$. The two constant terms are $2$ and $\varepsilon$, respectively. As $F(0,0)=1$, we have
\begin{equation}\label{kr-square}
 Z^2=F(2,-2)+(2-\varepsilon)F(0,0).
\end{equation}
We next determine which diagonal coefficients vanish for arbitrary $l$.

For $0\le i\le l$ and an indeterminate $T$, define
\[
 B_{l,i}(T)=\sum_{0\le p_1<\cdots<p_i<l}
             T^{\sum_{k=1}^i(p_k-k+1)},\qquad B_{l,0}(T)=1 .
\]
Here $B_{l,i}$ is an ordinary Gaussian polynomial in $T$.
Its value at the root ratio $\zeta$ controls the diagonal coefficients. The variable $T$ is independent of the quantum parameter $v$.

\begin{lemma}\label{diagonal}
In $F(l,-l)$ all nonzero positions satisfy $0\le i\le j\le l$.
The coefficient at $(i,i)$ is $1$ if $B_{l,i}(\zeta)\ne0$ and $0$ otherwise.
\end{lemma}
\begin{proof}
With $a=(i,j)$, $c=(l-i,l-j)$, we have
\[
 r(a,c)=2i(l-i)+2j(l-j)-4i(l-j)=2(j-i)(l-j+i).
\]
For $i>j$ this is negative, so Theorem~\ref{duality} gives zero.
For $i=j$ it is zero. The degree of $K$ is then the top degree of $A_{a,c}$.
By the perfect pairing with constants, $K\ne0$ if and only if $\mathcal I_f(K)\ne0$.
In that case the coefficient is $1$ by Theorem~\ref{duality}.

In the interpolation formula of Proposition~\ref{cutprop}, the sum for $K$ has degree zero in the two full root lists, so it is constant.
Choose distinct indeterminates $\omega_0,\ldots,\omega_{l-1}$, put $W=\{\omega_0,\ldots,\omega_{l-1}\}$ and use the lists $\rho W$ and $W$ for colors $1$ and $2$, respectively.
The denominators contain only differences within a color. Write the two selected lists as $\rho I$ and $J$ with $I,J\subseteq W$ of size $i$.
If $I\ne J$, choose $p\in I\setminus J$. The factor $K_{12}(\rho p,p)$ vanishes.
If $I=J$, each pair $p\in I$, $s\in W\setminus I$ contributes
\[
 \frac{(\rho p-\rho s)(\rho p-\sigma s)}
      {(\rho p-\rho s)(p-s)}
 =\rho\,\frac{p-\zeta s}{p-s}.
\]
Consequently
\[
 \mathcal I_f(K)=\rho^{i(l-i)}
   \sum_{\substack{I\subseteq W\\ |I|=i}}
   \prod_{\substack{p\in I\\s\in W\setminus I}}\frac{p-\zeta s}{p-s}.
\]
Set $\omega_j=t^j$ for an indeterminate $t$. In each factor cancel the smaller power of $t$ before setting $t=0$.
For $p=t^b$ and $s=t^c$, the resulting value is $1$ if $b<c$ and $\zeta$ if $b>c$.
If $I=\{t^{p_1},\ldots,t^{p_i}\}$ with $p_1<\cdots<p_i$, then $p_k-k+1$ unselected indices are smaller than $p_k$.
Thus
\[
                  \mathcal I_f(K)=\rho^{i(l-i)}B_{l,i}(\zeta).
\]
Since $\rho\ne0$, this value is nonzero exactly when $B_{l,i}(\zeta)\ne0$. The Laurent coefficient is the rank of the pairing with constants, hence is $1$ or $0$ according as this value is nonzero or zero.
\end{proof}

\begin{lemma}\label{diagunique}
Two finite sums Laurent in $S$ and its two neighbors, supported at
$X^{(l-2j,-l+2i)}$ with $0\le i\le j\le l$, agree if their diagonal coefficients agree.
\end{lemma}
\begin{proof}
Subtract the two sums. The difference has zero coefficient at every diagonal position and is Laurent in all three seeds. Suppose it is nonzero. Choose the least first index $i$ occurring and write $j_0,j'$ for the least and greatest second indices on this row. Then $j_0\ge i+1$. For mutation $2$, increasing $j$ by one subtracts $(2,0)$ from the exponent, and the second exponent stays $-l+2i$. When it is negative, Lemma~\ref{line} gives a divisor of degree $l-2i$ with constant term $1$. The difference $j'-j_0$ between the extreme indices is at least that degree. For nonnegative second exponent $j'-j_0\ge0$ suffices. Thus
\[
 j'\ge i+1+[l-2i]_+\ge i+1+(l-2i)=l-i+1.
\]
In column $j'$ the first index starts at $i$ by the choice of $i$. The first mutable exponent is $l-2j'$. Applying Lemma~\ref{line} in direction $1$ now gives a last index at least $i+[2j'-l]_+$. Since $i<j'$ and $i+j'\ge l+1$, we have $2j'>l$. Hence the last row index in that column is at least $i+2j'-l=j'+(i+j'-l)\ge j'+1$. This contradicts the triangular support.
\end{proof}

We use the normalized Chebyshev polynomials of the second kind as in \cite[Definition~3.4(2)]{DX}. Thus $S_0(z)=1$, $S_1(z)=z$ and $S_{l+1}(z)=zS_l(z)-S_{l-1}(z)$ for $l\ge1$.

We first record the diagonal of a polynomial in $Z$.
Put $A=X^{(1,-1)}$. The three summands of \eqref{zdef} are $A$, $X^{(-1,-1)}$ and $A^{-1}$.
Every word of length $l-2s$ with $0\le 2s\le l$ has both coordinates between $-l$ and $l$, each congruent to $l$ modulo $2$.
Their sum is $-2$ times the number of occurrences of $X^{(-1,-1)}$.
Hence the position of the word satisfies $0\le i\le j\le l$.
A word contributes on the diagonal exactly when it uses only $A$ and $A^{-1}$.
These commute, so for any polynomial in the powers $Z^{l-2s}$ its diagonal part is obtained by replacing $Z$ by $A+A^{-1}$.

We shall use the identity
\begin{equation}\label{chebdiag}
 S_l(A+A^{-1})=\sum_{i=0}^l A^{l-2i}.
\end{equation}
It holds for $l=0,1$. If it holds for $l$ and $l-1$ with $l\ge1$, then
\begin{eqnarray*}
 S_{l+1}(A+A^{-1})
 &=&(A+A^{-1})\sum_{i=0}^l A^{l-2i}-\sum_{i=0}^{l-1}A^{l-1-2i}\\
 &=&\sum_{i=0}^l A^{l+1-2i}+A^{-l-1}
 =\sum_{i=0}^{l+1} A^{l+1-2i}.
\end{eqnarray*}
This proves \eqref{chebdiag}. In the classical notation of \cite[(18.5.2)]{NIST}, $S_l(z)=U_l(z/2)$.

\begin{theorem}\label{cheb}
Let $l\ge0$.
If $\zeta=1$ or $\zeta$ has infinite multiplicative order, then $F(l,-l)=S_l(Z)$.
If $\zeta$ has finite order $d\ge2$, write $l=md+r$ with $0\le r<d$. Then
\begin{equation}\label{krformula}
 F(l,-l)=S_m\big(S_d(Z)-S_{d-2}(Z)\big)S_r(Z).
\end{equation}
\end{theorem}
\begin{proof}
We first work in $\Z[T,t]$. Put $H_s(T)=1+T+\cdots+T^{s-1}$ for $s\ge1$ and write
\[
 P_l(T,t)=\prod_{p=0}^{l-1}(1+T^p t)=\sum_{i=0}^l c_i(T)t^i,
 \qquad c_i(T)=T^{i(i-1)/2}B_{l,i}(T).
\]
Indeed, choosing $i$ factors gives the exponents in $B_{l,i}(T)$ increased by $\sum_{k=1}^i(k-1)$. Comparing the coefficients of $t^i$ in
\[
 (1+t)P_l(T,Tt)=(1+T^l t)P_l(T,t)
\]
gives $(1-T^i)c_i(T)=T^{i-1}(1-T^{l-i+1})c_{i-1}(T)$. Cancel $1-T$ in the polynomial ring to obtain
\[
 H_i(T)c_i(T)=T^{i-1}H_{l-i+1}(T)c_{i-1}(T)
 \qquad(1\le i\le l).
\]
This identity holds at every root ratio $\zeta$. In characteristic zero, $H_s(1)=s\ne0$, and $(1-T)H_s(T)=1-T^s$. Thus $H_s(\zeta)$ vanishes precisely when the order of $\zeta$ is a divisor of $s$ greater than $1$.

Suppose first that $H_s(\zeta)\ne0$ for $1\le s\le l$. Starting with $c_0(\zeta)=1$, the recurrence gives $c_i(\zeta)\ne0$ for every $i$. Since $\zeta\ne0$, Lemma~\ref{diagonal} gives $1$ at every diagonal position.
The recurrence for $S_l$ uses only powers $Z^{l-2s}$ with $0\le 2s\le l$.
Thus $S_l(Z)$ has the required triangular support and the same diagonal by \eqref{chebdiag}.
Both elements lie in $\U_q$ by Theorem~\ref{main}, so Lemma~\ref{diagunique} gives equality.

Now suppose that $\zeta$ has order $d\ge2$.
The powers $1,\zeta,\ldots,\zeta^{d-1}$ are the distinct roots of $t^d-1$. Hence
\[
  P_l(\zeta,t)=\big(1-(-t)^d\big)^m P_r(\zeta,t).
\]
Every coefficient of $P_r(\zeta,t)$ in degrees $0,\ldots,r$ is nonzero by the preceding calculation.
The other factor has nonzero coefficients exactly at the powers $t^{bd}$ for $0\le b\le m$, since the binomial coefficients are nonzero.
As $r<d$, each index $bd+j$ with $0\le b\le m$ and $0\le j\le r$ occurs just once.
By Lemma~\ref{diagonal} these are exactly the indices of the nonzero diagonal entries, each of coefficient $1$.

The polynomial on the right of \eqref{krformula} uses only powers of $Z$ of degree at most $md+r$ and of the same parity as $md+r$.
Indeed $S_d(Z)-S_{d-2}(Z)$ has powers of parity $d$ and degree at most $d$, and the powers in $S_m$ and $S_r$ have parities $m$ and $r$, respectively.
Thus it has triangular support. Subtracting \eqref{chebdiag} for $d-2$ from that for $d$ leaves $A^d+A^{-d}$.
Applying \eqref{chebdiag} twice, we obtain the diagonal part
\begin{eqnarray*}
 S_m(A^d+A^{-d})S_r(A+A^{-1})
 &=&\left(\sum_{b=0}^m A^{d(m-2b)}\right)
    \left(\sum_{j=0}^r A^{r-2j}\right)\\
 &=&\sum_{b=0}^m\sum_{j=0}^r A^{l-2(bd+j)} .
\end{eqnarray*}
This agrees with the diagonal of $F(l,-l)$. The right hand side of \eqref{krformula} belongs to $\U_q$ because $Z$ does.
Lemma~\ref{diagunique} proves the formula.
\end{proof}

\begin{proposition}\label{fan}
For every admissible $K_{12}$, the marked elements outside the ray $(l,-l)$, $l>0$, are precisely the normalized cluster monomials.
\end{proposition}
\begin{proof}
Index the cluster variables by $X_j$, $j\in\Z$, with consecutive pairs forming clusters. The exchange relation \cite[(4.23)]{BZ} specializes to $X_{j-1}X_{j+1}=1+qX_j^2$ in this order, as in \cite[(2.2)]{DX}. After consecutive repetitions are removed, a mutation sequence alternates the two directions. Hence the consecutive pairs exhaust the clusters.

Let $g_j=\min_{\preceq}\supp_S(X_j)$. Since $-(s,t)B^t=(-2t,2s)$ for $s,t\ge0$, moving from the minimum exponent to any exponent in the support can only decrease the first coordinate and increase the second. Thus $g_j$ has the largest first coordinate and the smallest second coordinate. Minimum exponents add under multiplication. Indeed, a pair of displacements $-aB^t,-bB^t$ contributes to the sum of the minima only if $(a+b)B^t=0$, hence $a=b=0$. The product of the two corresponding terms is nonzero. We have
\[
 g_0=(2,-1),\quad g_1=(1,0),\quad
 g_2=(0,1),\quad g_3=(-1,0).
\]
For $j=3$ we have $2g_3=(-2,0)=-\mathbf{b}_2^t$, so $0\prec 2g_3$. The exchange relation gives $g_2+g_4=0$, hence $g_4=(0,-1)$. For $j=4$ and $j=0$ we have $2g_j\prec0$, since $-2g_j=-(s,t)B^t$ with $s=-(g_j)_2>0$ and $t=(g_j)_1\ge0$. At each subsequent step with these signs the minimum on the right is $2g_j$, so $g_{j-1}+g_{j+1}=2g_j$. This gives
\[
            g_j=(j-4,3-j)\quad(j\ge3),\qquad
            g_j=(2-j,j-1)\quad(j\le1),
\]
which verifies the required signs inductively. For instance $g_5=2g_4-g_3=(1,-2)$ and $g_{-1}=2g_0-g_1=(3,-2)$. For increasing $j\ge4$ the difference $g_{j+1}-g_j$ equals $g_j-g_{j-1}=(1,-1)$. In the other direction $g_{j-1}-g_j=g_j-g_{j+1}=(1,-1)$ for $j\le0$. This gives the two formulas without any assumption on later exponents.

The cones on $g_1,g_2$, on $g_2,g_3$ and on $g_3,g_4$ cover three quadrants. In the remaining quadrant write the point as $(s,-t)$ with $s,t\ge0$. If $s>t$, divide $t$ by $s-t$ to obtain $t=h(s-t)+r$, $0\le r<s-t$. Then
\[
 (s,-t)=(s-t-r)(h+1,-h)+r(h+2,-h-1).
\]
If $t>s$, write $s=h(t-s)+r$, $0\le r<t-s$. This gives
\[
 (s,-t)=(t-s-r)(h,-h-1)+r(h+1,-h-2).
\]
In each case the two displayed vectors occur consecutively in the formula for $g_j$, and both multiplicities are nonnegative integers. Take the normalized monomial in that consecutive cluster with these multiplicities. Its minimum exponent is $(s,-t)$, so Proposition~\ref{identify} identifies it with $F(s,-t)$. The origin gives $1$. The sum of the two coordinates of either generator in the first displayed combination is 1, and in the second it is $-1$. Thus no nonempty product from a consecutive pair on either side can have minimum exponent $(l,-l)$ with $l>0$.
\end{proof}

\begin{corollary}\label{krfamilies}
For a fixed coefficient-free quantum Kronecker algebra, two admissible quadratics give the same marked basis if and only if one of the following conditions holds.
\begin{enumerate}
\item Each root ratio is either $1$ or of infinite multiplicative order.
\item Both root ratios have the same finite multiplicative order $d\ge2$.
\end{enumerate}
Over $\Bbbk=\mathbb C$ this construction gives infinitely many distinct strongly positive bases of this algebra.
\end{corollary}
\begin{proof}
By Proposition~\ref{fan}, the elements off the ray are independent of the quadratic.
On the ray Theorem~\ref{cheb} shows that each of the stated classes gives a single basis.
For a ratio of order $d\ge2$ the first deviation from $S_l(Z)$ occurs at $l=d$, where
\[
                  F(d,-d)=S_d(Z)-S_{d-2}(Z).
\]
For a larger finite order, order $1$ or infinite order, the element at this index is $S_d(Z)$.
Their difference is nonzero by \eqref{chebdiag}. The minimum exponent distinguishes this index from every other index in either basis.
Finally, as $\rho$ and $\sigma$ range independently over $\mathbb C^\times$, their ratio runs through $\mathbb C^\times$, which contains elements of every finite order.
Each resulting basis is strongly positive by Corollary~\ref{stronglypositive}. Only the auxiliary polynomial varies. The ring of coefficients of the quantum cluster algebra is always $\coeff$.
\end{proof}

\section{Nonnegative structure constants}\label{sec:product}

We return to an arbitrary acyclic seed $S$ and prove Theorem~\ref{positiveproduct} for all the polynomials in \eqref{kernel-new}.
First we realize $F_S(u)F_S(w)$ as the character of a finite-dimensional graded space of words with two ordered marks.
We then use deletions of letters to compare a subquotient of this space with the space for one mark.
Repeating the construction will give the multiplicities $n_{b,h}$ in \eqref{posprod}.
All row operations are over $\Bbbk$.

\subsection{A word with one mark}
Write $R=\bigoplus_a R_a$ and denote its letter $\alpha^l$ of color $i$ by $[i,l]$, $l\ge0$. Multiplication of letters means \eqref{shuffle}. A word is an ordered list of letters. Its size records the number of letters of each color. A row is the coordinate vector of its expansion in the determinant lists of Section~\ref{sec:poly}, or a linear combination of such vectors. For example, $[i,l][i,k]$ gives $\alpha_1^l \alpha_2^k-\alpha_2^l \alpha_1^k$. Thus interchanging two adjacent letters of the same color changes the sign. In particular a word with two adjacent identical letters is zero. Adjacency matters. For any arrow $1\to2$, we have $K_{21}=1$ by definition. The two assignments of the variables of color $1$ give
\[
 [1,0][2,0][1,0]=K_{12}(\alpha_1,\beta)-K_{12}(\alpha_2,\beta).
\]
The coefficient of $\alpha_1^{b_{12}}$ is $1$, so the two identical letters separated by the letter of color $2$ give a nonzero word.

Every row in $R$ is a linear combination of words. Indeed, in decreasing color order the cross kernels are $1$, and the shuffles within one color give the alternating determinants. Use a mark $[z]$ with no variable for $z\in\Z^m$. In this section write $\T(z),\U(z),W(z)$ for the sums over all positions of the three spaces of Section~\ref{sec:mark}, formed with parameter $z$. Thus $\T(z)$ is spanned by words $r[z]s$ with $r,s$ ordinary. Left and right concatenation use the marked shuffles. For a word in $\T(z)$, ignore the mark in computing its size. Every ordinary letter of color $i$ to its left receives the extra power $[-z_i]_+$, and every such letter to its right receives $[z_i]_+$. In $\U(z)$ a word with a nonempty ordinary prefix before the mark is zero. In particular $\U(z)$ is spanned by $[z]s$.

For an ordinary block of size $a$ and polynomial degree $k$ assign the pair $(-a\bt^t,\phi(a)+2k)$. For a block with mark $[z]$ use $(z-a\bt^t,\psi_z(a)+2k)$. The second coordinate will be called the quantum degree. By Sections~\ref{sec:poly} and~\ref{sec:mark}, juxtaposition of blocks, at most one of which is marked, gives the rule
\begin{equation}\label{concat}
       (x,h)(y,l)=(x+y,h+l+\Lambda(x,y)).
\end{equation}
For three successive blocks of exponents $x,y,z$, either bracketing adds
$\Lambda(x,y)+\Lambda(x,z)+\Lambda(y,z)$ to the sum of the three degrees. This proves associativity. A letter has pair $(-\widetilde{\mathbf{b}}_i^t,d_i(1+2l))$, and a mark has pair $(z,0)$. By a graded array we mean a collection of row spaces indexed by exponent $x$ and quantum degree $h$. We use $V_{x,h}$ for the space at these indices. For a finite graded array $V$ write
\[
                 \chi(V)=\sum_{x,h}\dim V_{x,h}\ v^h M_S(x).
\]
In particular $\chi(\U(z))=F_S(z)$ by Theorem~\ref{duality}.

For instance the pair for $[z][i,l]$ is
\[
 (z-\widetilde{\mathbf{b}}_i^t,\ d_i(1+2l)+\Lambda(z,-\widetilde{\mathbf{b}}_i^t))
 =(z-\widetilde{\mathbf{b}}_i^t,\ d_i(1+2l+z_i)).
\]
Putting the mark on the right reverses the pairing and gives $d_i(1+2l-z_i)$. This explains why the position of a mark must be recorded even though the mark has no variable.

\begin{lemma}\label{normalone}
At each position choose homogeneous lifts $L_c(z)\subset\T_c(z)$ of a basis of $\U_c(z)$, using their linear span. The map
\[
       \bigoplus_{a+c=b}R_a\otimes L_c(z)\longrightarrow \T_b(z),
         \qquad r\otimes g\longmapsto r\star g
\]
is an isomorphism for every $b$.
\end{lemma}
\begin{proof}
Give every ordinary color slope $1$ and give the mark numerator zero and length one. Every marked block has slope less than $1$. A strictly decreasing subdivision therefore has just the marked block, or an ordinary block followed by the marked block. Its ordinary quotient is the entire ordinary space. The marked quotient kills exactly the nonempty ordinary left products. Lemma~\ref{markeddecomp} now gives the assertion. Explicitly, project a row in $\T_b(z)$ to $\U_b(z)$ and lift it using the chosen basis. Subtracting the lift leaves a sum of products of nonempty ordinary prefixes with marked rows of smaller size. Repeat on each smaller marked row and combine successive ordinary factors by associativity. The size decreases at every repetition. The direct sum in Lemma~\ref{markeddecomp} proves that the resulting tensor in each summand is unique.
\end{proof}

\subsection{Two marks and the intervening letters}
The separator $\mid$ records where the first block ends. It contributes neither a variable nor a sign. Take formal pairs $f\mid g$, $f\in\T(u)$, $g\in\T(w)$, linear in each entry. For every ordinary block $r$ impose the relations
\begin{equation}\label{slide}
 (f\star r)\mid g=f\mid(r\star g),\qquad
 (r\star f)\mid g=0\quad\text{if $r$ has positive size}.
\end{equation}
Call the resulting array $V$. Its position is the sum of the two size vectors. Assign to a pair the product \eqref{concat} of its two pairs, including the term $\Lambda(x,y)$. This grading is preserved by moving the separator. The marks stay in the given order. For example, if $r$ and $s$ are ordinary words then
\[
 [u]r\mid s[w]=[u]rs\mid[w],\qquad r[u]\mid[w]=0\quad(|r|>0),
\]
where $|r|$ here counts ordinary letters. In the first equality only the separator moves. No letter crosses a mark.

For instance, $[u][i,l]\mid [j,k][w]=[u]\mid [i,l][j,k][w]$. The letters keep their order and their powers, since neither crosses a mark.

\begin{lemma}\label{twonormal}
The array $V$ has a basis of pairs of basis labels of $\U(u)$ and $\U(w)$ with grading \eqref{concat}. In particular it is finite dimensional and
\[
                         \chi(V)=F_S(u)F_S(w).
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{normalone} to write $g=\sum_j r_j\star l_j$ with $l_j$ in a fixed lifted basis for $w$. Send $f\mid g$ to
\[
                  \sum_j [f\star r_j]_{\U(u)}\otimes l_j .
\]
To check the first relation of \eqref{slide}, decompose $r\star g=\sum_j (r*r_j)\star l_j$. The image of the right side of that relation is
\[
 \sum_j [f\star(r*r_j)]_{\U(u)}\otimes l_j
 =\sum_j [(f\star r)\star r_j]_{\U(u)}\otimes l_j
\]
by associativity. This is the image of the left side. For the second relation each first tensor factor is $[(r\star f)\star r_j]_{\U(u)}=[r\star(f\star r_j)]_{\U(u)}=0$ if $|r|>0$. Conversely send the class of $f$ paired with $l_j$ to $f\mid l_j$. Any change of representative of $f$ is a sum of nonempty left products. These vanish by the second relation.
To check the two compositions, first take $g=l_j$. Its ordinary factor is $1$, so the first map reads the class of $f$ together with this same label $l_j$. In the other direction the sum of the returned pairs is $\sum_j(f\star r_j)\mid l_j=\sum_j f\mid(r_j\star l_j)=f\mid g$. For a pair of positions $b,c$ in the two one-mark bases and degrees $h,l$, the resulting position is $b+c$ and its quantum degree is
\[
           h+l+\Lambda(u-b\bt^t,w-c\bt^t).
\]
In fact the two one-mark weights multiply in the given order.
\begin{eqnarray*}
 (v^h M_S(u-b\bt^t))(v^l M_S(w-c\bt^t))
 &=&v^{h+l+\Lambda(u-b\bt^t,w-c\bt^t)}\\
 &&{}\cdot M_S(u+w-(b+c)\bt^t).
\end{eqnarray*}
Summing over the two homogeneous bases counts each pair exactly once.
This proves the graded identity, including the contribution $v^{\Lambda(u,w)}M_S(u+w)$ of the two empty ordinary words.
\end{proof}

\subsection{Deleting a letter}
On a block $f$ put $z=0$ for an ordinary block and use its mark parameter otherwise. For color $i$ introduce
\[
 G_i^z(t;\boldsymbol{\alpha})=t^{[-z_i]_+}\prod_j\prod_{\beta\in \boldsymbol{\alpha}_j} K_{ij}(t,\beta),\qquad
 \Psi_i^z(t;\boldsymbol{\alpha})=t^{z_i}\prod_j\prod_{\beta\in \boldsymbol{\alpha}_j}
                       \frac{K_{ji}(\beta,t)}{K_{ij}(t,\beta)} .
\]
The products run over all colors and all their entries. Expand at infinity in descending powers of $t$. For $b_{ij}>0$ we have
\begin{eqnarray*}
 \frac{1}{K_{ij}(t,\beta)}
 &=&t^{-b_{ij}}\left(1+\sum_{s=1}^{m_{ij}/e_{ij}}
        K_{ij;s}\beta^{s e_{ij}/d_j}t^{-s e_{ij}/d_i}\right)^{-1}\\
 &=&t^{-b_{ij}}\sum_{k\ge0}(-1)^k
       \left(\sum_{s=1}^{m_{ij}/e_{ij}}
        K_{ij;s}\beta^{s e_{ij}/d_j}t^{-s e_{ij}/d_i}\right)^k .
\end{eqnarray*}
Every summand inside the parentheses in the second line lowers the power of $t$ by at least one. Thus only $k\le r$ can contribute to a drop of $r$ from the leading power. For $b_{ij}<0$ the numerator $K_{ji}(\beta,t)$ is a polynomial in $t$ with leading term $K_{ji}(0,1)t^{-b_{ij}}$. For $b_{ij}=0$ the ratio is $1$. Hence the coefficient of any fixed power in the product is a finite sum.
Write $\Psi_i f$ for multiplication of $f$ by this series. Write $\partial_i(t) f$ for the result of putting the last $i$ variable equal to $t$ and dividing by $G_i^z(t;\boldsymbol{\alpha})$, where $\boldsymbol{\alpha}$ consists of the remaining variables. With no such variable put $\partial_i(t) f=0$. We retain \emph{all} powers of $t$ at this stage. Each series has powers bounded above.

For an arrow $i\to j$, the coefficients of the reciprocal can also be computed recursively. Put $p=m_{ij}/e_{ij}$ and write
\[
 \frac{1}{K_{ij}(t,\beta)}
   =t^{-b_{ij}}\sum_{r\ge0} c_r\,\beta^{r e_{ij}/d_j}t^{-r e_{ij}/d_i}.
\]
Multiplying by $K_{ij}(t,\beta)$ and comparing successive powers of $t$ gives
\[
 c_0=1,\qquad c_r=-\sum_{s=1}^{\min(r,p)}K_{ij;s}c_{r-s}\quad(r\ge1).
\]
In the reverse order the factor is $K_{ij}(\beta,t)$, whose leading term is $K_{ij;p}t^{-b_{ji}}$. Thus positive powers of $t$ can occur before coefficient extraction.

For instance, for the general quadratic of Section~\ref{sec:kron} we have
\begin{eqnarray*}
 \frac{1}{K_{12}(t,\beta)}
    &=&t^{-2}-\kappa_1\beta t^{-3}
            +(\kappa_1^2-\kappa_2)\beta^2 t^{-4}+\cdots,\\
 K_{12}(\beta,t)&=&\kappa_2 t^2+\kappa_1\beta t+\beta^2 .
\end{eqnarray*}
The coefficient $\kappa_1^2-\kappa_2$ comes from $-\kappa_1 c_1-\kappa_2 c_0$. In deleting a letter of color $2$, each preceding letter of color $1$ contributes the leading coefficient $\kappa_2$. For $b_1$ old letters of color $1$ and $a_2$ appended letters of color $2$, the factor in \eqref{oldscale} below is therefore $\kappa_2^{b_1a_2}\ne0$.

Here and below a symmetric multiplier means a polynomial symmetric separately in each color. On a pair it is evaluated on the union of the lists of each color, expanding it as a sum of products in the two sets of variables. It respects both rules \eqref{slide}. Indeed, in any division into three blocks the multiplier is separately symmetric on each block and the two expansions on the same three lists agree. The same argument applies to the coefficients of $\Psi_i$ on the union, since the factors for the variables multiply and the exponents of the marks add.

\begin{lemma}\label{deletepair}
On a pair with second size $c$ set
\begin{equation}\label{deltapair}
 \partial_i(t)(f\mid g)
   =(-1)^{c_i}(\partial_i(t)f)\mid g
                     +(\Psi_i f)\mid(\partial_i(t)g).
\end{equation}
On the right, coefficients of products of series are taken by convolution. Then $D_{i,s}=[t^{-s}]\partial_i(t)$, $s\ge1$, is well defined on $V$. The same extraction on a single block is well defined on $\U(z)$.
\end{lemma}
\begin{proof}
First consider a word in a single block. In the signed shuffle sum fix the letter assigned to the last variable of color $i$. If this is $[i,l]$, each later variable contributes a kernel cancelled by the denominator. Each earlier variable $\beta$ of color $j$ leaves the ratio $K_{ji}(\beta,t)/K_{ij}(t,\beta)$. If the mark precedes the chosen letter its contribution after division is $t^{[z_i]_+-[-z_i]_+}=t^{z_i}$. If it follows, its contribution is $t^{[-z_i]_+-[-z_i]_+}=1$. Moving the chosen variable to the last position contributes a minus sign for each later letter of the same color. Hence deleting the letter amounts to multiplying the remaining word by
\begin{equation}\label{deleteletter}
 (-1)^{\#\{\text{later letters of color }i\}}\,
 t^{l+\sum_{\text{earlier marks }[z]}z_i}
 \prod_{\text{earlier letters }(j,\beta)}
                   \frac{K_{ji}(\beta,t)}{K_{ij}(t,\beta)} .
\end{equation}
Each coefficient in the earlier variables is a polynomial, since the leading coefficients of the kernels in $t$ are nonzero constants. A power of $\beta$ increases the exponent of its letter. Thus every coefficient belongs to the corresponding word space. The rule respects polynomial identities within the block by its definition as substitution and division.

In a pair there are two possibilities. For deletion in $f$ one must also pass the $c_i$ later letters of color $i$ in $g$, producing $(-1)^{c_i}$. For deletion in $g$ the first mark and every variable of $f$ precede the chosen letter. Their combined contribution is $\Psi_i f$. This gives the two terms of \eqref{deltapair}. If the highest exponents of two series are $d$ and $e$, the product at $t^{-s}$ uses only exponents $j$ of the first series with $-s-e\le j\le d$. Hence the indicated convolution is finite.

For two adjacent blocks $A,B$ with at most one mark in total, partition the choices of the deleted letter according to the block containing it. If $B$ has size $c$, this gives
\[
 \partial_i(t)(A\star B)=
 (-1)^{c_i}(\partial_i(t)A)\star B+(\Psi_i A)\star(\partial_i(t)B).
\]
Here the ordinary product is understood if neither block has a mark. Indeed, if the last variable of color $i$ is assigned to $A$, its kernels with all variables in $B$ cancel the corresponding factors in the denominator. It passes $c_i$ variables of color $i$. If it is assigned to $B$, each variable $\beta$ of color $j$ in $A$ contributes $K_{ji}(\beta,t)$ to the numerator and $K_{ij}(t,\beta)$ to the denominator. When the mark $[z]$ is in $A$ the remaining power is $t^{[z_i]_+-[-z_i]_+}=t^{z_i}$. These are precisely the factors of $\Psi_i$ on $A$. Also $\Psi_i(A\star B)=(\Psi_i A)\star(\Psi_i B)$, by taking the product on the union of the lists.

For the first relation of \eqref{slide} write $a$ for the size of $r$ and $c$ for the size of $g$. Separate the choices into deletions from $f$, from $r$ and from $g$. In the first case the deleted variable passes $a_i+c_i$ slots of its color outside $f$. In the second it passes $c_i$ slots and the earlier block $f$ contributes $\Psi_i$. In the third it passes no further block and both earlier blocks contribute their series. On either placement of the separator the three contributions, using that relation coefficient by coefficient, are
\begin{eqnarray*}
 &&(-1)^{a_i+c_i}((\partial_i(t)f)\star r)\mid g,\\
 &&(-1)^{c_i}((\Psi_i f)\star(\partial_i(t)r))\mid g,\\
 &&((\Psi_i f)\star(\Psi_i r))\mid(\partial_i(t)g).
\end{eqnarray*}
We next check the second relation of \eqref{slide}. In $(r\star f)\mid g$ the ordinary prefix $r$ has positive size. If the deletion is in $f$ or $g$, every coefficient still has an ordinary prefix of the same positive size. Indeed the factors from $\Psi_i r$ are symmetric multipliers on the variables of $r$. If the deletion is in $r$ and $|r|\ge2$, each coefficient has an ordinary prefix of size $|r|-1>0$. Both kinds of terms vanish by the second relation.

It remains to consider a prefix consisting of a single letter $[j,l]$. A deletion in this prefix requires $i=j$. There is no preceding letter or mark. After cancellation of the later kernels its contribution is
\[
           (-1)^{b_i+c_i}t^l(f\mid g),
\]
where $b$ is the size of $f$ and $c$ is the size of $g$. Since $l\ge0$, its coefficient at $t^{-s}$ is zero for every $s\ge1$. This proves that $D_{i,s}$ annihilates the second relation as well. For one mark the same computation on $r\star f$ omits the block $g$ and gives the sign $(-1)^{b_i}$ in the single-letter case. Hence $D_{i,s}$ descends to $\U(z)$. Taking only negative powers on the second block before multiplication by $\Psi_i f$ could lose terms and is not used here.
\end{proof}

Append a letter $[j,l]$ at the right end by the operation $E_{j,l}$, $l\ge0$. On a pair this replaces $f\mid g$ by $f\mid(g\star[j,l])$, so it respects \eqref{slide} by associativity. In a composition of operations the rightmost operation acts first. Write $\delta_{ij}=1$ for $i=j$ and $0$ otherwise. At position $a$ write $x=u+w-a\bt^t$ in $V$ and $x=z-a\bt^t$ in $\U(z)$. In either array let $P$ be a symmetric multiplier and put $P(\boldsymbol{\alpha}\cup_i \beta)=\sum_{k\ge0}P_k(\boldsymbol{\alpha})\beta^k$ on inserting one new variable of color $i$. We have
\begin{eqnarray}
 D_{i,s} E_{j,l}-(-1)^{\delta_{ij}}E_{j,l} D_{i,s}
 &=&\delta_{ij}[t^{-s}]t^l\Psi_i(t),\label{DEprod}\\
 P E_{i,l}&=&\sum_{k\ge0}E_{i,l+k}P_k,\label{PEprod}\\
 D_{i,s}P&=&\sum_{k\ge0}P_k D_{i,s+k}.\label{DPprod}
\end{eqnarray}
We check the three identities in order. Apply $D_{i,s}$ after appending $[j,l]$. Each deletion of an old letter has the same earlier letters as before. There is one more later letter of color $i$ exactly if $i=j$, so these choices sum to $(-1)^{\delta_{ij}}E_{j,l}D_{i,s}$. The only remaining choice is the new letter itself. It requires $i=j$, has no later letter and contributes $[t^{-s}]t^l\Psi_i(t)$ by \eqref{deleteletter}. This gives \eqref{DEprod}.

For \eqref{PEprod}, in each assignment let $\beta$ be the variable of the appended letter. Choosing $P_k(\boldsymbol{\alpha})\beta^k$ from the multiplier raises its exponent from $l$ to $l+k$ and acts on the old variables by $P_k$. Summing over the assignments gives the second identity. For \eqref{DPprod} it is the deleted variable which carries $t^k$. The coefficient of $t^{-s}$ after multiplication by $t^k$ is the old coefficient at $t^{-s-k}$. Thus the deletion index is $s+k$. These expansions are finite because $P$ is polynomial.

For an elementary symmetric multiplier of order $r\ge1$ in color $i$, each $r$-subset either avoids the new variable or contains it once. Thus only $P_0$ and $P_1$ occur. They are the elementary symmetric polynomials of orders $r$ and $r-1$ in the old variables. In particular, if $P$ is the sum of the variables of color $i$, \eqref{DPprod} gives $D_{i,s}P=P_0 D_{i,s}+D_{i,s+1}$, where $P_0$ is the sum on the remaining list.

On $V$ the series in \eqref{DEprod} uses both marks and all variables. Its leading term is
\begin{equation}\label{psilead}
 \Psi_i(t)=\lambda_i(a)t^{x_i}
              \left(1+\sum_{r>0} C_{i,r}(\boldsymbol{\alpha})t^{-r}\right),
           \qquad \lambda_i(a)\in\Bbbk^\times .
\end{equation}
To see this, for a letter of color $j$ with $b_{ij}>0$ the denominator has degree $b_{ij}$ in $t$ and leading coefficient 1. For $b_{ij}<0$ the numerator has degree $-b_{ij}$ and leading coefficient $K_{ji}(0,1)$. In both cases the contribution to the highest exponent is $-b_{ij}$. Including the marks, the exponent is $u_i+w_i-\sum_j b_{ij}a_j=x_i$. For a single mark replace $u_i+w_i$ by $z_i$. The product of the leading coefficients is the scalar
\[
             \lambda_i(a)=\prod_{j\,\colon\,b_{ij}<0}K_{ji}(0,1)^{a_j}.
\]
Each factor is nonzero by \eqref{kernel-new}, and $\lambda_i(0)=1$ by the empty product convention. A drop of $r$ powers of $t$ in a homogeneous numerator supplies polynomial degree $d_i r$ in the other variable. The same holds for a reciprocal by the expansion above, since both the drops and the degrees add. Consequently $C_{i,r}$ is separately symmetric of degree $d_i r$. A multiplier of polynomial degree $k$ raises the quantum degree by $2k$.

At exponent $x$ the quantum degree increments are
\begin{equation}\label{dchanges}
 E_{i,l}:\ d_i(1+x_i+2l),\qquad
 D_{i,s}:\ d_i(-1+x_i+2s).
\end{equation}
For addition, the new letter contributes $d_i(1+2l)$ and its pairing with the preceding word contributes $\Lambda(x,-\widetilde{\mathbf{b}}_i^t)=d_i x_i$. For deletion let $x',x''$ be the sums of exponents strictly before and strictly after the chosen letter. From \eqref{concat}, the contribution removed from the degree is
\[
  d_i(1+2l)+\Lambda(x',-\widetilde{\mathbf{b}}_i^t)+\Lambda(-\widetilde{\mathbf{b}}_i^t,x'')
       =d_i(1+2l+x'_i-x''_i).
\]
The largest exponent in \eqref{deleteletter} is $l+x'_i$. To reach $-s$ we must drop $l+x'_i+s$ powers. A negative drop is impossible. Otherwise the surviving letters gain polynomial degree $d_i(l+x'_i+s)$, counted twice in the quantum degree. Since $(-\widetilde{\mathbf{b}}_i^t)_i=-b_{ii}=0$, we have $x'_i+x''_i=x_i$. The net change is
\begin{eqnarray*}
 &&-d_i(1+2l+x'_i-x''_i)+2d_i(l+x'_i+s)\\
 &=& d_i(-1+x'_i+x''_i+2s)=d_i(-1+x_i+2s).
\end{eqnarray*}
In particular it depends only on $x,i,s$, even when many choices of the deleted letter contribute.

\subsection{A test for one mark}
For a list $a$ of slot counts, a complete deletion is a sequence of $D_{i,s}$ using each color exactly $a_i$ times, in any order, with $s\ge1$. At size zero include the empty test.
As a one-color example, suppose $z_i=-2$ and no other color occurs. Deleting from $[z][i,l]$ gives $t^{l-2}[z]$. For $l=0,1$ the respective successful tests have $s=2,1$. For $l\ge2$ there is no negative power. For two letters of powers $0,1$ in this order, deletion of the first has sign $-$ and deletion of the second has sign $+$. Hence
\[
 \partial_i(t)([z][i,0][i,1])
       =-t^{-2}[z][i,1]+t^{-1}[z][i,0].
\]
In operator order we obtain
\[
 D_{i,1}D_{i,2}([z][i,0][i,1])=-[z],\qquad
 D_{i,2}D_{i,1}([z][i,0][i,1])=[z].
\]
The two tests give a single row $(-1,1)$ of rank one.

\begin{lemma}\label{separateproduct}
Complete deletions distinguish all rows of $\U_a(z)$. In particular, form the matrix whose rows are words appended to $[z]$ with size $a$, whose columns are complete deletions, and whose entries are the resulting scalars at $[z]$. Its rank on the rows of quantum degree $k$ equals $[v^kM_S(z-a\bt^t)]F_S(z)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{injection}, $\U_a(z)$ embeds in $W_a(z)$. We first check that deletion commutes with this inclusion. Since ordinary letters generate $R$, the denominator of $W_a(z)$ is spanned by $[j,l]\star f$, where $f$ is an arbitrary full marked row. Split the assignments of the last variable of color $i$ between the two blocks as in Lemma~\ref{deletepair}. If it belongs to the left letter, we get zero for $i\ne j$ and a signed multiple of $t^lf$ for $i=j$. Neither contributes to $[t^{-s}]$ for $s\ge1$. Otherwise every coefficient still has one ordinary letter on the left, so belongs to the denominator at the smaller size. This argument uses only alternation of $f$. Hence the same substitution and division define deletion on $W_a(z)$ and on its indicated subspace.

Delete colors in the order $1,\ldots,n$. Suppose the earlier colors have been removed. By Lemmas~\ref{full} and~\ref{monic}, the remaining later colors give a coefficient ring $A$ independent of the current color $i$. With the Vandermonde restored, the current list has a free basis over $A$ of determinants of strictly increasing exponents in $0,\ldots,N-1$, where $N=\deg_t G_i^z(t;\boldsymbol{\alpha})$. Here $N=[-z_i]_++\sum_{j>i} b_{ij}a_j$, where $a_j$ counts the remaining slots of color $j$. If there are more than $N$ slots the space is zero. The same monic polynomial is used throughout the deletion of color $i$. Indeed $K_{ii}=1$, so removing a slot of that color changes neither $G_i^z$ nor the later relations. If $q$ is a symmetric polynomial in the later colors, substitution of $t$ in the current list and division by $G_i^z$ leave $q$ as a common factor. Hence $D_{i,s}(qf)=qD_{i,s}f$ on these quotients. In particular each of these maps is $A$-linear until the last slot of color $i$ is removed.

On a single slot the matrix
\[
 \left([t^{-s}]\frac{t^l}{G_i^z(t;\boldsymbol{\alpha})}\right)_
                     {1\le s\le N,\ 0\le l<N}
\]
is zero for $s+l<N$ and has entry $1$ for $s+l=N$. Indeed $1/G_i^z$ begins with $t^{-N}$, so a term at $t^{-s}$ requires $l-N\ge-s$. At equality only the leading term contributes. Reversing the columns gives a lower triangular matrix with diagonal 1. Starting with the first row and successively subtracting multiples of it from later rows gives the identity by induction, without division in $A$. This proves invertibility even if $A$ has zero divisors. We now recover the coefficient of any one determinant. Let the current color have $r$ slots. From the inverse of the single-slot matrix, for each $0\le l<N$ we obtain an $A$-linear combination of the tests $D_{i,1},\ldots,D_{i,N}$ which takes $t^l$ to $1$ and every other power $t^k$, $0\le k<N$, to zero. The coefficients of this combination use only later colors. Deletion of color $i$ leaves them unchanged.

For example, for $N=2$ write $G_i^z(t;\boldsymbol{\alpha})=t^2+c_1t+c_0$. The first terms of its reciprocal are $t^{-2}-c_1t^{-3}+\cdots$. With columns $1,t$ the matrix is
\[
 \begin{pmatrix}0&1\\1&-c_1\end{pmatrix}.
\]
Thus $D_{i,1}$ extracts the coefficient of $t$ and $D_{i,2}+c_1D_{i,1}$ extracts the constant coefficient on these representatives. No inverse of $c_1$ is needed.

Fix $0\le e_1<\cdots<e_r<N$. Use first the combination for $e_r$ on the last variable. In the expansion of a determinant along its last column, only the row with exponent $e_r$ can survive. If there is no such row, the result is zero. Use next the combination for $e_{r-1}$ on the last remaining variable and continue down to $e_1$. To survive all $r$ operations, a determinant must contain every one of the prescribed exponents. Since there are exactly $r$ rows and the exponents increase, it is the prescribed determinant. In this determinant we always remove the last row and last column, so every cofactor sign is $+1$. Thus the result is precisely the coefficient of the prescribed determinant in $A$.

Each of these successive extractions expands into a linear combination over $A$ of strings of actual deletions of color $i$. If all those strings gave zero, every determinant coefficient would vanish. Hence for any nonzero row at least one string gives a nonzero row on the later colors. Choose such a string and repeat on the next color, skipping empty lists. After the last color the result is a nonzero scalar. This proves separation.

The order of these tests is relevant. The coefficients used for color $i$ may depend on later colors. We use the linear combinations only to prove that at least one actual string is nonzero. We choose such a string before deleting the next color. Thus no commutation of a later deletion past those coefficients is required.

For fixed size and quantum degree the list of appended words is finite. Indeed the colors have only finitely many orders, and for each order \eqref{dchanges} fixes $\sum_j 2d_{i_j}l_j$ for the nonnegative letter exponents $l_j$. The list of potentially nonzero tests is also finite. For a fixed color order the successive exponent vectors are determined by the positions alone. A nonzero complete test must end in degree zero, so \eqref{dchanges} fixes the sum of the positive integers $2d_{i_j}s_j$. The appended words span $\U_a(z)$. The map sending a row to all its test values is injective by the preceding argument, so its matrix on the spanning words has rank equal to the dimension in each quantum degree. The last assertion follows from $\chi(\U(z))=F_S(z)$.
\end{proof}

\subsection{Elimination of the two-mark rows}
The next argument explains why we can remove a whole marked element at a time while retaining nonnegative multiplicities.

\begin{proof}[Proof of Theorem~\ref{positiveproduct}]
Start with $V$ of Lemma~\ref{twonormal}. At any stage let $Y$ be the finite graded array under consideration. We keep the operations $E,D$ and the symmetric multipliers on it. We will pass only to graded subspaces stable under these operations and to quotients by such subspaces. Thus \eqref{DEprod}--\eqref{dchanges} persist with the original total positions.

More precisely, if a subspace is stable, every operation sends two representatives of the same quotient class to representatives of the same class. Any identity between compositions therefore remains valid after restriction and passage to the quotient. The exponent attached to a surviving position $c$ is always $u+w-c\bt^t$, even when the smallest surviving position is no longer zero.

\smallskip
\noindent\emph{Step 1. Choose a starting row.}
If $Y\ne0$, choose an occupied position $b$ of minimum $|b|$, and there a nonzero row $y$ of maximum quantum degree $h$. Put $z=u+w-b\bt^t$. A deletion of color $i$ would take $y$ to position $b-\e_i$. This position is either outside the array or of smaller total size, so $D_{i,s}y=0$. A symmetric multiplier of positive homogeneous degree $k$ keeps position $b$ and raises the quantum degree from $h$ to $h+2k$. By the choice of $h$ it also kills $y$. In particular every $C_{i,r}$ with $r>0$ in \eqref{psilead} kills $y$, and hence
\[
                   \Psi_i(t)y=\lambda_i(b)t^{z_i}y.
\]
Let $J$ be the span of $y$ and the words appended to $y$. Appending preserves $J$ by definition. We verify the other two operations by induction on word length. On the empty word every multiplier acts by its constant term and every deletion is zero. If a word ends in $[j,l]$, use \eqref{PEprod} to move a multiplier past the last letter. Each term is a multiplier on the shorter word followed by an append, hence lies in $J$. Having proved multiplier stability, use \eqref{DEprod} on the same last letter. The old-letter terms append to a deletion of the shorter word. The new-letter term is a coefficient of $\Psi_i$ acting on that shorter word and is a symmetric multiplier. Both lie in $J$. Each append increases the size by one, so the part of $J$ at $b$ is exactly $\Bbbk y$.

For one letter this argument gives, in particular,
\[
 D_{i,s}E_{j,l}y=
 \begin{cases}
 \lambda_i(b)y,&i=j\ \text{and }l+z_i=-s,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Indeed, the old-letter term contains $D_{i,s}y=0$. The other term vanishes unless $i=j$, and its scalar is then the coefficient of $t^{-s}$ in $\lambda_i(b)t^{l+z_i}$.

\smallskip
\noindent\emph{Step 2. Compare complete tests with a single mark.}
At position $b+a$ apply complete deletions of size $a$ to an appended word and take the coefficient of $y$. Compare with the same word and the same tests starting at $[z]$ in $\U(z)$. We claim that the former entry is the latter times
\begin{equation}\label{oldscale}
 \prod_i \lambda_i(b)^{a_i}
     =\prod_{j\to i}K_{ji}(0,1)^{b_j a_i}.
\end{equation}
We prove the comparison for one deletion first. Write an appended word in operator order as
\[
 \mathcal E=E_{j_r,l_r}\cdots E_{j_1,l_1},
 \qquad a=\sum_{p=1}^r\e_{j_p}.
\]
Thus the letters occur from left to right in the order $1,\ldots,r$. We use either $y$ or $[z]$ as the initial row $y_0$. Both have exponent $z$ and are killed by all deletions. Step~1 and \eqref{psilead} give
\[
 \Psi_i(t)y_0=\lambda_i(b_0)t^{z_i}y_0,\qquad
 b_0=b\ \text{for }y_0=y,\qquad b_0=0\ \text{for }y_0=[z].
\]
For the single mark this follows directly from the empty product in the definition of $\Psi_i$.

For each $p$ with $j_p=i$, put $\nu_i(p)=\#\{d>p:j_d=i\}$ and introduce one variable $\beta_d$ for each $d<p$. Define the scalars $c_{p,\mathbf{k}}$ by
\[
 \sum_{\mathbf{k}\in\N^{p-1}}c_{p,\mathbf{k}}
                 \prod_{d<p}\beta_d^{k_d}
   =[t^{-s}]\,t^{l_p+z_i}
                 \prod_{d<p}\frac{K_{j_d i}(\beta_d,t)}{K_{i j_d}(t,\beta_d)}.
\]
Here $i,s$ and the word are fixed. This is a polynomial by the expansion at infinity preceding Lemma~\ref{deletepair}, so only finitely many $c_{p,\mathbf{k}}$ are nonzero. For $p=1$ the empty tuple has coefficient $[t^{-s}]t^{l_1+z_i}$. Write $\mathcal E_{p,\mathbf{k}}$ for the word obtained by omitting letter $p$ and replacing $l_d$ by $l_d+k_d$ for each $d<p$. We claim that
\begin{equation}\label{singlecomparison}
 D_{i,s}\mathcal E y_0
   =\lambda_i(b_0)
      \sum_{p\,\colon\,j_p=i}(-1)^{\nu_i(p)}
                 \sum_{\mathbf{k}}c_{p,\mathbf{k}}\mathcal E_{p,\mathbf{k}}y_0 .
\end{equation}

To prove this, move $D_{i,s}$ through the operators from $E_{j_r,l_r}$ down to $E_{j_1,l_1}$ by \eqref{DEprod}. The term reaching $y_0$ is zero. Using the second term of \eqref{DEprod} at position $p$ is possible exactly when $j_p=i$. Passing the operators with $d>p$ gives the sign $(-1)^{\nu_i(p)}$. The remaining multiplier is the coefficient of $t^{-s}$ in $t^{l_p}\Psi_i(t)$ on the prefix of length $p-1$.

For $p>1$, on adding the last letter of this prefix the defining product for $\Psi_i(t)$ acquires the factor $K_{j_{p-1} i}(\beta_{p-1},t)/K_{i j_{p-1}}(t,\beta_{p-1})$. In each coefficient of the series, \eqref{PEprod} replaces a power $\beta_{p-1}^{k_{p-1}}$ by an increase of $k_{p-1}$ in the exponent of that letter. The other multiplier acts on the shorter prefix. Applying this argument down to the empty prefix accounts for every factor with $d<p$ exactly once. The last series acts on $y_0$ by $\lambda_i(b_0)t^{z_i}$. This proves \eqref{singlecomparison}, including the empty prefix case. Only identities of the induced operations were used, so the formula holds in every subquotient under consideration.
To illustrate the two possible deletion sites, consider $E_{j,k}E_{i,l}y$ with $i\ne j$. By \eqref{DEprod},
\begin{eqnarray*}
 D_{i,s} E_{j,k}E_{i,l} y
 &=& E_{j,k}D_{i,s}E_{i,l} y\\
 &=&\lambda_i(b)\big([t^{-s}]t^{l+z_i}\big)E_{j,k}y,\\
 D_{j,s} E_{j,k}E_{i,l} y
 &=&-E_{j,k}D_{j,s}E_{i,l}y
       +\big([t^{-s}]t^k\Psi_j(t)\big)E_{i,l}y\\
 &=&\big([t^{-s}]t^k\Psi_j(t)\big)E_{i,l}y .
\end{eqnarray*}
In the last line $D_{j,s}E_{i,l}y=E_{i,l}D_{j,s}y=0$. Inserting the variable of the letter of color $i$ into $\Psi_j$ gives the ratio in the preceding paragraph. After that ratio has been expanded, only the scalar $\lambda_j(b)$ distinguishes the two tests.

Now fix a complete test $\mathcal D=D_{i_r,s_r}\cdots D_{i_1,s_1}$ of size $a$. We prove by induction on $r$ that for every appended word of size $a$,
\[
 \mathcal D\mathcal E [z]=\gamma[z]\quad\Longrightarrow\quad
 \mathcal D\mathcal E y=
          \gamma\left(\prod_i\lambda_i(b)^{a_i}\right)y .
\]
For $r=0$ this is the empty test. Apply \eqref{singlecomparison} with $i=i_1$ and $s=s_1$. The two sums have the same signs, coefficients and shortened words. Their outside factors are $1$ for $[z]$ and $\lambda_i(b)$ for $y$. Each shortened word has size $a-\e_i$, and the remaining test is complete for that size. By induction each of its values acquires the common factor
\[
            \prod_j\lambda_j(b)^{a_j-\delta_{ij}} .
\]
Multiplying by $\lambda_i(b)$ gives \eqref{oldscale} in every summand. Adding proves the assertion, including when the single-mark value is zero by cancellation. Since all $K_{ji}(0,1)$ on incoming arrows are nonzero, this scalar is invertible and independent of the word, the deletion order and the indices $s_p$. The two initial degrees are $h$ and $0$. Their exponents agree at every append, so \eqref{dchanges} preserves the degree difference $h$.

\smallskip
\noindent\emph{Step 3. Retain precisely the detectable rows.}
At position $b+a$ take the intersection of the kernels of all complete deletions of size $a$. Explicitly, put
\[
 N_{b+a}=\bigcap_{\mathcal D}\ker\big(\mathcal D\colon J_{b+a}\longrightarrow\Bbbk y\big),
 \qquad N=\bigoplus_{a\in\N^n}N_{b+a},
\]
where $\mathcal D$ runs through the complete deletion strings of size $a$. For a fixed string of deletions, the successive positions are fixed. By \eqref{dchanges} the total degree change is therefore the same for every input at $b+a$. Inputs of different degrees cannot cancel under this string. Thus $N$ is graded. At $b$ the empty test sends $y$ to itself, so $N_b=0$.

Take a row $r\in N$ at $b+a$. If $a_i>0$, apply $D_{i,s}$ and then any complete test of size $a-\e_i$. Together these are a complete test of size $a$, so the result is zero. Thus $D_{i,s}r\in N$. If $a_i=0$, the position $b+a-\e_i$ lies outside $b+\N^n$. Since $J$ is stable and has no row there, $D_{i,s}r=0$.

For a symmetric multiplier $P$ we have, by \eqref{DPprod},
\[
            D_{i,s}(Pr)=\sum_{k\ge0}P_kD_{i,s+k}r.
\]
Move each remaining multiplier past the next deletion in the same way. All new test indices are positive, since each change adds a nonnegative integer. After the last deletion each summand is a multiplier applied to a complete test of $r$ of the original color sequence. Every such test gives zero. Hence $Pr\in N$.

Finally we prove $E_{j,l}r\in N$ by induction on $|a|$. At $|a|=0$ we have $r=0$. For $|a|>0$ choose the first deletion of a complete test of $E_{j,l}r$. By \eqref{DEprod},
\[
 D_{i,s}E_{j,l}r
 =(-1)^{\delta_{ij}} E_{j,l}D_{i,s}r+
       \delta_{ij}\big([t^{-s}]t^l\Psi_i(t)\big)r .
\]
The last term lies in $N$ by multiplier stability. In the first term $D_{i,s}r$ is zero or belongs to $N$ with one fewer appended letter. The induction hypothesis puts that term in $N$ as well. The remaining deletions form a complete test at position $b+a+\e_j-\e_i$ and hence give zero. Since the first deletion was arbitrary, $E_{j,l}r\in N$. This proves stability under all three operations.

Every complete test takes a row at $b+a$ back to $J_b=\Bbbk y$. Record the coefficient of $y$ for each test. This gives a linear map from $J_{b+a}$ to the space of test lists. Its kernel is exactly $N_{b+a}$. Thus two rows have equal lists if and only if they have the same class in $J/N$. Since the appended words span $J$, counting independent lists in a given degree counts a basis of that degree in $J/N$. Compare these lists with those obtained from $[z]$ in Lemma~\ref{separateproduct}. Use the same words as rows and the same strings of deletions as columns, retaining a zero row if its word vanishes. For a fixed degree these matrices may be restricted to the finite word and test lists of Lemma~\ref{separateproduct}, since the same degree difference $h$ holds throughout a given test by \eqref{dchanges}. By Step~2 the entire matrix at this position is multiplied by the single nonzero scalar \eqref{oldscale}. In particular each minor of size $j$ is multiplied by the $j$th power of that scalar, so exactly the same minors are nonzero. Thus for each integer $k$ its rank on words of quantum degree $h+k$ equals the rank for the single mark on words of quantum degree $k$. Since $u+w-(b+a)\bt^t=z-a\bt^t$, we obtain
\[
 \dim_{\Bbbk}(J/N)_{z-a\bt^t,h+k}
     =[v^k M_S(z-a\bt^t)]F_S(z).
\]
The equality of dimensions also covers the case in which a word is zero on one side. Its complete list is then zero on both sides by \eqref{oldscale}. On the side of $J$ this says exactly that the class in $J/N$ vanishes. On the one-mark side Lemma~\ref{separateproduct} gives vanishing in $\U(z)$. Multiplying the displayed dimensions by $v^{h+k}M_S(z-a\bt^t)$ and summing over $a,k$ gives
\begin{equation}\label{onepiece}
                         \chi(J/N)=v^h F_S(z).
\end{equation}
In particular the starting row accounts for one copy of this entire polynomial, including all its lower terms.

\smallskip
\noindent\emph{Step 4. Repeat on the remaining rows.}
We have $N\subseteq J\subseteq Y$. In every position and quantum degree, extend a basis of $N$ first to a basis of $J$ and then to a basis of $Y$. The two lists added in these extensions project to bases of $J/N$ and $Y/J$, respectively. Thus
\begin{eqnarray*}
 \chi(Y)&=&\chi(J)+\chi(Y/J)\\
        &=&\chi(N)+\chi(J/N)+\chi(Y/J).
\end{eqnarray*}
Substituting \eqref{onepiece} gives
\[
                   \chi(Y)=v^h F_S(z)+\chi(N)+\chi(Y/J).
\]
Apply the same procedure separately to $N$ and $Y/J$. The empty test detects $y$, so $J/N$ contains the nonzero class of $y$. In particular,
\[
 \dim N+\dim(Y/J)=\dim Y-\dim(J/N)\le\dim Y-1 .
\]
The sum of the dimensions of all arrays still to be processed therefore decreases at each step. After at most $\dim V$ steps no array remains. At each step we have recorded one summand $v^hF_S(u+w-b\bt^t)$. Grouping together the steps with the same $b,h$ gives \eqref{posprod} by Lemma~\ref{twonormal}. Their number $n_{b,h}$ is a nonnegative integer. At position zero the only pair is the pair of empty ordinary words, of degree $\Lambda(u,w)$. The first step accounts for it and leaves no row there. Finally, the linear independence in Theorem~\ref{main} makes the resulting Laurent coefficients independent of the order of the choices.
It remains to prove the bound on $b$.
By \eqref{mainformula}, a product of two terms at positions $a$ and $c$ has exponent $u+w-(a+c)\bt^t$, with $0\le a+c\le f(u)+f(w)$.
Thus the product belongs to the submodule in Corollary~\ref{boxbasis} with origin $u+w$ and width $f(u)+f(w)$.
Uniqueness of the basis expansion gives $b+f(u+w-b\bt^t)\le f(u)+f(w)$ whenever $n_{b,h}\ne0$.
\end{proof}

All choices in this count can be made on finite lists. Use increasing color and exponent order, break ties of positions lexicographically, and use the first independent rows in every elimination. In a fixed position the lifts in Lemma~\ref{normalone} are obtained by the tests of Section~\ref{sec:example} at the first choice of slopes in Proposition~\ref{readout}. To reduce a pair use the inverse expansion in Lemma~\ref{twonormal} at the given polynomial degree. Each of these expansions is finite. In the finite array only finitely many $l,s$ can connect two occupied degrees by \eqref{dchanges}. For multiplier stability it suffices to use the elementary symmetric functions in the color lists. In a kernel or quotient use row reduction with the same ordered coordinates. Each rank decision is a minor test over $\Bbbk$. Count each successive starting row once.

We describe the elimination using only field operations and equality tests in $\Bbbk$. At a fixed position and degree, order the proposed rows and test columns as in Lemma~\ref{labels}. For a complete test its entries are sums over choices of deleted letters and choices of monomials with their coefficients in the polynomials and reciprocal factors above. The decrease in size fixes the number of deletions. For each pair of occupied positions and degrees, \eqref{dchanges} fixes at most one allowed index $s$ for a specified color. Thus only finitely many columns can be nonzero.

Suppose that a test row $\mathbf{R}$ is rejected after the independent rows $\mathbf{R}_1,\ldots,\mathbf{R}_r$ have been kept. Choose $r$ columns on which the kept rows have nonzero determinant $\delta$. For $1\le j\le r$ let $\delta_j$ be the determinant on the same columns with $\mathbf{R}_j$ replaced by $\mathbf{R}$. Compute each determinant by the weighted permutations in Lemma~\ref{labels}. Then
\[
                 \delta\mathbf{R}-\sum_{j=1}^r \delta_j\mathbf{R}_j=0.
\]
Indeed, the left hand side vanishes on the chosen columns by determinant expansion. At any other column its entry is the determinant obtained by adjoining that column and the rejected row last, and hence is zero by rejection. For $r=0$ the rejected row is zero and the empty determinant is $1$.

When rows are test lists, perform this same combination on the original input rows. It gives a row in the kernel. Starting with independent input rows, the combinations obtained from distinct rejections are independent, since each contains its own rejected input with coefficient $\delta\ne0$ and otherwise only earlier kept inputs. They span the kernel by eliminating the rejected inputs and using independence of the kept test lists. This supplies the list for $N$. The two extensions above use the same permutation test. The determinants decide which rows to keep, and each starting row contributes multiplicity one. Different successful minors of the same row never give additional copies of a basis element.

Once positivity is known, one may also compute $n_{b,h}$ directly.
Multiply the two Laurent expansions in the given order using the factors $v^{\Lambda(x,y)}$.
Apply Corollary~\ref{boxbasis} with origin $u+w$ and width $f(u)+f(w)$.
At each lexicographically first nonzero position $b$, the coefficient of $v^h$ just before subtraction is $n_{b,h}$ by uniqueness of the expansion.

\begin{corollary}\label{manyproducts}
Any ordered product of normalized cluster monomials, possibly taken from different seeds, has nonnegative coefficients in the marked basis.
\end{corollary}
\begin{proof}
Write the factors from left to right as $Y_1,\ldots,Y_r$. For $r=1$ the assertion is Proposition~\ref{identify}. Suppose $Y_1\cdots Y_r=\sum_u c_u(v)F_S(u)$ with all $c_u(v)\in\N[v^{\pm1}]$. Write $Y_{r+1}=F_S(w)$ and denote by $b_{u,w}^z(v)$ the coefficient of $F_S(z)$ in $F_S(u)F_S(w)$. Then
\begin{eqnarray*}
 Y_1\cdots Y_rY_{r+1}
 &=&\sum_u c_u(v)F_S(u)F_S(w)\\
 &=&\sum_z\left(\sum_u c_u(v)b_{u,w}^z(v)\right)F_S(z).
\end{eqnarray*}
The inner sums are finite and belong to $\N[v^{\pm1}]$ by Theorem~\ref{positiveproduct}. This proves the assertion for $r+1$ without changing the order of any two factors.
\end{proof}

\begin{example}
For the arbitrary quadratic of Section~\ref{sec:kron}, let $\varepsilon$ be the rank in \eqref{kr-square}. In $Z^2$ the two ordered pairs of opposite monomials in \eqref{zdef} give two rows of quantum degree zero at the constant monomial. The first starting row has position $(0,0)$, exponent $(2,-2)$ and quantum degree zero. Its quotient in \eqref{onepiece} has character $F_S(2,-2)$ and uses $\varepsilon$ of the two dimensions at the constant monomial. All nonconstant coefficients agree with those of $Z^2$ by the calculation preceding \eqref{kr-square}. Thus the remaining arrays have total dimension $2-\varepsilon$, entirely at position $(1,1)$, exponent zero and quantum degree zero. Each remaining starting row contributes $F_S(0,0)=1$. This gives
\[
                Z^2=F_S(2,-2)+(2-\varepsilon)F_S(0,0).
\]
\end{example}

\section{Comparison with other bases}\label{sec:compare}

Theorems~\ref{main} and~\ref{positiveproduct} apply to every family in \eqref{kernel-new}. For the comparisons in this section we take
\begin{equation}\label{binpower}
 K_{ij}(\alpha,\beta)=
   (\alpha^{e_{ij}/d_i}-\beta^{e_{ij}/d_j})^{m_{ij}/e_{ij}}
       \qquad (b_{ij}>0).
\end{equation}
Thus $K_{ij;s}=(-1)^s\binom{m_{ij}/e_{ij}}{s}$. In the rule of Proposition~\ref{sort} this is the signed number of ways to choose the second term in $s$ of the $m_{ij}/e_{ij}$ factors. When $d_i=d_j$, the polynomial is $(\alpha-\beta)^{b_{ij}}$.

For this choice one may evaluate the determinants of Sections~\ref{sec:example} and~\ref{sec:product} by signed counts. The coefficients in \eqref{binpower} are integers, so the row operations and reciprocal expansions use only rational numbers. Clear denominators in each finite matrix. For an integral entry $b$, place $|b|$ copies of its sign in the corresponding cell. Choose one copy in each cell of a permutation and multiply the signs by the sign of the permutation. The difference between the numbers of positive and negative selections is the determinant of the resulting minor. Clearing denominators preserves all rank tests.

\subsection{The Kronecker quiver}
Here \eqref{binpower} gives $K_{12}(\alpha,\beta)=(\alpha-\beta)^2$, so $\rho=\sigma=1$ and $\zeta=1$. The three normalized monomials in \eqref{zdef} are exactly those of $X_\delta$ in \cite[Lemma~3.3]{DX}. Thus $Z=X_\delta=v(X_0X_3-qX_1X_2)$ by \cite[(3.1)]{DX}.

\begin{theorem}\label{dingxu}
For the coefficient-free Kronecker quiver with \eqref{binpower},
\[
 \marked_S=\{v^{-ab}X_j^a X_{j+1}^b:j\in\Z,\ a,b\in\N\}
             \ \cup\ \{S_l(X_\delta):l\ge1\}.
\]
This is the basis $\mathcal S'$ of Ding and Xu. It also agrees with the canonical triangular basis in this case.
\end{theorem}
\begin{proof}
By Proposition~\ref{fan} and Theorem~\ref{main}, the marked elements off the positive imaginary ray are exactly the normalized cluster monomials. Theorem~\ref{cheb} with $\zeta=1$ gives $S_l(X_\delta)$ on the ray. The factor $v^{-ab}=q^{-ab/2}$ in the first set is the normalization distinguishing $\mathcal S'$ from $\mathcal S$ in \cite[Definition~3.4 and Corollary~3.16]{DX}.

For the triangular basis, replace the parameter in \cite[(6.1)--(6.4)]{BZT} by $v^{-1}$. The normalized cluster monomials then agree with ours. Their expression for $X_\delta$ becomes the bar of $v(X_0X_3-qX_1X_2)$. Since every term of \eqref{zdef} is fixed by bar, we get
\[
 v^{-1}X_3X_0-v^{-3}X_2X_1
     =\overline{v(X_0X_3-qX_1X_2)}=\overline Z=Z.
\]
The identification with the canonical triangular basis now follows from \cite[Proposition~6.1]{BZT}.
\end{proof}

Recall that a basis is atomic if the universally Laurent positive elements are precisely its finite linear combinations over $\N[v^{\pm1}]$.

\begin{corollary}\label{notatomic}
The marked basis need not be atomic and can differ from the quantum theta basis.
\end{corollary}
\begin{proof}
For \eqref{binpower} in the Kronecker case, $\kappa_1=-2$ and $\varepsilon=1$, so \eqref{kr-square} gives $F(2,-2)=Z^2-1$. Since $Z=X_\delta$, the element $Z^2-2$ is $z_2$ in \cite[Definition~3.4]{DX}. Its universal Laurent positivity also follows directly from our construction.
Indeed, for the auxiliary choice $K_{12}=\alpha^2+\beta^2$ we have $\kappa_1=0$ and $\varepsilon=0$. Thus the same identity \eqref{kr-square} gives $Z^2-2$ as the marked element of index $(2,-2)$ for this second polynomial.
This element is universally Laurent positive by Theorem~\ref{main}, as also follows from \cite[Corollary~3.13]{DX}. Returning to the basis for \eqref{binpower}, we have
\[
                 Z^2-2=F(2,-2)-F(0,0).
\]
The coefficient of $F(0,0)$ is $-1$. Uniqueness of the basis expansion rules out an expansion with all coefficients in $\N[v^{\pm1}]$.

At $v=1$ the equality $F(2,-2)=(Z^2-2)+1$ still has two nonzero positive summands. Indeed the first has coefficient $1$ at $X^{(2,-2)}$. In rank two the classical theta basis equals the greedy basis by \cite[Theorem~1.1]{CG}. Each greedy element is indecomposable positive by \cite[Theorem~1.7(b)]{LLZ}. Since quantum theta functions specialize to classical theta functions by \cite[Theorem~1.2(1)]{DM}, the element $F(2,-2)$ cannot be a quantum theta function.

\end{proof}

\subsection{The canonical triangular basis in unequal degrees}
Berenstein and Zelevinsky \cite[Theorems~1.4 and~1.6]{BZT} construct the canonical triangular basis from ordered products in an acyclic seed. Qin \cite[Theorem~1.4.1]{Qin} proved agreement with his triangular basis for acyclic skew-symmetric seeds. For the remainder of this section let
\[
 B=\begin{pmatrix}0&2\\-3&0\end{pmatrix},\qquad
 \Lambda=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad D=\operatorname{diag}(3,2).
\]
Formula \eqref{rank2product} still holds. Here \eqref{binpower} gives $K_{12}(\alpha,\beta)=\alpha^2-\beta^3$.
In fact every admissible polynomial for this matrix gives the same marked basis.
By \eqref{kernel-new} it is $\alpha^2+\kappa\beta^3$ with $\kappa\ne0$.
In the change of variables preceding Proposition~\ref{oneedge}, take $\lambda_1=1$ and choose $\lambda_2$ with $\lambda_2^3=-1/\kappa$ in a field extension.
The resulting polynomial is $\alpha^2-\beta^3$, and extending the field preserves the ranks of all the matrices.

\begin{lemma}\label{value43}
The marked element at $(4,-3)$ is
\begin{eqnarray*}
 F(4,-3)&=&X^{(4,-3)}+(v^4+1+v^{-4})X^{(2,-3)}\\
          &&{}+(v^4+1+v^{-4})X^{(0,-3)}+X^{(-2,-3)}\\
          &&{}+(v^3+v^{-3})X^{(-2,0)}+X^{(-2,3)}.
\end{eqnarray*}
\end{lemma}
\begin{proof}
As in Section~\ref{sec:seed}, $f_2=3$, $f_1=[-4+2\cdot3]_+=2$ and position $(i,j)$ has exponent $(4-2j,-3+3i)$. If $i=0$ the list $\boldsymbol{\alpha}_1$ is empty, and if $j=3$ the list $\boldsymbol{\beta}_2$ is empty. In either case $K=1$. The coefficients along these two boundaries are
\begin{eqnarray*}
 i=0\colon&&\Gauss{3}{0}_{v^2},\quad\Gauss{3}{1}_{v^2},\quad
              \Gauss{3}{2}_{v^2},\quad\Gauss{3}{3}_{v^2},\\
 j=3\colon&&\Gauss{2}{0}_{v^3},\quad\Gauss{2}{1}_{v^3},\quad\Gauss{2}{2}_{v^3}.
\end{eqnarray*}
For a one-element subset the three possible weights in the first line are $v^{-4},1,v^4$. A two-element subset omits one of the three entries, and its weight is the inverse of the omitted weight. In the second line the one-element weights are $v^{-3},v^3$. The empty and full subsets have weight $1$. The two lines have position $(0,3)$ in common, so its monomial $X^{(-2,-3)}$ occurs only once.

At every remaining position $i\ge1$ and $j\le2$, so there exist $\alpha\in \boldsymbol{\alpha}_1$ and $\beta\in \boldsymbol{\beta}_2$. To justify calculations with individual variables, first adjoin a root of the monic polynomial $D_{\boldsymbol{\alpha}_1}$, divide by the corresponding linear factor and continue. Do the same for the other lists. Adjoining a root of a monic polynomial of degree $r>0$ gives a free extension with basis $1,t,\ldots,t^{r-1}$, so the old ring embeds at every step. In this extension
\[
 \alpha^2=D_{\boldsymbol{\alpha}_1}(\alpha)D_{\boldsymbol{\beta}_1}(\alpha)=0,\qquad
 \beta^3=D_{\boldsymbol{\alpha}_2}(\beta)D_{\boldsymbol{\beta}_2}(\beta)=0.
\]
Thus the product $K$ contains the zero factor $\alpha^2-\beta^3$. By injectivity $K=0$ in the original ring. The rank is zero in every degree. This deals with all six remaining positions, including $(1,2)$ which would give the constant monomial.
\end{proof}

The calculation in Section~\ref{sec:seed} gives $p=(-2,-3)$ for $u=(4,-3)$.
Tang \cite[(29)--(30)]{TG} computed the triangular element $C[2,3]$ in the notation of \cite[Section~4]{LLRZ}.
We recall the change of conventions and give the comparison with the marked element.
The matrices in \cite[Section~2]{TG} are $-B$ and $-\Lambda$.
Keeping $v$ fixed, the map sending each normalized monomial to the monomial with the same exponent reverses products, since $-\Lambda(x,y)=\Lambda(y,x)$.
Thus Tang's $M[2,3]=v^6 X_3^2 X_0^3$ corresponds to $v^6 X_0^3 X_3^2$ in our order, and the index of the corresponding standard monomial is $(-2,-3)$.
We verify the triangular congruence directly below.

\begin{theorem}\label{bzcomparison}
For the canonical triangular basis of Berenstein and Zelevinsky one has
\begin{equation}\label{bzdifference}
                 C_{(-2,-3)}=F(4,-3)+(v+v^{-1})\cdot 1.
\end{equation}
In particular the two bases are different.
\end{theorem}
\begin{proof}
Use the order $2\triangleleft1$ prescribed by \cite[(1.24)]{BZT}. Write the two single mutations as
\[
          P=X^{(2,-1)}+X^{(0,-1)},\qquad R=X^{(-1,0)}+X^{(-1,3)} .
\]
The minimum exponents of $P^3$ and $R^2$ are $(6,-3)$ and $(-2,0)$.
Their pairing is $6\cdot0-(-3)(-2)=-6$, so $E_{(-2,-3)}=v^6P^3R^2$.
For $a=(i,j)$ and $c=(2-i,3-j)$, the only cross term in \eqref{standardcoeff} is $m_{12}a_1c_2=6i(3-j)$.
Indeed the exponents in $P^3$ and $R^2$ at these positions are $(6-2j,-3)$ and $(-2,3i)$, respectively, and
\[
          6+\Lambda((6-2j,-3),(-2,3i))=6+(6-2j)3i-6=6i(3-j).
\]
By Proposition~\ref{standardbound}, the coefficient of $X^{(4-2j,-3+3i)}$ in $E_{(-2,-3)}$ is
\[
             v^{6i(3-j)}\Gauss{2}{i}_{v^3}\Gauss{3}{j}_{v^2}.
\]
On $i=0$ or $j=3$ this agrees with Lemma~\ref{value43}. At the other six positions both exponents of the monomial are nonnegative. These monomials are standard elements of order zero in \cite[(1.20)--(1.21)]{BZT}. The least powers of $v$ in their coefficients are
\[
\begin{array}{c|rrr}
     &j=0&j=1&j=2\\ \hline
 i=1 &15&5&-1\\
 i=2 &36&20&8
\end{array}
\]
by subtracting $3i(2-i)+2j(3-j)$ from $6i(3-j)$. The exceptional entry multiplies $1$ and is
\[
 v^6(v^3+v^{-3})(v^4+1+v^{-4})=v^{-1}+v^3+v^5+v^7+v^9+v^{13}.
\]
At the exceptional position the correction to the marked element has to match the $v^{-1}$ term of the standard element. Bar invariance then requires its partner $v$. In fact
\begin{eqnarray*}
 &&(v+v^{-1})-v^6(v^3+v^{-3})(v^4+1+v^{-4})\\
 &&\qquad{}=v-v^3-v^5-v^7-v^9-v^{13}\in v\Z[v].
\end{eqnarray*}
All other interior coefficients already have strictly positive lowest exponent. The right hand side of \eqref{bzdifference} is bar invariant. Subtracting $E_{(-2,-3)}$ leaves a linear combination of lower standard elements with coefficients in $v\Z[v]$. Uniqueness in \cite[Theorems~1.1 and~1.4]{BZT} gives \eqref{bzdifference}. Since the right hand side has two nonzero coordinates in $\marked_S$, no reindexing can identify the two bases.
\end{proof}

\subsection{A test for common triangularity}
In the row convention of \cite[Section~1]{FL} the exchange row matrix is $E=-B^t$, so $E\Lambda=-D$. For a row $r\in\N^2$ their order satisfies $m-rE\preceq m$. This is our order, since $y=x-aB^t$ is equivalent to $x=y-aE$. In particular, for $0\le a\le f$,
\[
       u-aB^t=(u-fB^t)-(f-a)E.
\]
The coefficient at $a=f$ is $1$. Thus the degree in \cite{FL} is the row $u-fB^t$ corresponding to the maximum exponent of $F_S(u)$. Our index $u$ is its minimum exponent. The reddening hypothesis of \cite[Theorem~2.8]{FL} holds here. Adjoin the principal coefficient block $I_2$ and mutate first at $2$, then at $1$. At the first step $b_{21}=-3$ and the second coefficient column is $\e_2^t$, so the first column stays $\e_1^t$ and the second becomes $-\e_2^t$. At the second step the new entry $b_{12}$ is $-2$, so the second coefficient column stays $-\e_2^t$ and the first becomes $-\e_1^t$. The final coefficient block is $-I_2$.

For the principal coefficient block this calculation reads
\[
 \begin{pmatrix}1&0\\0&1\end{pmatrix}
 \ \xrightarrow{\ \mu_2\ }\
 \begin{pmatrix}1&0\\0&-1\end{pmatrix}
 \ \xrightarrow{\ \mu_1\ }\
 \begin{pmatrix}-1&0\\0&-1\end{pmatrix}.
\]

The triangularity condition for left multiplication by a seed variable is part of Qin's definition \cite[Definition~6.1.1]{QinC}.
In the notation of Fei and Liu \cite[Proposition~2.7 and Theorem~2.8]{FL}, $u=v^{-1}$.
Thus for a member $L_m$ of the common triangular basis of degree $m$, the normalized product of a seed variable on the left with $L_m$ must have leading coefficient $1$ and all lower coefficients in $v^{-1}\Z[v^{-1}]$.

\begin{proposition}\label{flcomparison}
The marked basis in the preceding example satisfies
\begin{equation}\label{failure}
 v^{-2}X_2 F(6,-4)=F(4,-3)+v^{-8}F(6,-3)+(v+v^{-5})\cdot 1 .
\end{equation}
Consequently it fails the stated common triangularity condition.
\end{proposition}
\begin{proof}
By \eqref{boxrec} we have $f_2=4$ and $f_1=[-6+2\cdot4]_+=2$ for $(6,-4)$. For $(6,-3)$ we have $f_2=3$ and $f_1=[-6+2\cdot3]_+=0$. We claim
\begin{eqnarray*}
 F(6,-4)&=&\sum_{j=0}^4\Gauss{4}{j}_{v^2}X^{(6-2j,-4)}\\
       &&{}+(v^3+v^{-3})(X^{(0,-1)}+X^{(-2,-1)})+X^{(-2,2)},\\
 F(6,-3)&=&\sum_{j=0}^3 \Gauss{3}{j}_{v^2}X^{(6-2j,-3)} .
\end{eqnarray*}
The second equality and the two edges of the first follow from the single-color formula. Work in the free extensions obtained by adjoining the roots as in Lemma~\ref{value43}. At $i=1$, $j<4$ the first root satisfies $\alpha^2=0$. Thus $K$ is, up to sign, the cube of the product of the $4-j$ roots in $\boldsymbol{\beta}_2$. Apply Lemma~\ref{monic} with $\boldsymbol{\beta}_2$ as the selected list and $G(t)=t^4$. After multiplication by its Vandermonde the exponents of this cube are $3,4,\ldots,6-j$. If $j<3$, an exponent is at least $4$, and reduction gives zero. If $j=3$, multiplication by $\beta^3$ on $\Bbbk[\beta]/(\beta^4)$ has one-dimensional image. The remaining first-color quotient has basis $1,\alpha$ of degrees $0,3$. Since $r((1,3),(1,1))=3$, the coefficient is $v^{-3}+v^3$. At $i=2$, $j<4$ the two first roots have square zero and each remaining $\beta$ contributes $\beta^6=0$. This proves both expansions.

The maximum exponent of $F(6,-4)$ is $(-2,2)$. Left multiplication by $X_2$ on $X^{(a,b)}$ contributes $v^{-a}$. In particular,
\[
             X_2X^{(-2,2)}=v^2X^{(-2,3)},
\]
so $v^{-2}$ gives the required normalization. On $X^{(6-2j,-4)}$ the combined factor is $v^{-2}v^{-(6-2j)}=v^{2j-8}$. With $d_2=2$, expanding the factors in \cite[(4.12)]{BZ} gives
\begin{eqnarray*}
 v^{-8}P_4^{(2)}(v^2t)
 &=&v^{-8}(1+v^{-4}t)(1+t)(1+v^4t)(1+v^8t)\\
 &=&(v^{-8}+t)P_3^{(2)}(t).
\end{eqnarray*}
Comparing coefficients of $t^j$ yields
\[
          v^{2j-8}\Gauss{4}{j}_{v^2}=\Gauss{3}{j-1}_{v^2}+v^{-8}\Gauss{3}{j}_{v^2}.
\]
This also holds for $j=0,4$ by our convention for out-of-range indices. Substitution gives
\begin{eqnarray*}
 \sum_{j=0}^4 v^{2j-8}\Gauss{4}{j}_{v^2}X^{(6-2j,-3)}
 &=&\sum_{j=1}^4\Gauss{3}{j-1}_{v^2}X^{(6-2j,-3)}\\
 &&{}+v^{-8}\sum_{j=0}^3\Gauss{3}{j}_{v^2}X^{(6-2j,-3)}\\
 &=&\sum_{j=0}^3\Gauss{3}{j}_{v^2}X^{(4-2j,-3)}
       +v^{-8}F(6,-3).
\end{eqnarray*}
For the other three terms we obtain
\begin{eqnarray*}
 v^{-2}X_2(v^3+v^{-3}) X^{(0,-1)}&=&v^{-2}(v^3+v^{-3})=v+v^{-5},\\
 v^{-2}X_2(v^3+v^{-3}) X^{(-2,-1)}&=&v^{-2}v^2(v^3+v^{-3}) X^{(-2,0)}
                         =(v^3+v^{-3}) X^{(-2,0)},\\
 v^{-2}X_2 X^{(-2,2)}&=&X^{(-2,3)} .
\end{eqnarray*}
Combining these equalities with Lemma~\ref{value43} gives \eqref{failure}.

The leading degree is $(-2,3)$, the maximum exponent of $F(4,-3)$. The degrees of $F(6,-3)$ and $1$ are $(0,-3)$ and $(0,0)$, respectively. Since $E=\left(\begin{smallmatrix}0&3\\-2&0\end{smallmatrix}\right)$, we have
\begin{eqnarray*}
 (0,-3)-(-2,3)&=&(2,-6)=-(2,1)E,\\
 (0,0)-(-2,3)&=&(2,-3)=-(1,1)E.
\end{eqnarray*}
Both degrees are strictly lower. The coefficient of $1$ satisfies
$v+v^{-5}\in\N[v^{\pm1}]$ as in Theorem~\ref{positiveproduct}, but the term $v$ excludes it from $v^{-1}\Z[v^{-1}]$.
This contradicts the required triangularity condition.
\end{proof}

\end{document}